\documentclass[10pt,letterpaper]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,amscd,comment,braket,bm}
\usepackage{mathrsfs,booktabs,array}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\microtypesetup{expansion=false}
\usepackage{enumitem}
\usepackage[dvipsnames]{xcolor}
\definecolor{tiffanyblue}{rgb}{0.04, 0.73, 0.71}
\definecolor{darkscarlet}{rgb}{0.34, 0.01, 0.1}
\definecolor{falured}{rgb}{0.5, 0.09, 0.09}
\usepackage[pagebackref,colorlinks=true,linkcolor=darkscarlet,citecolor=tiffanyblue,
  urlcolor=blue!65!black]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={On Sharifi's Conjecture},
  pdfauthor={Dongwen Liu},
  pdfkeywords={Sharifi's conjecture, Eisenstein ideals, modular symbols,
    cyclotomic units, cup products, equivariant Iwasawa theory},
  pdfsubject={Cyclotomic cup products, ordinary homology and Sharifi's reciprocity conjecture},
  pdfencoding=auto,bookmarksdepth=2}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.2em}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{theoremA}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem*{conventionremark}{Remark}
\newtheorem{example}[theorem]{Example}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]

\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\Qp}{\mathbb Q_p}
\newcommand{\cO}{\mathcal O}
\newcommand{\TT}{\mathscr T}
\newcommand{\MM}{\mathcal M}
\newcommand{\La}{\Lambda}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\et}{\mathrm{\acute et}}
\DeclareMathOperator{\ord}{ord}
\newcommand{\subm}{\mathrm{sub}}
\newcommand{\quo}{\mathrm{quo}}

\newcommand{\m}{\mathfrak m}

\DeclareMathOperator{\id}{id}

\newcommand{\cC}{\mathcal C}
\newcommand{\cE}{\mathcal E}
\DeclareMathOperator{\Fr}{Fr}
\DeclareMathOperator{\inv}{inv}
\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\adj}{adj}
\DeclareMathOperator{\Fib}{Fib}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\cor}{cor}
\DeclareMathOperator{\res}{res}
\DeclareMathOperator{\im}{im}

\DeclareMathOperator{\cond}{cond}
\DeclareMathOperator{\ev}{ev}

\DeclareMathOperator{\rad}{rad}

\DeclareMathOperator{\Tr}{Tr}

\newcommand{\ur}{\mathrm{ur}}
\DeclareMathOperator{\Fitt}{Fitt}

\title[On Sharifi's Conjecture]{On Sharifi's Conjecture}
\date{January 2, 2027}

\author[Dongwen Liu]{Dongwen Liu}
\address{School of Mathematical Sciences, Zhejiang University,
  866 Yuhangtang Rd, Hangzhou, Zhejiang, 310058, P. R. China}
\email{maliu@zju.edu.cn}


\begin{document}
\raggedbottom

\begin{abstract}
Sharifi's conjecture relates the action of Galois on modular
Jacobians to cup products of cyclotomic units. We prove the integral equivariant inverse formulas for $p\ge5$ on the
even blocks with $\theta\notin\{1,\omega^{-2}\}$ and distinct residual
characters at $p$. We allow arbitrary tame level prime to $p$
and retain the full action of its Sylow $p$-subgroup.

We compare the Fitting ideal of the arithmetic module with the
ideal of Eisenstein periods. The calculation includes all relevant
cusp orbits and allows the common ideal to be nonprincipal.
Compactly supported duality and a CM point argument give a
surjection. A length comparison then proves that the Galois map
is an integral isomorphism. To identify its inverse, we compare
two specializations of a cup product of Siegel units. We use
Kato's divisibility theorem and an adjugate matrix to construct
a cohomology class without a simple-zero hypothesis.
Corestriction to the intermediate tame levels recovers the
identity over the integral group ring.
\end{abstract}

\maketitle
\tableofcontents

\section{Introduction}\label{sec:intro}
\subsection{Recovering a symbol from a cup product}
A pair of residues can encode both a path on a modular curve and a
cohomology class over a cyclotomic field. To describe the two
constructions, let $n=Mp^r$ with $p$ prime, $p\nmid M$ and $r\ge1$,
and let $\zeta_n=\exp(2\pi i/n)$. For nonzero residues $u,v$ that
generate $\ZZ/n\ZZ$ together, the proposed correspondence is
\[
 [u:v]_r^+\ \longmapsto\
 \big(\kappa(1-\zeta_n^u)\cup\kappa(1-\zeta_n^v)\big)^+
       \in H^2_{\et}(\ZZ[1/n,\mu_n],\Zp(2))^+ .
\]
Here $[u:v]_r$ is a Manin symbol on $X_1(n)$, represented by a
path between cusps. The map $\kappa$ sends a unit to its Kummer
class, and $+$ denotes projection to the invariants of complex
conjugation. The Steinberg relation accounts for the three-term
relation among the symbols. Sharifi's question goes further.
After reduction modulo the Eisenstein ideal, can the Galois action
on the Jacobian recover the original symbol from the cup product?

Two lines of work led to this question. On the Galois side, Ribet
\cite{Ribet} constructed unramified extensions using congruences
with Eisenstein series. Mazur \cite{Mazur} developed the theory of
the Eisenstein ideal. Mazur and Wiles \cite{MW} used modular curves
to determine the characteristic ideal in the cyclotomic main
conjecture. Harder and Pink \cite{HP} and Kurihara \cite{Kurihara}
studied the structure of the Galois groups obtained from these
congruences. Ohta's refinement of the modular proof combines
these ideas with Wiles's use of ordinary families
\cite{Wiles,Oh00,Oh03,Oh07}. It is the starting point for Sharifi's
Galois map \cite[Section~1.1]{Sh11}.

The main conjecture determines a characteristic ideal. Sharifi's
question asks for the value of a particular homomorphism. A
characteristic ideal detects neither a change of this map by a
unit nor the presence of finite submodules.

On the cup product side, McCallum and Sharifi
\cite[Conjecture~5.3]{MS} considered the ring
$\mathcal R=\ZZ[\mu_p,1/p]$ for an odd prime $p$ satisfying
Vandiver's conjecture. They conjectured the surjectivity of
$K_2^M(\mathcal R)\otimes\Zp\to K_2(\mathcal R)\otimes\Zp$
and verified it for $p=37$ \cite[Theorem~7.5]{MS}. The corresponding
question for cup products asks whether the cups of $p$-units span
$H^2_{\et}(\mathcal R,\mu_p^{\otimes 2})$.
Sharifi used Eisenstein ideals to prove this surjectivity for
all odd $p<1000$ \cite[Theorem~1.2 and Corollary~5.9]{Sh07}.

As Sharifi recounts in \cite[Section~1]{Sh09}, work of Ihara and
Takao \cite{Ihara89} led him to compare ratios of cup products
with ratios of periods in Manin's table \cite{Manin}. The ratios
agreed modulo $p$ in the examples he tested. An observation of Goncharov helped
him formulate the conjectures for cusp forms of level one
\cite[Conjectures~3 and~6]{Sh09}. There was also theoretical
evidence. Under a Bernoulli nondivisibility hypothesis,
\cite[Theorem~5.2]{Sh07} gives the comparison at the trivial
character up to a unit, as explained in \cite[Section~1.2]{Sh11}.

Sharifi \cite[Conjectures~4.12, 5.2, 5.8 and~6.3]{Sh11} brought
these two lines together in the tower of modular curves. His
reciprocity map relates cup products to a modification of the
two-variable $p$-adic $L$-function of Mazur and Kitagawa
\cite{Kitagawa}. Fukaya, Kato and Sharifi \cite{FKS14}
explain how specialization of zeta elements connects the two
constructions. We distinguish the unit allowed in the original
formulation from the precise normalization in \cite{Lens}.

\subsection{The assertion and its range}

We write $\Delta_M=(\ZZ/Mp\ZZ)^\times=\Delta'\times H$, where $H$
is the Sylow $p$-subgroup and $\Delta'$ is its prime-to-$p$ complement.
We inflate a character $\theta$ of $\Delta'$ to $\Delta_M$ by making
it trivial on $H$. Throughout, a $\theta$-subscript denotes projection
only on $\Delta'$, unless a character quotient is explicitly
indicated. The $H$-action is retained. Let $\omega$ be the Teichm\"uller character.
Our standing assumptions are
\begin{equation}\label{eq:generalhyp}
\begin{gathered}
 p\ge5,\quad M\ge1,\quad p\nmid M,\quad
 \theta:\Delta'\to\overline{\Qp}^{\,\times}\ \text{even},\\
 \theta\notin\{1,\omega^{-2}\},\qquad
 (\bar\theta\omega)|_{G_{\Qp}}\ne1 .
\end{gathered}
\end{equation}
A bar on a character denotes reduction at $p$.
Here and below, a block is the summand obtained by the projector
$e_\theta$ of Section~\ref{sec:setup}. The last condition
distinguishes the residual characters $1$
and $\bar\theta\omega$ on the decomposition group at $p$.
It allows their restrictions to inertia to coincide.
There is no condition on the $p$-part of $\varphi(M)$.
Our coefficient rings are $\cO=\Zp[\theta]$, $B_0=\cO[H]$ and $\La=B_0[[T]]$.
The group $H$ may be noncyclic. We use $\Lambda_{\rm wt}=\cO[[T]]$
when only the weight variable is needed.

We follow the diamond convention of \cite{Lens}. Write
$\sigma_b^{\mathrm{full}}$ for the cyclotomic automorphism
$\zeta\mapsto\zeta^b$. The group element $[b]$ acts by
$\langle b\rangle$ on homology and by $(\sigma_b^{\mathrm{full}})^{-1}$
on field cohomology.

For $r\ge1$ let $n_r=Mp^r$. We write $\mu_{n_r}$ for the
group of $n_r$th roots of unity. The two modules on this block are
\[
 \begin{aligned}
 S&=\left(\varprojlim_r H_1(X_1(n_r)(\mathbb C),\Zp)^{+,\mathrm{ord}}
       \right)_{\theta,\mathrm{Eis}},\qquad P=S/IS,\\
 Y&=\left(\varprojlim_r H^2_{\et}(\ZZ[1/p,\mu_{n_r}],\Zp(2))^+
       \right)_\theta .
 \end{aligned}
\]
Here $\mathrm{ord}$ denotes the ordinary summand for the Hecke
operator $U_p$. The subscript $\mathrm{Eis}$ denotes localization
at the Eisenstein maximal ideal, and $I$ is the Eisenstein ideal
in the cuspidal Hecke algebra. We use the relations
$T^*(q)=1+q[q]$ away from the level and $U_q=1$ at primes of
the level. Section~\ref{sec:addedgeom} specifies the dual Hecke action.
The transition maps are pushforward
on homology and corestriction in field cohomology. The arithmetic
group in this definition inverts only $p$. Inverting $M$ as
well can change the group, even on the specified block.

For an individual Manin symbol the displayed cup at the start
of the paper was defined after inverting all primes of the level.
For an absolute cycle its residues at the tame primes vanish
by \cite[Theorems~5.3.3 and~5.3.5]{FK}. This defines the first
of the two maps
\[
     P\xrightarrow{\ \varpi\ }Y,\qquad
     Y\xrightarrow{\ \Upsilon\ }P .
\]
The second comes from the extension of Galois modules cut out
by $I$. We use the period $-2\int E$ and corestriction from
the cyclotomic field to its maximal real subfield. The definitions
are given in \eqref{eq:addedvarpi} and \eqref{eq:addedU}. We make
the changes of level explicit in Sections~\ref{sec:maps}
and~\ref{sec:addedlevels}.

\begin{theoremA}[Equivariant inverse formula]\label{thm:main}
Under \eqref{eq:generalhyp}, the map $\Upsilon:Y\to P$ is an isomorphism
of $\La$-modules. Its inverse is the ordered cup product in the
normalization of \cite{Lens}. Thus
\[
       \varpi\Upsilon=\id_Y,\qquad \Upsilon\varpi=\id_P .
\]
These identities hold integrally at every level $Mp^r$, $r\ge1$.
When $\theta|_{(\ZZ/p\ZZ)^\times}=1$, they also hold at level $M$.
\end{theoremA}

For example, the quadratic character of conductor $781$ at
$p=5$ gives a nonzero block with $H\simeq C_5\times C_5$.
Remark~\ref{rem:noncyclic} computes its arithmetic module.
Corollary~\ref{cor:descent} combines these blocks over $\Zp$.
For $H=1$ we obtain the characterwise formula.

\smallskip
\noindent\emph{The role of the conductor.}
Let $M_0$ be the prime-to-$p$ part of $\cond(\bar\theta)$.
Full residual tame conductor means that
\begin{equation}\label{eq:hyp}
                  \text{\eqref{eq:generalhyp} holds and }M=M_0 .
\end{equation}
The ideal defining the Eisenstein quotient is then principal.
At arbitrary tame level we use the generating set in
\eqref{eq:addedideal} before increasing exponents.
The same generators arise independently from the Fitting ideal
of $Y$ and from periods around the cusps. More precisely, for
$M/M_0$ squarefree and coprime to $M_0$, we obtain
\[
      \Fitt_{\La,0}(Y)=\ker(\La\longrightarrow A/I)
                          =\mathfrak J_L ,
\]
where $A$ is the cuspidal Hecke algebra and $L$ indexes the primes
of $M/M_0$. The formula for $\Fitt_{\La,0}(Y)$ is the cyclotomic
case of Kurihara's theorem \cite[Corollary~12.3]{Ku03}.
Proposition~\ref{prop:addedfit} gives a direct proof that keeps
track of the map at each added prime. On the modular side,
Proposition~\ref{prop:addedgeom} recovers the same generators from
the cusp orbits in Sharifi's construction \cite[pp.~9--11]{Lens}.
The comparison takes place in $\La$ itself. The common ideal
need not be principal, as Example~\ref{ex:extra} shows.

\smallskip
\noindent\emph{The primitive conjecture.}
Under the original assumption $p\nmid\varphi(M)$,
Appendix~\ref{app:original} deduces \cite[Conjecture~4.12]{Sh11}
from Theorem~\ref{thm:main}.
An odd primitive $\psi$ of conductor $Mp$ before the Tate
twist corresponds to $\theta=(\psi\omega)^{-1}$. The two
excluded characters occur only for $M=1$ and give zero
summands in that comparison. In the broader formulation of
\cite[Conjecture~7]{Lens} our argument does not treat $p=3$,
the two excluded characters or the case of coincident residual
characters at $p$.

\smallskip
\noindent\emph{Independent work of Ueda.}
After completing a draft of this paper, we learned of the
independent work of Ueda \cite{Ueda}, who announces a proof of
Sharifi's conjecture for every odd prime $p$ and every level
$m\geq 5$, together with the corresponding result in the
cyclotomic tower
\cite[Theorem~1.1 and Corollary~11.7]{Ueda}.
His result is more general than Theorem~A.
The two approaches differ substantially in their treatment of
multiple zeros of the cyclotomic characteristic series.
Ueda derives annihilation relations from winding classes and
varies the tame conductor by introducing auxiliary primes.
Our approach develops the zeta-element method of Fukaya and Kato.
At a fixed tame level, we combine a divisibility result deduced
from Kato's Euler system with a calculation at the cusps above
zero to obtain a determinant identity with a prescribed scalar.
The adjugate matrix then produces a cohomology class modulo
the full diagonal relation. Computing its Bockstein before
specialization and comparing with the calculation at the cusps
above infinity yields the inverse formula.

\subsection{What the known comparisons determine}
Three questions arise in passing from a rule on symbols to
Theorem~\ref{thm:main}. Does the cup product descend to $P$?
Is the Galois map $\Upsilon$ an isomorphism? If so, does its
inverse agree with the specified map $\varpi$?

\smallskip
\noindent\emph{Descent of the cup product.}
Busuioc and Sharifi independently constructed the symbol map at
prime power level. Busuioc \cite[Theorem~1.1]{Busuioc} proved
the Eisenstein relations for $T_2$ and $T_3$ on the associated
parabolic class. See also \cite[Proposition~5.7 and the discussion
after Conjecture~5.8]{Sh11}. Fukaya and Kato
\cite[Theorem~5.2.3]{FK} proved the Eisenstein relations and trace
compatibility in the $p$-power tower using Siegel units.
Fukaya, Kato and Sharifi \cite{FKS} proved the generation results
for smoothed symbols needed for the integral zeta maps.

Williams \cite[Theorem~7]{Williams} proved a norm relation
on absolute homology when a new prime is added to the level,
with restrictions on the coefficient prime. See
\cite[Remark~1.5(ii)]{LW} for the precise comparison.
Sharifi and Venkatesh \cite[Theorem~4.3.7]{SV} used motivic
cocycles to prove the prime-to-level Eisenstein relations on
absolute homology with values in their quotient of $K_2$. Lecouturier
and Wang \cite[Theorems~1.4 and~1.6]{LW} extended the level
compatibility. Combining it with the theorem of Fukaya and Kato,
they treated all Hecke operators on absolute homology after
inverting $6$.
Using the Steinberg module, Xu \cite[Theorem~1.2]{Xu} proved the
Eisenstein property on relative homology for the allowed cusps
after inverting $2$. We use the formulation of \cite[Theorem~1]{Lens}.

\smallskip
\noindent\emph{Other levels.}
For primes $N,p\ge5$ with $p\mid N-1$, Wang \cite{Wang} studied
the conjecture on $X_0(N)$ modulo the square of Mazur's Eisenstein
ideal $I$. Here $H_+$ denotes the plus part of
$H_1(X_0(N),\Zp)$. Lecouturier and Wang
\cite[Theorems~1.4--1.6]{LW22} reduced a description of
$IH_+/I^2H_+$ in terms of cyclotomic $K_2$ to the relative
Eisenstein property. They established this property modulo the
image of the norm element. They also proved the description
directly under a condition on Merel's number. The trivial
character in that problem is excluded by \eqref{eq:generalhyp}.

For an analogue over imaginary quadratic fields, Lecouturier,
Sharifi, Shih and Wang \cite{LSSW} construct maps from Bianchi
homology to $K_2$ of ray class fields. They verify the Eisenstein
relations away from the level.

\smallskip
\noindent\emph{The Galois map.}
Sharifi \cite[Proposition~4.10]{Sh11} proved that $\Upsilon$ is an
isomorphism on the good summands of his original formulation.
We recall the Bernoulli condition in Appendix~\ref{app:primitive}.
Wake \cite[Proposition~7.4]{WakeE} proved that finiteness of
$\coker\Upsilon$ already implies injectivity in his setting.

Wake and Wang-Erickson used pseudorepresentations to obtain
both local and integral criteria. For this comparison we adopt
their hypotheses and notation. Their primitive even character is
$\vartheta$, and $\chi=\omega^{-1}\vartheta$. The module $X_\alpha$
is the $\alpha$-part of the unramified Iwasawa module for the
Galois action, and $\xi_\chi$ generates the characteristic ideal
of $X_\chi(1)$.

For a height-one prime $\mathfrak p$ dividing
$\xi_\chi$, vanishing of $(X_\vartheta)_{\mathfrak p}$ makes
$\Upsilon_{\mathfrak p}$ an isomorphism. If $X_\chi(1)_{\mathfrak p}$
is also cyclic, $\varpi_{\mathfrak p}$ is an isomorphism.
Finiteness of $X_\vartheta/\xi_\chi X_\vartheta$ implies that
$\Upsilon$ is injective with finite cokernel
\cite[Corollaries~8.1.2 and~8.1.3]{WWE}. For the translation to
the companion module $Y_{\infty,\omega^{-2}\theta^{-1}}$ in our
conventions, see \cite[p.~14]{Lens}.

Integrally, $X_\vartheta=0$ suffices for $\Upsilon$ to be an
isomorphism \cite[Corollary~5.1.2]{WWE17}. If $X_\chi(1)$ is also
cyclic, then $\varpi$ is an isomorphism as well. Under the further
assumption that $\xi_\chi$ has no multiple zero, the maps are inverses.

Ohta's result applies under \eqref{eq:hyp} with
$p\nmid\varphi(M)$, as in \cite[(1), pp.~8 and~14]{Lens}.
In this range Ohta \cite{Ohta,OhtaDensity} proved that $\Upsilon$
is an isomorphism if the restriction of $\theta$ to
$(\ZZ/p\ZZ)^\times$ has nontrivial kernel. When $M=1$,
evenness gives the kernel condition on every block we consider.
Vu \cite[Theorem 1.0.1]{Vu} constructs a Galois map for more
general tame levels. His conditional surjectivity theorem retains
the nontrivial kernel assumption. For general $M$ the restriction
can be faithful even under \eqref{eq:hyp}. We treat this case in
Section~\ref{sec:A} by lifting the local map on Tate modules.

\smallskip
\noindent\emph{Exceptional characters.}
The exceptional case occurs when the two residual characters
at $p$ coincide. Shih and Wang
\cite[Theorems~1.2 and~1.5]{SW} proved an isomorphism for $\varpi$
at the trivial zero prime and a splitting of the localized
extension. Maksoud \cite[Theorem~3.5.2]{Maksoud} gives a
conditional result for a pair of exceptional components. In his
notation, if the Hecke algebra is Gorenstein and the two cup maps
for $\chi\omega$ and $\chi^{-1}\omega$ are surjective, then both
are isomorphisms.

\smallskip
\noindent\emph{The composite on a distinguished symbol.}
At level $n=Mp^r$ the modified winding element and its proposed
image are
\[
 m_{\theta,r}=(U_p-1)\{0\to\infty\}_\theta\bmod I,\qquad
 b_{\theta,r}=\big(\kappa(1-\zeta_n)\cup\kappa(p)\big)_\theta .
\]
For the characters in the range of \cite[Theorem~10]{Lens},
the known comparison gives
\[
 \Upsilon_{\theta,r}(b_{\theta,r})=m_{\theta,r},\qquad
 \varpi_{\theta,r}(m_{\theta,r})=b_{\theta,r},
\]
where the subscripts indicate the finite level maps. The first
identity is due to Fukaya and Kato \cite[Theorem~7.2.3(2)]{FK}.
The second comes from Sharifi's calculation \cite[Section~5]{Sh11}.
For both identities in the present normalization, see
\cite[Theorem~10]{Lens}.

\smallskip
\noindent\emph{The composite on the whole module.}
Here we first recall the comparison for $H=1$ under the
hypotheses of the cited theorems.
In the normalization used here, the integral refinement of the
comparison of Fukaya and Kato \cite[Theorem~7.2.3(1)]{FK} reads
\begin{equation}\label{eq:derivative}
 \xi'_\theta(\Upsilon\varpi-\id_P)=0 .
\end{equation}
We use \cite[Theorem 5.21]{Sh21} with the normalization of
\cite[Theorem 8 and Remark 9]{Lens}. Here
$\xi_\theta=\xi^{(p)}_{\infty,\theta}$ is the $p$-depleted
Kubota--Leopoldt series in our convention. The prime denotes
logarithmic differentiation in the group parameter of \cite{Lens}.
The Eisenstein constant term in \cite{Lens} is $\xi_\theta/2$.
With this normalization, $\Upsilon$ is twice the map in
\cite{Sh21}. The sign is fixed by the order of the cup factors,
as Kato observed (see \cite[Remark~9]{Lens}).

Fukaya and Kato \cite[7.2.5--7.2.8]{FK} distinguish two conclusions.
In their setting the first concerns the quotient
$P_{\rm tf}=P/P[p^\infty]$ by the $p$-primary torsion. If $\xi_\theta$
has no multiple zero, or if the modified winding element generates
$P[1/p]$ over the Hecke algebra, the maps between $P_{\rm tf}$
and $Y$ are mutual inverses. They also obtain the two-variable
identity modulo $p$-primary torsion. The Gorenstein hypothesis
of their Corollary~7.2.7 gives the integral conclusion in these
cases. If one knows only that $P[1/p]$ is cyclic, their
Theorem~7.2.8 still gives two isomorphisms between $P_{\rm tf}$
and $Y$. Whether they are mutually inverse is a further question.

\smallskip
\noindent\emph{What happens at a multiple zero.}
The local calculation behind this distinction is the nilpotence
argument of Fukaya and Kato \cite[Lemma~10.2.2 and Section~10.2.3]{FK},
also used in \cite[proof of Corollary~8.1.3]{WWE}. At a characteristic
prime $(f)$ away from $p$, suppose that $P_{(f)}$ is cyclic of
length $m$ and $\xi_\theta=f^m g$ with $g$ a local unit. Then
$\Upsilon\varpi$ acts on $P_{(f)}$ by a scalar $a$ modulo $f^m$.
The residue field has characteristic zero, so $v_f(\xi'_\theta)=m-1$.
Thus \eqref{eq:derivative} says precisely that
\[
       (a-1)\xi'_\theta\equiv0\pmod {f^m}
            \quad\Longleftrightarrow\quad a\equiv1\pmod f .
\]
This proves that $a$ is a unit. When $m>1$, both $1$ and $1+f$
satisfy the congruence, but they act differently on $P_{(f)}$.

At tame level one, \cite[Section~2.3]{AId} assumes that the
relevant plus Iwasawa component is finite. The same calculation
then gives surjectivity of the cup product map after inverting $p$.
There is a separate integral issue. Even equality at every
height-one prime would leave open the possibility that the
difference of the maps has nonzero finite image.

\smallskip
\noindent\emph{The diagonal method.}
Sharifi introduced intermediate quotients and computed the
connecting map for the diagonal translate of the Eisenstein
relation \cite[Definition~3.18, Theorem~3.27 and Remark~3.28]{Sh21}.
In \cite[Theorem~5.25]{Sh21} he studies the identity
$\Upsilon\varpi=\id_P$ through the global and local
specializations of an intermediate zeta map. For the full
Galois representation he relates the construction of such a
map to divisibility by $1-U_p$
\cite[Question~5.26 and Proposition~5.28]{Sh21}.

We apply Sharifi's diagonal comparison to the rank-one
Eisenstein quotient. In Section~\ref{sec:xd} an adjugate matrix
takes a representative of an arithmetic class to a cocycle in
the intermediate quotient. We compute the image of this cocycle
under the connecting map before setting the cyclotomic variable
equal to zero. This order of operations allows us to prove the
inverse formula without dividing by $\xi'_\theta$.

\subsection{Structure of the proof}

There are two questions. Is the Galois map an isomorphism?
If so, what is its inverse on a given class? Part~I answers
the first question at all levels of the form
$M_L=M_0\prod_{i\in L}\ell_i$, with the $\ell_i$ distinct and
prime to $pM_0$. Part~II computes the inverse at these levels
and completes the proof for arbitrary exponents. The empty
set of primes is allowed throughout.

\smallskip
\noindent\emph{The Galois isomorphism.}
Sections~\ref{sec:setup} and~\ref{sec:coh} distinguish two
arithmetic groups. The closed group $Y_L$ inverts only $p$.
The open group $Z_L$ also inverts the added primes $\ell_i$.
A square presentation of $Z_L$ gives its determinant by the
equivariant Fitting formula of Greither and Popescu. The local
maps out of $Z_L$ then give the maximal minors for $Y_L$.
The resulting ideal $\mathfrak J_L$ also arises by integrating
around cusp loops in Section~\ref{sec:addedgeom}.

Section~\ref{sec:maps} constructs both maps on the closed group
and proves their compatibility with corestriction. At the added
primes we need exactness on inertia invariants of a pulled-back
extension. A local splitting there is unnecessary.
In Section~\ref{sec:A} we test a residual extension against
compactly supported cohomology. A geometric argument using CM
points gives surjectivity of $\Upsilon_L$. The two calculations
of $\mathfrak J_L$ imply equality of the Fitting ideals of the
source and target. After inverting $p$ these ideals give lengths
over discrete valuation rings. The kernel therefore vanishes
because $Y_L$ is $\cO$-torsion-free. This proof of the isomorphism
is independent of the formula for $\varpi_L$ and of Kato's bound
for cusp forms.

\smallskip
\noindent\emph{The inverse at full residual tame conductor.}
The case $L=\varnothing$ illustrates the argument with no
extra local coordinates. Here $Z_L=Y_L$ and $\mathfrak J_L=(\eta)$.
The Eisenstein extension has quotient $Q=(\La/(\eta))^\iota(1)$.
In addition to the diamond variable $T$, we use a cyclotomic
variable $X$. The diagonal substitution takes $T$ to
$(1+\bar T)(1+X)-1$. On a nonzero block it sends $\eta$ to a
non-zero-divisor $f_\Delta$ before specialization at $X=0$.

A local coordinate $x$ at $p$ on a complex over the Hecke
algebra has a fiber with square differential $\MM$. On a
smoothed zeta class the coordinate is a scalar $q$. Kato's
theorem gives a length bound at classical forms. Keeping track
of the image lattice, one deduces divisibility for $q$ at
these points. Weierstrass division over the original Hecke
algebra gives a remainder whose coefficients vanish at every
test point. This yields $q=\mathscr D h\det\MM$, where $\mathscr D$
is the smoothing factor. The period at the zero cusp determines
the scalar after Eisenstein reduction,
\[
                  \bar h\det\bar\MM=-f_\Delta .
\]
An equality of ideals here would leave the unit undetermined.

For a column $\widetilde v$ lifting an arithmetic class in the
cokernel presentation, the column
$\bar h\adj(\bar\MM)\widetilde v$ has differential
$-f_\Delta\widetilde v$. Modulo $f_\Delta$ it gives a cocycle.
To compute the connecting homomorphism we divide the differential
by $f_\Delta$ and only then put $X=0$. The specialization at
the other cusp gives the ordered cup product on the same
class. The sign from the fiber differential cancels the sign
above. This calculation avoids cancellation of the derivative
of $\eta$, even at a multiple zero.

\smallskip
\noindent\emph{The inverse at all tame levels.}
For each added prime let $D_i$ be the Sylow $p$-subgroup of
$(\ZZ/\ell_i)^\times$ and let $n_i$ be its norm element.
Write $L_p=\{i\in L:D_i\ne1\}$. For each $U\subseteq L_p$
we carry out the calculation at level $M_U$ on the quotient
by the separate $n_i$ for $i\in U$. There the Eisenstein
relation in the coefficient ring is again principal.
The open and closed arithmetic modules agree on
this quotient after inverting $p$. Their integral comparison
can have a nontrivial finite cokernel.

Section~\ref{sec:G} fixes the two cusp specializations.
Section~\ref{sec:complex} constructs a common complex with
one extra pair of coordinates per prime of $U$.
Section~\ref{sec:K} determines the local correction to Kato's
bound. In Section~\ref{sec:alg} the same factors occur in the
determinant on eliminating the tame coordinates. The changes
of coordinates preserve $x$, and both determinants of the
changes enter the scalar identity. Section~\ref{sec:xd} now
performs the adjugate calculation for all $U$, including
$U=\varnothing$.

Finally, Section~\ref{sec:detect} proves that the maps
\[
  Y_L\longrightarrow Y_U\Big/\sum_{i\in U}n_iY_U,
       \qquad U\subseteq L_p,
\]
given by corestriction and projection, are jointly injective.
An integral product identity detects all components at once.
Applying it to $(\varpi_L\Upsilon_L-1)y$ proves the formula at
level $M_L$. Section~\ref{sec:addedlevels} treats finite levels
and higher tame exponents. Appendix~\ref{app:original} compares
the normalizations in Sharifi's original formulation.

\subsection{AI disclosure} The author used ChatGPT in developing the arguments and preparing the manuscript.

\par\addvspace{1.8em}
\phantomsection
\addcontentsline{toc}{part}{Part I. Arithmetic and geometry at arbitrary tame level}
\begin{center}
{\large\bfseries Part I. Arithmetic and geometry at arbitrary tame level}
\end{center}
\nopagebreak

\section{Coefficient rings and changes of tame level}\label{sec:setup}
Throughout the proof we assume \eqref{eq:generalhyp}. We write
$\theta_p$ for the restriction of $\theta$ to
$\Delta_p=(\ZZ/p\ZZ)^\times$ and $\varsigma$ for complex conjugation.
The level will vary while the residual conductor stays fixed.

\subsection{Two group variables}
The two towers have the same pro-$p$ group $\Gamma$, but its
actions must be kept separate. The Chinese remainder theorem and
the Teichm\"uller lift give
\[
 \varprojlim_r(\ZZ/Mp^r\ZZ)^\times=\Delta_M\times\Gamma,\qquad
 \Delta_M=(\ZZ/Mp\ZZ)^\times,\quad \Gamma=1+p\Zp .
\]
We write $\Delta_M=\Delta'\times H$, where $H$ is the Sylow $p$-subgroup.
The prime-to-$p$ group $\Delta'$ carries the even character $\theta$.
We extend $\theta$ trivially across $H$ and $\Gamma$ when evaluating it
on a unit. For a $\Zp[\Delta_M]$-module $W$, we use the convention
\[
 W_\theta=e_\theta(\cO\otimes_{\Zp}W),\qquad
 e_\theta=\frac1{|\Delta'|}\sum_{\delta\in\Delta'}
                         \theta(\delta)^{-1}[\delta].
\]
This operation is exact. It leaves the entire $H$-action in place.
We use the rings
\[
 B_0=\cO[H],\qquad \Lambda_{\rm wt}=\cO[[T]],\qquad
 \La=\Zp[[\Delta_M\times\Gamma]]_\theta=B_0[[T]],\qquad
 \Lambda_r=B_0[\Gamma/\Gamma^{p^{r-1}}].
\]
With $k=\cO/p\cO$, the maximal ideal of $\La$ is
$\mathfrak n=(p,T,[h]-1\mid h\in H)$. Indeed, the augmentation
ideal of $k[H]$ is nilpotent. The notation $b_H$ denotes the
projection of a unit $b$ to $H$.

At level $Mp^r$ let $\sigma_b^{\mathrm{full}}$ denote the automorphism
of $\QQ(\mu_{Mp^r})$ sending $\zeta_{Mp^r}$ to $\zeta_{Mp^r}^b$.
We use the same notation at any cyclotomic level at which $b$
is a unit. In the tower, $\sigma_b$ denotes the projection of
$\sigma_b^{\mathrm{full}}$ to $\Gamma$. In particular,
$\sigma_b=1$ for $b\in\Delta_M$, even when $[b]$ acts nontrivially.

The character $\chi=(1-p^{-1})\log_p$ on $\Zp^\times$ restricts
to an isomorphism $\Gamma\simeq\Zp$. For the unique $t\in\Gamma$
with $\chi(t)=1$, our coordinates are
\[
  1+T=[t]^{-1},\qquad 1+X=\sigma_t .
\]
The variable $T$ records the diamond action in the tower of curves.
The variable $X$ records the cyclotomic action in the tower of fields.
In these coordinates
\[
 \sigma_b=(1+X)^{\chi(b)},\qquad
 [b]=\theta(b)[b_H](1+T)^{-\chi(b)}.
\]
Thus the sign of logarithmic differentiation depends on the
parameter. For $W=[t]-1$ we have
\[
                 (1+W)\frac{d}{dW}=-(1+T)\frac{d}{dT}.
\]

For $g\in G_\QQ$, the exponent $a(g)\in\Delta_M\times\Gamma$
is characterized by $g(\zeta_{Mp^r})=\zeta_{Mp^r}^{a(g)}$ for all $r$.
Its projection $\kappa_p(g)$ to $\Zp^\times$ is the $p$-adic
cyclotomic character. If $U$ is a $\La$-module with trivial Galois
action, $U^\iota$ denotes the same module with $g$ acting by
$[a(g)]$. Including the Tate twist gives
\[
                 g v=\kappa_p(g)^j[a(g)]v
                  \qquad(v\in U^\iota(j)).
\]
With this convention Shapiro's isomorphism turns multiplication
by $[b]$ into the action of $(\sigma_b^{\mathrm{full}})^{-1}$ on
field cohomology.

\subsection{Levels and projections}

Let $M_0$ be the prime-to-$p$ part of $\cond(\bar\theta)$.
The reduction of a root of unity of order prime to $p$ preserves
its order. Thus $\theta$ itself factors through level $M_0p$.
For now we consider a finite set $L$ of indices and distinct
primes $\ell_i\nmid M_0p$ for $i\in L$. Our levels are
\[
 d_U=\prod_{i\in U}\ell_i,\qquad M_U=M_0d_U\quad(U\subseteq L),
 \qquad M=M_L .
\]
The exponents in $M_0$ can be arbitrary. Section~\ref{sec:addedlevels}
will also allow increases in the exponents of primes dividing $M$.

For each $i$ let $D_i=\langle h_i\rangle$ be the Sylow $p$-subgroup
of $(\ZZ/\ell_i\ZZ)^\times$. We put
\[
  a_i=v_p(\ell_i-1),\quad m_i=(\ell_i-1)/p^{a_i},\quad
  n_i=\sum_{h\in D_i}[h],\qquad
  n_S=\prod_{i\in S}n_i,\quad m_S=\prod_{i\in S}m_i .
\]
In particular $n_i=1$ if $a_i=0$. We identify a group element $h_i$ with its image in the group
ring. In $n_S$ and $L-S$ the letter $S$ denotes a subset of $L$.
In the modular arguments we use $J_0$ for such a subset and
reserve $S$ for the plus part of homology.

With $H_\varnothing$ the Sylow group at $M_0$, we put
\[
 H_U=H_\varnothing\times\prod_{i\in U}D_i,\qquad
 \La_U=\cO[H_U][[T]],\qquad
 \La_{U,r}=\La_U/(\omega_r),\qquad
 \omega_r=(1+T)^{p^{r-1}}-1 .
\]
At level $M_L$ we omit $L$ when convenient. In particular
$H=H_L$, $B_0=\cO[H]$ and $\La=\La_L$. For $S\subseteq L$ the
map $\operatorname{pr}_S:\La\to\La_{L-S}$ augments the groups
$D_i$ with $i\in S$. The same convention applies at finite level.
We use $[q]_{-S}$ for the diamond at level $M_{L-S}$, even if
$q$ is not a unit at the omitted primes. For $q$ prime to $d_S$,
$[q]_S$ denotes its component in $\prod_{i\in S}D_i$ alone.
A singleton subscript is abbreviated to $i$ or $-i$.
An element $n_S b$ with $b\in\La_{L-S}$ is well defined in
$\La$. Indeed, the kernel of $\operatorname{pr}_S$ is generated
by $h_i-1$ for $i\in S$, and each generator annihilates $n_S$.

Two subsets of $L$ play different roles. They are
\begin{equation}\label{eq:addedsets}
 L_p=\{i:a_i>0\},\qquad E=\{i:\ell_i\bar\theta(\ell_i)=1
                                     \text{ in }k\}.
\end{equation}
Here $\bar\theta$ is evaluated at level $M_0p$, so that
$\bar\theta(\ell_i)$ is always defined. The first set
records where the coefficient ring changes. The second records
where a local cohomology group survives. For later use write
$\nu_i=p^{v_p(\chi(\ell_i))}$. If $i\in L_p$, the logarithm
has valuation $a_i$, so $\nu_i=p^{a_i-1}$.

\subsection{Constant terms and norms}

Set $B_2(z)=z^2-z+1/6$. At level $n=M_Up^r$ put
\begin{equation}\label{eq:eta}
 \eta_{U,r}=-\frac n4\sum_{b\in(\ZZ/n)^\times}B_2(b/n)[b],
 \qquad \eta_U=\varprojlim_r\eta_{U,r}.
\end{equation}
This is the convention $\xi^\sharp/2$ of \cite[pp.~6--7]{Lens}.
At the current level we abbreviate $\eta_L,\eta_{L,r}$ to
$\eta,\eta_r$.
Here $b$ ranges over representatives in $[1,n]$.
Only the quadratic term can have a $p$-adic denominator.
Indeed, if $S_2=\sum_b b^2[b]$, it suffices to prove
$S_2\in n\Lambda_r$. Since $\theta\ne\omega^{-2}$, there is a
$\delta\in\Delta'$ with $\theta(\delta)\omega^2(\delta)\ne1$.
Multiplication by its torsion lift permutes the residue classes
and gives
\[
 S_2\equiv\omega^2(\delta)\theta(\delta)S_2\pmod{n\Lambda_r}.
\]
The difference of the multiplier from $1$ is a unit, as required.

The lifts $b+in$ of a unit modulo $n$ are all units modulo $pn$.
Consequently the identity
\[
    \sum_{i=0}^{p-1}B_2\big((z+i)/p\big)=p^{-1}B_2(z)
\]
gives compatibility under projection from $pn$ to $n$.

For the distribution at tame primes we have
\begin{equation}\label{eq:addeddistribution}
 \operatorname{pr}_S\eta_L
   =\eta_{L-S}\prod_{i\in S}(1-\ell_i[\ell_i]_{-S}).
\end{equation}
Indeed, over a unit $b$ modulo $N$ with $\ell\nmid N$ the sum of
$B_2$ over all $\ell$ lifts is $\ell^{-1}B_2(b/N)$. The one
lift divisible by $\ell$ is $\ell b'$ with $\ell b'\equiv b\bmod N$.
Its contribution after summing over $b$ is $\ell[\ell]$ times
the lower sum, including the factor $-N/4$. Subtracting it
proves the one-prime formula. Projection of each factor at the
next step gives \eqref{eq:addeddistribution}.

Let $\psi$ be a finite character of $H\times\Gamma$ and
$\vartheta$ the primitive character inducing $\theta\psi$.
The generalized Bernoulli formula gives
\[
 \psi(\eta)=\tfrac12 L(-1,\vartheta)
       \prod_{\ell\mid Mp}(1-\ell\vartheta(\ell)),
\]
where $\vartheta(\ell)=0$ at primes dividing its conductor.
The character $\vartheta$ is even, so the functional equation
gives $L(-1,\vartheta)\ne0$. Each Euler factor is nonzero.
Finite characters separate elements of $\Lambda_r[1/p]$ after
extending the coefficients to a splitting field. As $\Lambda_r$
is $p$-torsion-free, multiplication by $\eta_r$ is injective.
Passing to the limit proves regularity of $\eta$.

For $L=\varnothing$ every $\theta\psi$ has full tame conductor
since its reduction does. The tame Euler factors in this formula
are all $1$. Equivalently the prime-to-$p$ inertia idempotent at
each tame prime annihilates the block. In this case
$\eta_\varnothing=\xi^{(p)}_{\infty,\theta}/2$ in the notation
of \cite{Lens}. We keep the sum \eqref{eq:eta} at every level.

The ideal to be compared on the two sides is
\begin{equation}\label{eq:addedideal}
 \mathfrak J_L=(n_S\eta_{L-S}:S\subseteq E)\subseteq\La,\qquad
 R=\La/\mathfrak J_L .
\end{equation}
Equivalently we can take all $S\subseteq L$. If $i\in S-E$,
the term with $S-\{i\}$, multiplied by $n_i$, is the term with
$S$ times $1-\ell_i[\ell_i]_{-S}$ by \eqref{eq:addeddistribution}.
The latter factor is a unit. Repetition gives the assertion.
With one added prime in $E$ the two generators are
$\eta_L$ and $n_i\eta_\varnothing$. In particular one cannot
simply drop the norm term when passing from the open group
to the closed group.

\subsection{The diagonal substitution and norm quotients}
The two group actions enter the same coefficient ring through
\begin{equation}\label{eq:sigma}
 R=\La/\mathfrak J_L,\qquad D=R[[X]],\qquad
 \sigma:\La\longrightarrow D,\quad
 [b]\longmapsto\overline{[b]}\,\sigma_b^{-1}.
\end{equation}
Before reduction we use
\[
 \tilde\sigma:\La\longrightarrow\La[[X]],\qquad
 [b]\longmapsto[b]\sigma_b^{-1}.
\]
Reducing its coefficients in $R$ gives $\sigma$. In particular
$\tilde\sigma(T)=(1+T)(1+X)-1$ and $\sigma(T)=(1+\bar T)(1+X)-1$.
At $X=0$ the first map is the identity and the second is the
quotient map $\La\to R$. Thus $\sigma(\eta)$ specializes to zero.
A bar on a Hecke coefficient likewise denotes its image in $R$.

We use $V=\La^\iota(2)$ and $Q=R^\iota(1)$.
Proposition~\ref{prop:addedgeom} identifies $R$ with $A/I$.
We write $B=A[[X]]$ for the two-variable coefficient ring
on the cuspidal side.

When $L=L_p$, a superscript $\circ$ denotes the quotient
by the ideal generated by the separate norms. Thus
\[
       N^\circ=N\Big/\sum_{i\in L}n_i N,\qquad
       R^\circ=\La^\circ/(\eta_L^\circ).
\]
The second equality follows directly from \eqref{eq:addedideal}.
In the presentation of $\cO[D_i]$ by the variable $h_i$ the
relation $h_i^{p^{a_i}}-1$ is $(h_i-1)n_i$. Division by the monic
polynomial $n_i$ in each variable shows that $B_0^\circ$ is
free over $\cO[H_\varnothing]$. Only after inverting $p$ do we
identify this quotient with a direct summand by the idempotent
$\prod_{i\in L}(1-n_i/p^{a_i})$. This will allow us to use
newforms to check one part of the comparison. The other parts
will be recovered by maps to lower levels.

If $L=\varnothing$, passage to the norm quotient is the
identity. At the other extreme, including any $i$ with $D_i=1$
would annihilate the quotient. This explains the restriction
$U\subseteq L_p$ in the comparison of Section~\ref{sec:detect}.

\section{Arithmetic cohomology and Fitting ideals}\label{sec:coh}
We use $Y_L$ for the module $Y$ of the introduction and put
\[
 Z_L=\left(\varprojlim_r H^2_{\et}
   (\ZZ[1/(pd_L),\mu_{M_Lp^r}],\Zp(2))^+\right)_\theta .
\]
Thus $Y_L$ inverts only $p$, while $Z_L$ also inverts the added
primes. We call these the closed and open groups, respectively.

We first give a square presentation of $Z_L$. The map to the
local terms then determines a presentation of $Y_L$ and its
zeroth Fitting ideal. These calculations use no assertion about
the cuspidal Hecke algebra.

\subsection{Local conditions away from \texorpdfstring{$p$}{p}}
Let $\Sigma$ consist of $\infty$ and the primes dividing $Mp$.
We write $G=G_{\QQ,\Sigma}$ for the Galois group of the maximal
extension of $\QQ$ unramified outside $\Sigma$. For a compact
$G$-module $N$, let $C(G,N)$ and $C_v(N)=C(G_{\QQ_v},N)$ denote
the continuous inhomogeneous cochain complexes. We use the strict
complex
\[
 C_s(N)=\Fib\left(C(G,N)\xrightarrow{\res}
                  \bigoplus_{\ell\mid M} C_\ell(N)\right),
 \qquad H_s^i(N)=H^i(C_s(N)).
\]
A strict cocycle consists of a global cocycle and a choice of
null-homotopy for its restriction at each $\ell\mid M$. There is
no condition at $p$. More precisely, for a map $f:C\to C'$,
our convention for $\Fib(f)$ is $(C')^{i-1}\oplus C^i$ in degree
$i$, with differential
\begin{equation}\label{eq:fib}
                 (x,y)\longmapsto(-dx-fy,dy).
\end{equation}
Including the restriction at $p$ gives the compactly supported
complex $C_c(N)=\Fib(C_s(N)\xrightarrow{\res_p}C_p(N))$.
The modified complex at infinity is acyclic since $p$ is odd.

Our compact coefficient modules are inverse limits of finite
$p$-primary modules with surjective transition maps. Continuous
cochains commute with these limits. The cohomology groups at
finite stages are finite, so the Mittag--Leffler condition holds.
Thus cohomology also commutes with the limits. In particular the
cohomology of $G$ and of $G_{\QQ_v}$ at a finite place vanishes
above degree two, as it does for finite coefficients.

For a finite coefficient module $N$ put
\begin{equation}\label{eq:ur}
 C_{\rm ur}(N)=\Fib\left(
 C(G,N)\oplus\bigoplus_{\ell\mid M} C(\mathbb F_\ell,N^{I_\ell})
 \xrightarrow{\ \res-\mathrm{inf}\ }\bigoplus_{\ell\mid M} C_\ell(N)
 \right).
\end{equation}
Here $I_\ell$ denotes inertia. This computes cohomology on
$\operatorname{Spec}\ZZ[1/p]$ with the ordinary direct image $j_*N$
from the open set where $Mp$ is invertible. Indeed the localization
triangle for $Rj_*N$ identifies the complex for $j_!N$ with $C_s(N)$
by local Hochschild--Serre. The triangle for $j_*N$ adds the
degree-zero inertia stalk at each removed prime. Its map to the
local complex is inflation. The homotopy pullback gives \eqref{eq:ur}.
For compact coefficients we pass to inverse limits. We will check
compatibility of inertia invariants with reduction on each family.
In these comparisons we use the $K(\pi,1)$ property after
inverting $p$ \cite[Proposition~2.3 and its proof]{Schmidt}.
We denote the cohomology of \eqref{eq:ur} by $H_{\rm ur}^i$.

\begin{lemma}\label{lem:pcoh}
For a finitely generated compact $\Zp$-module $U$ with trivial
action, $H_{\rm ur}^1(U(1))=U\kappa(p)$ and all other degrees vanish.
The map $H^2(\QQ_p,U(1))\to H_c^3(U(1))$ taking $[z]$ to $[(z,0)]$
is an isomorphism. Its composite with the global invariant is the
local invariant.
\end{lemma}
\begin{proof}
For $U=\ZZ/p^a$ the sheaf extends over $\ZZ[1/p]$. Kummer theory
on this ring gives the first assertion in degrees zero and one
since the class group is trivial. The $p$-part of the Brauer group
is zero by the sum of the local invariants, since only $p$ could
contribute. This gives degree two. Higher cohomology vanishes by
$p$-cohomological dimension. Finite sums and limits give the
result for $U$. For the fiber at $p$ of $C_{\rm ur}$ the result
in degree three follows from the exact sequence. The map to this
fiber from $C_c$ has cone $\bigoplus_{\ell\mid M}C(\mathbb F_\ell,U(1))$.
The latter has cohomology only in degrees zero and one.
Thus the degree-three groups agree. The invariant is the sum
of local invariants with the order in \eqref{eq:fib}.
\end{proof}

\begin{example}
For $p=5$ and $M=11\cdot191$, take $U=\mathbb F_5$. Both tame
residue fields contain $\mu_5$. The two local invariant lines
inject into $H_s^1(U(1))$. Valuations force the kernel of
global localization at the tame primes in degree one to lie
in $U\kappa(5)$. Since $5^2\equiv3\bmod 11$, $5$ is not a fifth
power modulo $11$. Hence this kernel is zero. The two lines
exhaust $H_s^1$ and both restrict to zero at $5$. The strict
condition would lose the coordinate needed in Section~\ref{sec:complex}.
\end{example}

\subsection{Minimal complexes and changes of coefficients}
We record the algebra used for three cochain constructions.
For arithmetic cohomology and for the local coordinate at $p$
the coefficient rings are commutative. The global complex of
Section~\ref{sec:complex} uses an algebra with two simple modules.

\begin{lemma}\label{lem:minimal}
Let $B'$ be a left and right noetherian semiperfect ring with
Jacobson radical $\mathfrak r$. Suppose
$B'/\mathfrak r$ is a finite product of copies of $k$, and
let $e_i$ be orthogonal lifts of its coordinate idempotents.
Let $D^\bullet$ be a bounded complex of flat right $B'$-modules
whose cohomology modules are finitely generated.
There is a bounded complex $P^\bullet$ of finitely generated
projective right modules and a quasi-isomorphism
$P^\bullet\to D^\bullet$ that remains a quasi-isomorphism
after tensoring with any left $B'$-module. We may take
$P^\bullet$ minimal. In this case the multiplicity of $e_iB'$
in $P^j$ is $\dim_k H^j(D^\bullet\otimes_{B'} k_i)$, where
$k_i$ denotes the corresponding simple left module.
\end{lemma}
\begin{proof}
Starting with generators of the highest nonzero cohomology
group, we lift to cocycles and map a finite free module in that
degree to the complex. Repeating the construction one degree
lower on the cone gives a bounded-above resolution by finite
projectives. The cohomology of each cone is finitely generated
by noetherianity. Starting at the top, we split off contractible
pairs until the differentials vanish modulo $\mathfrak r$.
Indeed, a nonzero matrix entry modulo $\mathfrak r$ between
copies of $e_i B'$ lifts to a unit in $e_i B'e_i$, so row and
column operations isolate an isomorphism. Each degree stabilizes
after finitely many operations.

The cone of the comparison with $D^\bullet$ is bounded above,
acyclic and termwise flat. Descending from the top, the exact
sequences of cycles show that all cycles are flat. Thus the cone
remains acyclic after tensor product. Tensoring the minimal
resolution with $k_i$ kills its differentials and detects the
multiplicities claimed in the statement. They vanish outside
the range of $D^\bullet$, proving boundedness.
\end{proof}

A map between such complexes lifts to the projective models up
to chain homotopy. Indeed a bounded complex of projectives
maps acyclic complexes to acyclic Hom complexes. Tensoring
the chosen homotopy preserves it, even for nonflat coefficient
changes. We will use this for restriction maps.

\subsection{The two arithmetic groups and Shapiro's isomorphism}
Let $F_r=\QQ(\mu_{Mp^r})$ and $F_\infty=\bigcup_r F_r$.
We denote the maximal real subfield of $F_r$ by $F_r^+$.
We use the squarefree enlargement $M=M_L$ of
Section~\ref{sec:setup}. In this section $B(S)$ denotes the quotient
of $B_0$ by $(h_i-1:i\in S)$. Thus
\[
 B(\varnothing)=B_0,\qquad
 \Lambda_{L-S}=B(S)[[T]],\qquad
 D_S=\prod_{i\in S}D_i .
\]
We write $-i$ in a subscript for deletion of the single prime
$\ell_i$. For a compact $G$-module
$N$, the complex $C_{\mathrm{op}}(N)$ is the fiber of \eqref{eq:ur}
with both local sums restricted to the primes dividing $M_0$.
The complex $C_{\ur}(N)$ uses all primes dividing $M$.
Thus the open base inverts $p$ and the primes indexed by $L$.
The closed base inverts only $p$.

At each $\ell\mid M_0$ the local complexes of $V$ and of every
quotient of $V$ vanish in the derived category. Indeed, let
$K_\ell$ be the kernel of the maximal pro-$p$ quotient of inertia.
This kernel has pro-order prime to $p$. The character $\theta$
is nontrivial on it, whereas the $H$-component is trivial. The
Tate twist and $\Gamma$-component are unramified. Taking
$K_\ell$-invariants therefore gives zero, even for a quotient.
Averaging on finite modules and Hochschild--Serre prove the claim.
The same argument applies to $V\otimes_\La N$ for a finitely
generated $\La$-module $N$ with trivial Galois action. At such
primes the localization terms for field cohomology vanish on
our block as well, since inertia acts trivially on residue fields.

For $V=\Lambda^\iota(2)$ we have the identifications
\begin{equation}\label{xa:sh}
 J:Y_L\xrightarrow{\ \sim\ }H^2_{\ur}(V),\qquad
 J:Z_L\xrightarrow{\ \sim\ }H^2_{\mathrm{op}}(V)
                       \xrightarrow{\ \sim\ }H^2(G,V).
\end{equation}
Here $Y_L$ and $Z_L$ are the limits of the closed and open
arithmetic groups, respectively. We use the same letters for
their images under $J$. The last isomorphism follows from the
vanishing just proved.
To fix the normalization, we first invert all primes dividing
$Mp$. Put $G_r^+=\Gal(F_r^+/\QQ)$ and
$U_r=\Zp[G_r^+]^\iota(2)$. We write $H^i_\Sigma(L,-)$ for the
Galois cohomology of $L$ unramified outside the places above
$\Sigma$. Under the usual identification with \'etale cohomology
the two maps at level $r$ are
\[
 H^2_\Sigma(F_r,\Zp(2))^+
      \xrightarrow{\ \cor\ } H^2_\Sigma(F_r^+,\Zp(2))
      \xrightarrow{\ \mathrm{Sh}\ } H^2(G,U_r).
\]
The inverse Shapiro map $\mathrm{Sh}^{-1}$ restricts a cochain
to $F_r^+$ and takes the coefficient of the identity in $G_r^+$.
It is important to do this before projecting to $\theta$.
On the plus subspace we have
$\res\circ\cor=1+\varsigma=2$. In particular replacing
corestriction by the inverse of restriction would divide $J$ by two.

To verify the first two identifications, at level $r$ we use
the finite maps of integer rings associated to
$\QQ(\mu_{Mp^r})$ and its maximal real subfield. For finite
coefficients the higher direct images vanish by proper base
change. A geometric fiber is a finite set of points up to
nilpotents. The degree-zero direct image has stalk the functions
on the inertia orbits of the generic fiber. Thus it is the
ordinary direct image of the permutation module, also after a
Tate twist since $p$ is inverted. Taking the plus part amounts
to descent to the real subfield. We use corestriction to that
field followed by Shapiro, as above. On the
plus part the composite of this corestriction with restriction
is multiplication by two. The coefficient of the identity in
inverse Shapiro is taken before projection to the block.
The identifications commute with restriction to the open base.
Group ring projections in the tower act by corestriction.
On the generic stalk the trace sums over the fibers of the
permutation sets. The map of ordinary direct images is determined
by this generic map. In particular at a ramified stalk the sum
is taken on inertia-invariant functions on the generic fiber,
retaining the ramification multiplicities.
Taking inverse limits gives \eqref{xa:sh}.

\subsection{The arithmetic presentation}
\label{sec:fittower}
\noindent\emph{The open group at finite level.}
In \eqref{eq:eta} the Euler factors at all primes of $Mp$
are omitted from the $L$-series, regardless of the conductor.
With $\omega_r=(1+T)^{p^{r-1}}-1$ we have
$\La_r=\La/(\omega_r)$. The refined Coates--Sinnott
formula of Greither and Popescu \cite[Theorem~6.11]{GP} for
$F_r=\QQ(\mu_{Mp^r})$ with twist $2$ reads on our block
\begin{equation}\label{eq:finiteGP}
 \Fitt_{\La_r,0}\!\left(
   H^2_{\et}(\cO_{F_r}[1/(Mp)],\Zp(2))^+_\theta\right)
       =(\eta_r).
\end{equation}
Here $F_r/\QQ$ is abelian and $\Sigma$ consists of the infinite
place and the primes dividing $Mp$, including all ramified primes. Since $F_r(\mu_p)=F_r$,
Ferrero and Washington \cite{FW} give the required vanishing
of $\mu$. The parity projector is the plus projector.
The torsion in $H^1$ comes from $H^0(F_r,\Qp/\Zp(2))$.
On this group the inverse diamond convention gives the character
$\omega^{-2}$ on $\Delta'$. Hence the annihilator of the torsion
projects to the unit ideal on our block.

For $N=Mp^r$ the partial zeta value of the residue class $b$
at $-1$ is $-NB_2(b/N)/2$. The inverse Artin symbol acts as
$[b]$, so the equivariant value in their formula projects to
\[
   -\frac N2\sum_{b\in(\ZZ/N)^\times}B_2(b/N)[b]=2\eta_r.
\]
The factor $2$ is a unit.

If a square matrix $C$ over $\La$ presents these open groups
modulo $\omega_r$ for all $r$, it follows that
\begin{equation}\label{eq:closedideals}
      (\det C,\omega_r)=(\eta,\omega_r)\quad(r\ge1),
      \qquad (\det C)=(\eta)\quad\text{in }\La .
\end{equation}
Indeed, the first assertion is \eqref{eq:finiteGP}.
Since $\omega_1=T$ and $\omega_{r+1}=(1+\omega_r)^p-1$,
we have $\omega_r\in\mathfrak n^r$. For any ideal $J$ of $\La$,
the Krull intersection theorem on $\La/J$ gives
$\bigcap_r(J+(\omega_r))=J$. This proves the second assertion
without passing to character quotients of $H$.

\subsection{The localization sequence and the open presentation}
The maximal ideal of $B_0$ is $\mathfrak n_0=(p,[h]-1\mid h\in H)$.
The local modules are
\begin{equation}\label{xa:local}
 c_i=1-\ell_i[\ell_i]_{-i}\in\Lambda_{L-\{i\}},\qquad
 U_i=\Lambda_{L-\{i\}}/(c_i).
\end{equation}
The notation $U_i$ here denotes a module. The Hecke operator
at the same prime is $U_{\ell_i}$. We put
\[
 \lambda_0=\ord_T\big(\eta_{\varnothing}\bmod
                       \mathfrak n_0 B(L)\big),\qquad
 r_L=\lambda_0+\sum_{i\in E}\nu_i .
\]
The subscript $\varnothing$ denotes the original level $M_0$.

\begin{proposition}\label{prop:addedopen}
There is an exact sequence of $\Lambda$-modules
\begin{equation}\label{xa:locseq}
 0\longrightarrow Y_L\longrightarrow Z_L
   \longrightarrow\bigoplus_{i\in E}U_i\longrightarrow0 .
\end{equation}
For $i\in E$, the module $U_i$ is free of rank $\nu_i$ over
$B(\{i\})$. For $i\notin E$ it is zero.
The complex $C_{\mathrm{op}}(V)$ has a finite free model
$[\Lambda^d\xrightarrow{C_L}\Lambda^d]$ in degrees one and two,
with
\begin{equation}\label{xa:det}
 (\det C_L)=(\eta_L),\qquad Z_L\simeq B_0^{\,r_L}
                      \quad\text{as a }B_0\text{-module}.
\end{equation}
In particular $H^1_{\mathrm{op}}(V)=0$ and $\eta_LZ_L=0$.
\end{proposition}

\begin{proof}
\emph{The contribution of one prime.}
At $\ell_i$ the inertia action on $V$ factors through $D_i$.
The kernel of $I_i\to\Zp(1)$ has pro-order prime to $p$ and
acts trivially. The two-term resolution for $\Zp(1)$ gives
\[
 H^1(I_i,V)=V_{D_i}(-1).
\]
The twist records the conjugation of a tame generator by
arithmetic Frobenius. The latter acts on this module by
$\ell_i[\ell_i]_{-i}$. The cone of passage from the closed
to the open complex at this prime is therefore
\[
 R\Gamma(\mathbb F_{\ell_i},V_{D_i}(-1))[-1].
\]
Indeed, in the local Hochschild--Serre complex the ordinary
direct image accounts for $H^0(I_i,V)$, and inertia has
$p$-cohomological dimension one. Equivalently, this follows by
taking the cone of inflation in \eqref{eq:ur}. At finite
coefficient levels the same calculation applies, and taking
inverse limits recovers the displayed complex.

Modulo the maximal ideal of $B(\{i\})$ the element $c_i$ becomes
\[
 1-\ell_i\bar\theta(\ell_i)(1+T)^{-\chi(\ell_i)}.
\]
It is a unit if $i\notin E$. Otherwise the order of the
reduction is $\nu_i$, since for $a=p^v b$ with $b\in\Zp^\times$
one has $(1+T)^a=(1+T^{p^v})^b$ in characteristic $p$.
Here $\chi(\ell_i)\ne0$ since $\ell_i$ is not a root of unity.
Weierstrass division proves the assertion about $U_i$ and
injectivity of multiplication by $c_i$. The local cone has
only degree-two cohomology, equal to $U_i$.

The map $H^2(G,V)\to\bigoplus_{i\in L}H^2(\QQ_{\ell_i},V)$
is surjective. For the finite quotients of $V$ this follows
from Poitou--Tate duality \cite[Chapter VIII]{NSW}.
In fact, complex conjugation acts trivially on the coefficients
and by $-1$ on their Tate duals, so the latter have no global
invariants. The surjection to the sum over all places in
$\Sigma$ gives the one over $L$, and finiteness permits passage
to the limit. The local groups in degree two identify with
the degree-two groups of the cones because a finite field has
$p$-cohomological dimension one. This proves \eqref{xa:locseq}.

\smallskip
\noindent\emph{The open complex and change of coefficients.}
By the local vanishing at $M_0$ we can compute
$C_{\mathrm{op}}(V\otimes_\La N)$ by global cochains.
For finite type $\La$-modules $N$ we truncate
$C(G,V\otimes_{\La}N)$ in degree two, keeping the two-cocycles
there. Each term is exact in $N$. Continuous cochains lift along
surjections by continuous set-theoretic sections, and a lifted
two-cochain can be corrected to a cocycle since $H^3$ of the
kernel vanishes. Applying a finite presentation of $N$ shows
that the truncated complex is obtained from the one for $\La$
by tensor product. Its terms are therefore flat.

The cohomology is finite over $\La$ by compact Nakayama,
first reducing $V$ by $T$ and then $V/TV$ by $p$. In both
steps the cohomology modulo the parameter injects into the
cohomology of the reduction. Lemma~\ref{lem:minimal}
over the complete local ring $\La$ gives a minimal finite free model. Reducing
this model to $k$ kills its differentials and computes the
cohomology of $k(\bar\theta\omega^2)$, a nontrivial even character. The global
Euler characteristic formula \cite[Chapter VIII, Section 7]{NSW}
gives the same dimension $d$ in degrees one and two, with all
other degrees zero. Thus the complex is
$[\La^d\xrightarrow{C_L}\La^d]$ in these degrees.
The bounded flat model computes derived tensor product, so for every
finitely generated $\La$-module $N$ with trivial Galois action we have
\begin{equation}\label{xa:cc}
 [N^d\xrightarrow{C_L}N^d]\simeq
 C_{\mathrm{op}}(V\otimes_\Lambda N).
\end{equation}
In particular degree two commutes with these changes of
coefficients. The square model at this stage gives no
injectivity assertion about $C_L$.

\smallskip
\noindent\emph{Integral comparison of determinants.}
Apply \eqref{xa:cc} with $N=\La_r$. The module
$\coker(C_L\bmod\omega_r)$ is the group in
\eqref{eq:finiteGP}: all primes indexed by $L$ remain inverted,
and inverting the primes of $M_0$ has no effect by the
local acyclicity in \eqref{xa:sh}. This is a computation of
degree two on a two-term complex, so it does not require
flatness of $\La_r$ over $\La$ or control of the closed group.
Applying \eqref{eq:closedideals} with $M=M_L$ gives
$(\det C_L)=(\eta_L)$ in $\La$. Since $\eta_L$ is regular,
the two elements differ by a unit.

\smallskip
\noindent\emph{Rank over the finite group ring.}
After augmenting $H_\varnothing$, the series $\eta_\varnothing$
is the $p$-depleted Bernoulli series for the character of tame
conductor $M_0$, up to the unit $1/2$.
See \cite[4.1.1, 6.1.6]{FK} for the interpolation convention.
Its $\mu$-invariant vanishes by \cite{FW}, so $\lambda_0$ is finite.
Reducing \eqref{eq:addeddistribution} with $S=L$ modulo the
maximal ideal of the finite group ring gives
\[
  \eta_L\bmod\mathfrak n_0
   =(\eta_\varnothing\bmod\mathfrak n_0 B(L))
      \prod_{i\in L}\bigl(1-\ell_i\bar\theta(\ell_i)
                          (1+T)^{-\chi(\ell_i)}\bigr)
         \quad\text{in }k[[T]] .
\]
The factor at $i$ has order $\nu_i$ for $i\in E$ and order
zero otherwise, by the local calculation above. Hence
$\det C_L$ has order $r_L$ after reduction. Over the DVR
$k[[T]]$ the reduced matrix is injective and its cokernel has
length $r_L$. Weierstrass
preparation gives $\det C_L$ as a unit times a distinguished
monic polynomial of degree $r_L$. This is a regular element
even when $B_0$ has zero divisors. The adjugate proves that
$C_L$ is injective and its determinant kills $Z_L$.
Thus $Z_L$ is finite over $B_0$. The resolution by $C_L$ is
$B_0$-flat, and injectivity on reduction gives
$\operatorname{Tor}^{B_0}_1(Z_L,k)=0$. A minimal surjection
$B_0^{r_L}\to Z_L$ now has zero kernel by Nakayama's lemma.
\end{proof}

\begin{remark}\label{pr:arith}
For $L=\varnothing$, the local sum in \eqref{xa:locseq} is
empty, so the same proof gives the square presentation of
$Y_\varnothing=Z_\varnothing$ with determinant a unit times
$\eta_\varnothing$. In particular both $Y_\varnothing$ and
$\Lambda_\varnothing/(\eta_\varnothing)$ are free of rank
$\lambda_0$ over $\cO[H_\varnothing]$.
\end{remark}

\begin{remark}[A noncyclic block]\label{rem:noncyclic}
An example is given by $p=5$, $M=781=11\cdot71$ and
$\theta(b)=(\frac{b}{11})(\frac{b}{71})$, the product of the two
quadratic characters. It is even and has full residual tame
conductor. At $5$ the restriction of $\bar\theta\omega$ to
inertia is $\omega$. Here $H\simeq C_5\times C_5$ and
$B_0=\ZZ_5[H]$. In fact $\lambda_0=1$.

For a direct calculation we use $n=25M$. For $5\nmid b$, let $e(b)$
be the unique integer in $\{0,\ldots,4\}$ satisfying
$b^4\equiv1+20e(b)\bmod25$. Since $t\equiv1-5\bmod25$,
we have $b\equiv\omega(b)t^{-e(b)}\bmod25$. Under augmentation
of $H$, \eqref{eq:eta} at $r=2$ is $\sum_{i=0}^4 A_i(1+T)^i$
modulo $(1+T)^5-1$, with
\[
 A_i=-\frac{1}{24n}
 \sum_{\substack{1\le b<n,\ (b,n)=1\\e(b)=i}}
       \theta(b)(6b^2-6nb+n^2).
\]
The five sums give
\[
 (A_0,A_1,A_2,A_3,A_4)=(-28655,-26987,-5680,9844,53598).
\]
Their sum is $2120$ and $\sum_i iA_i\equiv2\bmod5$.
Thus the series modulo $\mathfrak n_0$ begins with $2T$.
Proposition~\ref{prop:addedopen} gives $Y_\varnothing\simeq\ZZ_5[H]$ as a $B_0$-module,
of rank $25$ over $\ZZ_5$. In particular the full $H$-action
survives on a nonzero arithmetic module.
\end{remark}

\begin{example}\label{ex:extra}
For the quadratic character of Remark~\ref{rem:noncyclic},
the following four primes illustrate all possibilities in
\eqref{eq:addedsets}. The last two columns refer to adding the
prime in that row alone.
\[
\begin{array}{c|rr|cc}
 \ell& \ell\bmod5 & \theta(\ell)& i\in L_p&i\in E\\ \hline
  7 &2& 1 &\text{no}&\text{no}\\
 19 &4&-1 &\text{no}&\text{yes}\\
 31 &1&-1 &\text{yes}&\text{no}\\
 41 &1& 1 &\text{yes}&\text{yes}
\end{array}
\]
For $19$ the group ring is unchanged, but $1-19\theta(19)=20$
is a nonunit. The norm is $1$, and $\mathfrak J_L$ is the
original ideal $(\eta_\varnothing)$. For $41$ the new norm is
$1+h_i+\cdots+h_i^4$. Its augmentation is $5$. Projection to
the trivial character by dividing this norm by $5$ would lose
integral information.

In fact the ideal for $41$ is not principal. Let
$\varepsilon:\La_L\to\ZZ_5[[T]]$ augment all the finite
$5$-groups, leaving the weight variable fixed. We use the same
letter for the augmentation at $M_0$. By \eqref{eq:addeddistribution},
\[
 \varepsilon(\mathfrak J_L)=
 \varepsilon(\eta_\varnothing)
     \big(1-41(1+T)^{-\chi(41)},\,5\big)
      =\varepsilon(\eta_\varnothing)(T,5).
\]
Indeed $v_5(41-1)=1$, so $\chi(41)$ is a unit and the first
generator inside the parentheses has order one modulo $5$.
By Remark~\ref{rem:noncyclic}, $\varepsilon(\eta_\varnothing)$
also has order one modulo $5$. Multiplication by this nonzero
element is injective. The maximal ideal $(T,5)$ needs two
generators, as its quotient by its square has dimension two.
Thus the image ideal needs two generators. Since $\varepsilon$
is onto, the same is true of $\mathfrak J_L$.
\end{example}

\subsection{The Fitting ideal of the closed group}

Kurihara \cite[Theorem~12.2 and Corollaries~12.3--12.4]{Ku03}
computed this ideal for real abelian fields at finite level and
in the cyclotomic tower. For the base field $F_1^+$ and twist $2$,
corestriction in \eqref{xa:sh} identifies $Y_L$ with the
$\theta$-block of his inverse limit.

\smallskip
\noindent\emph{The transfer generators.}
For $U\subseteq L$ put $K_U=\bigcup_r\QQ(\mu_{M_Up^r})^+$.
For an intermediate cyclotomic tower $K\subseteq K_L$ we write
$\Theta(K)$ for Kurihara's Stickelberger element at $-1$.
His transfer $\nu_{K_L/K}$ sends a group element to the sum of
its lifts \cite[Sections~3.1 and~12]{Ku03}.
Here $F_1^+\cap\QQ_\infty=\QQ$, where $\QQ_\infty$ is the
cyclotomic $\Zp$-extension of $\QQ$: the former field is at
most tamely ramified at $p$, whereas each nontrivial finite
layer of the latter is totally ramified of $p$-power degree.
The Sylow $p$-subgroup of $\Gal(F_1^+/\QQ)$ is the product of
the tame inertia $p$-groups, since $p$ is odd.
Thus his construction includes every $K_{L-S}$ with $S\subseteq L$.

If $2\Vert M$, we omit $\ell_i=2$ in this comparison.
The field is unchanged. Since $n_i=1$, \eqref{eq:addeddistribution}
makes the generator for $S$ with $i\notin S$ a multiple of
the one for $S\cup\{i\}$.

Passing to the real field pairs $b$ with $-b$, whose diamonds
agree on our even block. Thus the Bernoulli calculation gives
$2\eta_{L-S,r}$ at level $M_{L-S}p^r$.
The prime-to-$p$ part of $\Gal(K_L/K_{L-S})$ acts trivially
and has order $m_S$. Its $p$-part contributes $n_S$. Hence
\[
   \big(\nu_{K_L/K_{L-S}}\Theta(K_{L-S})\big)_\theta
                    =2m_S n_S\eta_{L-S}.
\]
Since $2m_S$ is a unit, these elements generate $\mathfrak J_L$.

For any other $K$ in the construction, the transfer projects to
zero if $\theta$ is nontrivial on the prime-to-$p$ part of
$\Gal(K_L/K)$. Otherwise every prime of $M_0$ still ramifies
in $K$. Let $S$ index the added primes unramified in $K$.
Then $K\subseteq K_{L-S}$ and both towers have the same ramified
primes. By \cite[Lemma~12.1]{Ku03}, $\Theta(K_{L-S})$ projects
to $\Theta(K)$ without an Euler factor. Transferring back gives
\[
 \nu_{K_{L-S}/K}\Theta(K)
   =\Big(\sum\nolimits_{\tau\in\Gal(K_{L-S}/K)}\tau\Big)\Theta(K_{L-S}).
\]
Transitivity of transfer gives a multiple of the preceding
generator. Both $e_\theta$ and all projected generators are
integral, so the intersection with the group ring in Kurihara's
definition leaves this block unchanged.

Kurihara's earlier class group formula is \cite[Corollary~0.10]{Ku03}.
The related norm formula in \cite[Section~3.1, (8)]{Ku25}
uses the Pontryagin dual of the minus class group and the
group ring involution.

\smallskip
\noindent\emph{A presentation from localization.}
Our proof of \cite[Corollary~12.3]{Ku03} on this block uses
maximal minors. It also describes $Y_L$ over $B_0$ and retains
the local projections needed for the norm quotient.

\begin{proposition}\label{prop:addedfit}
As a module over the finite group ring, the closed group satisfies
\begin{equation}\label{xa:closed}
 Y_L\simeq B_0^{\lambda_0}\oplus
                   \bigoplus_{i\in E}(B_0/(n_i))^{\nu_i}.
\end{equation}
Its zeroth Fitting ideal over $\Lambda$ is
\begin{equation}\label{xa:fit}
 \Fitt_{\Lambda,0}(Y_L)=
       \big(n_S\eta_{L-S}:S\subseteq E\big)=\mathfrak J_L .
\end{equation}
In particular $Y_L$ is $\cO$-free and $\mathfrak J_L Y_L=0$.
If $D_i=1$, the corresponding summand of \eqref{xa:closed} is zero.
\end{proposition}

\begin{proof}
\emph{A basis adapted to the local maps.}
For each $i\in E$ we choose a $B(\{i\})$-basis of $U_i$ and
lift the resulting vectors of the direct sum in \eqref{xa:locseq}
to $Z_L$. Their reductions are independent modulo $\mathfrak n_0$.
They therefore extend to a $B_0$-basis of $Z_L$. Subtracting
combinations of the lifts from the extra $\lambda_0$ vectors
puts those vectors in the kernel. With the extra vectors listed
first, the map to each $U_i$ is projection to its block followed
by reduction modulo $h_i-1$. Hence, with $I_j$ the $j$ by $j$
identity matrix, we have
\[
 Y_L=H_* Z_L,\qquad
 H_*=\operatorname{diag}
       \big(I_{\lambda_0},\,((h_i-1)I_{\nu_i})_{i\in E}\big).
\]
The annihilator of $h_i-1$ in $B_0$ is $n_iB_0$, as is seen
by comparing coefficients on $D_i$. This gives \eqref{xa:closed},
including the assertion on freeness since $Y_L$ is a submodule
of an $\cO$-free module.

\smallskip
\noindent\emph{A presentation over the power series ring.}
Let $\mathcal A$ be the matrix of $T$ on $Z_L$.
For $i\in E$ let $D_i'$ be any lift to $B_0$ of the matrix of
$T$ on $U_i$ and put $D=\operatorname{diag}(0,(D_i')_{i\in E})$.
The first zero block has size $\lambda_0$.
Since $\mathcal A-D$ takes values in $Y_L$, we can write
\[
 \mathcal A=D+H_*V_1,\qquad M'=D+V_1H_*.
\]
Then $\mathcal A H_*=H_*M'$ because $D$ commutes with $H_*$.
Moreover
\begin{equation}\label{xa:switch}
 \det(TI-\mathcal A)=\det(TI-M').
\end{equation}
Indeed, after inverting $\det(TI-D)$ the identity follows
from $\det(1-AB)=\det(1-BA)$ and commutation of $(TI-D)^{-1}$
with $H_*$. The inverted polynomial is monic, hence regular
in $B_0[T]$, so the identity holds in $B_0[T]$.

The reduction of $\mathcal A$ modulo $\mathfrak n_0$ is nilpotent
since $Z_L/\mathfrak n_0 Z_L$ has finite length over $k[[T]]$.
By \eqref{xa:switch} the reduction of $M'$ is nilpotent as well.
For either matrix $A_*$, evaluation of vector-valued series at
$A_*$ therefore converges. Its kernel is $(TI-A_*)\Lambda^{r_L}$.
Indeed, termwise subtraction of the value uses
\[
 T^j I-A_*^j=(TI-A_*)\sum_{b=0}^{j-1}T^{j-1-b}A_*^b ,
\]
and each coefficient of the resulting quotient converges
in $B_0$. Thus $TI-\mathcal A$ presents $Z_L$, and
\eqref{xa:det} and \eqref{xa:switch} give
$(\det(TI-M'))=(\eta_L)$.
Composing evaluation at $M'$ with $H_*$ gives a surjection
onto $Y_L$ with the extra relations $\ker H_*$. Hence $Y_L$
is presented by
\begin{equation}\label{xa:present}
 [\,TI-M'\ \mid\ (n_i\iota_i)_{i\in E}\,],
\end{equation}
where $\iota_i$ includes the $\nu_i$ coordinates of the $i$th
block in the full set of $r_L$ rows.

\smallskip
\noindent\emph{The complementary determinant.}
For $S\subseteq E$, put $N_S=\operatorname{pr}_S(TI-M')$.
If $i\in S$, the $i$th column block of $N_S$ is supported in
its own row block, where it equals $TI-\operatorname{pr}_S D_i'$.
Deleting all the rows and columns in $S$ leaves a square
matrix $K_S$, with determinant one by convention if empty.
Expansion gives
\[
 \det N_S=\det K_S\prod_{i\in S}\det(TI-\operatorname{pr}_S D_i').
\]
The $i$th factor generates $(1-\ell_i[\ell_i]_{-S})$.
In fact the same evaluation argument presents $U_i$ by the
matrix of $T$ over $B(\{i\})$. Its Fitting ideal from
\eqref{xa:local} is $(c_i)$, and Fitting ideals commute with
projection to $\Lambda_{L-S}$. Each factor is regular by
Weierstrass division. Comparing with \eqref{eq:addeddistribution} and
cancelling the full product yields
\begin{equation}\label{xa:complement}
 (\det K_S)=(\eta_{L-S}).
\end{equation}
Common factors among the local polynomials cause no problem.

\smallskip
\noindent\emph{All maximal minors.}
In a maximal minor of \eqref{xa:present}, let $k_i$ be the
number of columns chosen from $n_i\iota_i$, and let
$S=\{i:k_i>0\}$. Since $n_i^2=p^{a_i}n_i$, these columns
contribute the scalar
\[
 n_S\prod_{i\in S}p^{a_i(k_i-1)}.
\]
In the remaining determinant we may project the other entries
by $\operatorname{pr}_S$, since $n_S$ kills the kernel of this
projection. After expanding along the chosen coordinate columns,
only $\nu_i-k_i$ rows in block $i\in S$ remain. At most
$\nu_i-k_i$ original columns from this block can contribute,
by the support property of $N_S$. Counting columns forces
equality in every such block and requires all original columns
outside $S$. Thus the minor is zero or, up to sign, the displayed
scalar times $\det K_S$ and a product of subminors of
$TI-\operatorname{pr}_S D_i'$. By \eqref{xa:complement} it
belongs to $(n_S\eta_{L-S})$.

Conversely, for a prescribed $S$ we take $k_i=1$ for $i\in S$.
Modulo the maximal ideal of $B(\{i\})$, the endomorphism $T$
on $U_i$ is multiplication by $T$ on $k[[T]]/(T^{\nu_i})$.
It has rank $\nu_i-1$. Hence $TI-\operatorname{pr}_S D_i'$
has a unit minor of size $\nu_i-1$, with the empty minor
allowed for $\nu_i=1$. The omitted row selects the norm column,
and the omitted column selects the original column to discard.
These choices can be made independently for every $i\in S$.
The resulting maximal minor is $n_S\eta_{L-S}$ times a unit,
since a unit of the projected local ring lifts to a unit.
This proves \eqref{xa:fit}. Each maximal minor annihilates the
cokernel by the adjugate identity, giving $\mathfrak J_L Y_L=0$.
\end{proof}

\subsection{Augmentation and the quotient by the norms}

Two operations on the group ring occur in changing level.
They affect the exact sequence \eqref{xa:locseq} differently.
First, for $S\subseteq L$, one has
\begin{equation}\label{xa:aug}
 \operatorname{Tor}^{B_0}_1(B(S),U_i)=
 \begin{cases}
   0,&i\notin S,\\
   (U_i)_{D_{S-\{i\}}}/p^{a_i},&i\in S .
 \end{cases}
\end{equation}
Indeed, $U_i$ is free over the group ring on the other factors.
After augmenting those in $S-\{i\}$, the $D_i$-action is trivial.
The cyclic resolution with first two maps $h_i-1,n_i$ then
gives \eqref{xa:aug}. The formula also gives zero for $D_i=1$.
Consequently the augmentation of $Y_L$ can have a nonzero
kernel in the augmentation of $Z_L$. The latter is an open
group in which the deleted primes are still inverted.

For the second operation suppose $L=L_p$ and write $\eta=\eta_L$.
We pass to $B_0^\circ=B_0/(n_i:i\in L)$ as in
Section~\ref{sec:setup}. We allow $L=\varnothing$, in which
case this operation does nothing.

\begin{lemma}\label{lem:addednorm}
There is an exact sequence
\begin{equation}\label{xa:norm}
 0\to Y_L^\circ\to Z_L^\circ\to
 \bigoplus_{i\in E}
 \frac{U_i}{(n_j:j\ne i)U_i+p^{a_i}U_i}\to0 .
\end{equation}
Both $Y_L^\circ$ and $Z_L^\circ$ are free over $B_0^\circ$
of rank $r_L$. Their natural comparison is an isomorphism
after inverting $p$.
For $V^\circ=(\Lambda^\circ)^\iota(2)$, multiplication by
$\eta^\circ$ is injective. With $\pi:V^\circ\to Q^\circ(1)$
the coefficient projection, we have isomorphisms
\begin{equation}\label{xa:beta}
 H^1_{\mathrm{op}}(Q^\circ(1))
 \xrightarrow[\sim]{\beta_{\eta^\circ}}
 H^2_{\mathrm{op}}(V^\circ)=Z_L^\circ
 \xrightarrow[\sim]{\pi_*}H^2_{\mathrm{op}}(Q^\circ(1)).
\end{equation}
\end{lemma}

\begin{proof}
The sequence for the cyclic group ring resolving its quotient
by $n_i$ now has first two maps $n_i,h_i-1$, in this order.
The products of these resolutions over $\cO$ resolve $B_0^\circ$
over $B_0$ after including the unchanged factors. Exactness
follows by successive tensor products since all these quotients
are free over $\cO$.
For $U_i$ we can take homology first in all the directions
$j\ne i$, using its freeness over $B(\{i\})$. This leaves
$U_i'=U_i/(n_j:j\ne i)U_i$, which is $\cO$-free.
In the last direction the first differential is multiplication
by $p^{a_i}$ and the second is zero. Hence
\[
 \operatorname{Tor}_1^{B_0}(B_0^\circ,U_i)=0,\qquad
 \operatorname{Tor}_2^{B_0}(B_0^\circ,U_i)=U_i'/p^{a_i}U_i'.
\]
The first equality suffices for \eqref{xa:norm}. The last term
there is finite. Freeness of $Z_L^\circ$ follows from
Proposition~\ref{prop:addedopen}. In \eqref{xa:closed} each
$B_0/(n_i)$ becomes $B_0^\circ$ after extension of scalars.
This gives the assertion for $Y_L^\circ$ as well.

Every generator of $\mathfrak J_L$ indexed by nonempty $S$
vanishes in $\Lambda^\circ$, so
$R^\circ=\Lambda^\circ/(\eta^\circ)$.
The image $\eta^\circ$ remains a unit times a distinguished
polynomial of degree $r_L$. In \eqref{xa:cc} with
$N=\Lambda^\circ$, the determinant is an associate of
$\eta^\circ$. Thus the open complex has cohomology only in
degree two, where it is killed by $\eta^\circ$. The coefficient
sequence for multiplication by $\eta^\circ$ gives
\eqref{xa:beta}.
\end{proof}

Our convention for a connecting map is to take the differential
of a lift. In \eqref{xa:beta} we divide that differential by
$\eta^\circ$. This fixes the sign for both cusp computations.
At $L=\varnothing$ the complex $C_s$ also computes the open
and closed cohomology of $V$ and $Q(1)$ by the local vanishing
at $M_0$. The same identification for arbitrary $L$ would
discard the extra stalks.

\subsection{Control of the closed group}

\begin{proposition}\label{prop:addedfinite}
For arbitrary squarefree additions $L$ and every $r\ge1$,
the natural map to the finite closed arithmetic group is an
isomorphism
\begin{equation}\label{xa:finite}
 Y_L/\omega_rY_L\xrightarrow{\ \sim\ }
 H^2_{\et}(\ZZ[\mu_{Mp^r},1/p],\Zp(2))^+_\theta,
 \qquad \omega_r=(1+T)^{p^{r-1}}-1.
\end{equation}
It respects the Shapiro identifications \eqref{xa:sh}.
\end{proposition}
\begin{proof}
Multiplication by $\omega_r$ is injective on every $U_i$.
It suffices to check this after inverting $p$ since $U_i$ is
$\cO$-free. The quotient by $\omega_r$ can then be tested on
the characters of a finite group. On each character $c_i$
has the value $1-\ell_i\zeta$ for a root of unity $\zeta$,
which cannot vanish. This proves surjectivity of the endomorphism
after inverting $p$, hence injectivity by finite dimensionality.
The same calculation shows that $c_i$ is regular on
$\Lambda_{L-\{i\}}/(\omega_r)$.

Consequently \eqref{xa:locseq} remains exact modulo $\omega_r$.
Its middle term specializes to the finite open group by
\eqref{xa:cc}. Its last term specializes to the finite local
quotients by the formula $H^1(I_i,V)=V_{D_i}(-1)$, since
coinvariants commute with passage to the quotient.
At finite level the local cone still has zero cohomology in
degree one by regularity of $c_i$ just proved.
The kernel is therefore the finite closed group by the same
localization sequence. All arrows come from coefficient
projection and localization, giving the asserted compatibility.
\end{proof}

\section{Ordinary homology and the Eisenstein quotient}\label{sec:addedgeom}

We work at $M=M_L$ and $n=Mp^r$ with $r\ge1$. Our aim is to
recover the ideal $\mathfrak J_L$ of \eqref{eq:addedideal} from
periods around the cusps and to determine the map that realizes
the Eisenstein quotient. All surviving cusp orbits contribute
to the ideal. The first local coordinate at $p$, studied in
Section~\ref{sec:G}, uses only the projection to the cusps over
zero. The distinction already appears in the boundary sequence.

\subsection{Hecke actions and lattices}
The curve $Y_1(n)$ parametrizes elliptic curves with a point of
order $n$, and $X_1(n)$ is its compactification. We use the dual
operators $T^*(\ell)$ on cohomology corresponding to the Hecke
action on homology \cite[1.2.3, 1.2.5]{FK}. For $\ell\mid Mp$ we
write $U_\ell=T^*(\ell)$. The action of $[d]$ on cohomology is
$\langle d\rangle_{\rm FK}^{-1}$, where $\langle d\rangle_{\rm FK}$
denotes pullback by the diamond automorphism of \cite[1.2.2]{FK}.

The subscript $\mathrm{loc}$ will include three operations.
We first take the image of the ordinary idempotent
$\lim_{j\to\infty}U_p^{j!}$ and then the $\theta$-component.
Finally we localize at the maximal ideal containing the Eisenstein
relations
\[
 T^*(\ell)-1-\ell[\ell]\quad(\ell\nmid Mp),\qquad
 U_\ell-1\quad(\ell\mid Mp).
\]
The full and cuspidal ordinary Hecke algebras on this summand
are denoted by $\widetilde A$ and $A$, respectively. Each is
the inverse limit of its images in weight two. The displayed
relations generate the ideal $I\subset A$, and we write $u=1-U_p$.
The closed and open cohomology lattices are
\[
 \TT=\varprojlim_r H^1_{\et}(X_1(n)_{\overline{\QQ}},\Zp(1))_{\rm loc},
 \qquad
 \widetilde{\TT}=\varprojlim_r H^1_{\et}(Y_1(n)_{\overline{\QQ}},\Zp(1))_{\rm loc}
\]
with trace transition maps. We fix embeddings of $\overline{\QQ}$
into $\mathbb C$ and $\overline{\Qp}$ for the comparison with Betti
cohomology and for restriction at $p$. The compatible roots
$(\zeta_{p^a})_{a\ge1}$ fix our generator of $\Zp(1)$. In
Poincar\'e duality the path class occurs on the left, as in
\eqref{g:pd}.

For complex conjugation $\varsigma$, the plus projector is
$(1+\varsigma)/2$. Under these identifications
\[
       S=\TT^+,\qquad \widetilde S=\widetilde{\TT}^+,\qquad P=S/IS .
\]
The first two modules are the plus parts of absolute homology
and of homology relative to the cusps, respectively.

The tower and its Hecke action come from Hida's ordinary theory
\cite{HidaG,HidaI}. Mazur and Wiles \cite{MW86} also studied the
Galois representations in families. Ohta developed the ordinary $p$-adic
Eichler--Shimura isomorphism and duality for this tower
\cite{Oh95,Oh99,Oh00}. His work on Eisenstein congruence modules
and companion forms \cite{Oh03,Oh05,Oh07} underlies the description of
the Eisenstein component. Lafferty \cite{Lafferty} treats the
characteristic ideal of the Eisenstein quotient at more general
levels, as discussed in \cite[pp.~7, 10]{Lens}.

The character convention in \cite[1.5.2]{FK} sends the group
element of $d$ to $[d]^{-1}$. Thus the character of $\Delta'$ in
that convention is $\theta^{-1}$.

\subsection{The localized boundary}

Write $q_{\rm an}=e^{2\pi iz}$. The zero cusps have Tate
marking $q_{\rm an}^{x/n}$ for $x$ a unit modulo $n$ up to sign.
They are rational. We use $J_0$ for a subset of the added primes
to avoid confusion with the homology module $S$.
We denote by $C_r$ the localized boundary in relative homology at
level $n$. The degree condition on divisors disappears under
$e_\theta$ since $\theta\ne1$. A cusp label $(x,b)$ has
$x\bmod n$ and $b\bmod D_x$, where $D_x=(x,n)$ and
$(b,D_x)=1$. Labels are taken up to simultaneous sign. For a
fixed divisor $D_x$ we call the set of these cusps a stratum.

\begin{lemma}\label{lem:addedboundary}
Projection to the strata $D_x=d_{J_0}$, $J_0\subseteq E$, identifies
the localized boundary with
\[
 C_r=\bigoplus_{J_0\subseteq E}\Lambda_r v_{J_0},
 \qquad v_{J_0}=e_\theta[(d_{J_0},1)] .
\]
The cusp in the formula for $v_{J_0}$ denotes its image in
the projected boundary. These coordinates are compatible with
trace and the group ring projections. The projection $\pi_0$ to the coefficient of $v_\varnothing$
is a Hecke quotient, with Eisenstein action. Arithmetic Frobenius
at $p$ acts as $U_p$ on $C_r$.
\end{lemma}

\begin{proof}
The trace and pullback formulas of \cite[1.3.2--1.3.5]{FK}
act on the coefficients $h(x,b)$ of a boundary divisor as follows.
\begin{align*}
 (T^*(q)h)(x,b)&=q h(q^{-1}x,b)+h(x,q^{-1}b)
                                      &&(q\nmid n),\\
 (U_\ell h)(x,b)&=h(x,\ell^{-1}b)
                                      &&(\ell\mid n,\ \ell\nmid D_x),\\
 (U_\ell h)(x,b)&=\sum_{\ell x'=x}\ell\,\frac{D_{x'}}{D_x}h(x',b)
                                      &&(\ell\mid D_x).
\end{align*}
Indeed, the order in $q_{\rm an}^{1/n}$ is $D_x$ times the
order in a uniformizer. In the last line each pullback on this
cover has degree $\ell$. In the middle line the degree on the
trace side contributes no factor to the order. The common change
of sign from orders to homological boundaries has no effect here.

On the kernel of projection to the strata with $p\nmid D_x$,
the operator $U_p$ is nilpotent modulo $p$. For $0<v_p(D_x)<r$
the input has valuation one less. At valuation $r$, any term of
the same valuation has coefficient $p$. The ordinary part is
therefore identified by projection with the strata $p\nmid D_x$.
On these strata $U_p$
permutes the $b$-labels by multiplication by $p$. This agrees
with arithmetic Frobenius, since these cusps have Tate markings
$q_{\rm an}^{x/n}\zeta_n^b$ and the root of unity label is taken
modulo $D_x$.

If $0<v_\ell(D_x)<v_\ell(M)$, the diamond action at $\ell$
factors through modulus
$\ell^{\max(v_\ell(D_x),v_\ell(M)-v_\ell(D_x))}$.
This is impossible for $\ell\mid M_0$ by the definition of $M_0$.
The added primes have exponent one. Thus $D_x$ and $n/D_x$
are coprime on every remaining stratum. Each is a single orbit
of the diamonds, free modulo the common sign.

On a simple constituent in characteristic $p$, denote the
characters on the $b$-label and the $x/D_x$-label by $\alpha$
and $\beta$, respectively. For every prime $q\nmid n$,
\[
 \alpha\beta=\bar\theta,\qquad
 \alpha(q)+q\beta(q)=1+q\bar\theta(q).
\]
Dirichlet's theorem and independence of characters give
$\{\alpha,\omega\beta\}=\{1,\omega\bar\theta\}$ with multiplicity.
If $\alpha=\omega\bar\theta$, this last character is unramified
at $p$ since $p\nmid D_x$. Its value at Frobenius is not $1$
by residual distinguishability. This contradicts $U_p=1$
on the constituent. Hence $\alpha=1$ and $D_x=d_{J_0}$ for
some $J_0\subseteq L$. In particular complex conjugation acts
trivially on these projected strata. Indeed it changes $b$ to
$-b$ by a diamond of order at most two supported on $J_0$.

Before localization at the bad primes we project to the quotient
of the boundary supported on $D_x=d_{J_0}$ for $J_0\subseteq L$.
The kernel is stable since every contributing input divisor
divides the output divisor. On this quotient the operators act by
\begin{align*}
 T^*(q)v_{J_0}
  &=([q]_{J_0}+q[q]_{-J_0})v_{J_0} &&(q\nmid n),\\
 U_{\ell_i}v_{J_0}
  &=
  \begin{cases}
    \ell_i[\ell_i]_{-J_0}v_{J_0},&i\in J_0,\\
    [\ell_i]_{J_0}v_{J_0}+m_i n_i v_{J_0\cup\{i\}},&i\notin J_0 .
  \end{cases}
\end{align*}
For $\ell\mid M_0p$ the diagonal action is $[\ell]_{J_0}$.
Here $[q]_{J_0}$ uses just the factors in $J_0$, and the complementary
symbol uses all remaining factors. In the off-diagonal term the
first label is multiplied by $\ell_i$ and the second runs through
all unit lifts modulo $\ell_i d_{J_0}$. The sum of their diamonds
on this block is $m_i n_i$. The same-stratum term when $i\in J_0$
has the factor $\ell_i$ from the order in a local parameter.

In order of increasing cardinality the actions are triangular.
The diagonal character at $i\in J_0$ is
$\ell_i\bar\theta(\ell_i)$ on reduction. Thus all the Eisenstein
relations hold on the residual diagonal exactly when $J_0\subseteq E$.
Projection to these strata is a quotient of the boundary with its
Hecke action. Indeed an output with divisor $d_{J_0}$ uses only
inputs with divisors dividing $d_{J_0}$. All composition factors
of this quotient have the desired maximal ideal, and none in the
kernel do. This proves the assertion over $\cO$ by localization and
Nakayama's lemma. In particular the empty stratum is itself a
quotient. Under the level map the marking at level $pn$ is multiplied
by $p$, so the retained labels reduce to those at $n$. Pushforward
of a geometric cusp has coefficient one. This proves compatibility
with trace.
\end{proof}

For $C=\varprojlim_r C_r$ the relative homology sequence gives
\begin{equation}\label{eq:addedboundary}
 0\longrightarrow\TT\longrightarrow\widetilde{\TT}
 \xrightarrow{\partial} C\longrightarrow0,
 \qquad C=\bigoplus_{J_0\subseteq E}\Lambda v_{J_0}.
\end{equation}
Here exactness follows by taking inverse limits of compact modules.
We put $\partial_0=\pi_0\partial$. The coefficient of $v_\varnothing$
is the zero cusp quotient, with the cusp of marking $q_{\rm an}^{x/n}$
corresponding to $[x]_n$ after projection. Its translates span
$\Lambda_r$ integrally. A divisor supported on these cusps can
acquire other components under $U_{\ell_i}$.
We denote the character on $\pi_0 C$ by
$\epsilon:\widetilde A\twoheadrightarrow\Lambda$. The Eisenstein
relations generate $\ker\epsilon$, since the prime operators
generate $\widetilde A$ over $\La$.

\subsection{Control and duality over the group ring}

\begin{proposition}\label{setup:control}
The modules $\TT,\widetilde{\TT},A,\widetilde A$ are finite free
over $\La$. Their specializations modulo $(1+T)^{p^{r-1}}-1$
are the corresponding weight two objects at level $Mp^r$.
There is an ordinary exact sequence of $A[G_{\Qp}]$-modules
\begin{equation}\label{eq:ordinary}
 0\longrightarrow\TT_{\subm}\longrightarrow\TT
           \longrightarrow\TT_{\quo}\longrightarrow0 .
\end{equation}
The open curve has the same submodule. We have Hecke module
isomorphisms
\[
 \TT_{\subm}\simeq A,\qquad
 \TT_{\quo}\simeq A^\vee,\qquad
 \widetilde{\TT}_{\quo}\simeq\widetilde A^\vee,\qquad
 C^\vee=\Hom_{\La}(C,\La).
\]
Both ordinary quotients are unramified, and arithmetic Frobenius
acts by $U_p$ on each. The element $u$ acts injectively on $A$,
$\TT$ and $\TT_{\quo}$.
\end{proposition}

\begin{proof}
We start over $\Lambda_{\rm wt}$. Freeness over this ring and weight
two control follow from \cite[1.5.4, Propositions 1.5.5 and 1.5.8]{FK},
after extension of scalars and the indicated idempotents.
The local sequences, the module isomorphisms over the small
weight ring and the assertion on closed Frobenius follow from
\cite[1.7.2, 1.7.6--1.7.13, Proposition 1.8.1]{FK} by ordinary
Eichler--Shimura and Hida duality. Identification of an unramified
module with its module of periods uses a choice of normal bases.
We use only the resulting Hecke module isomorphisms.
For the comparison of duals let $\lambda_1:\La\to\Lambda_{\rm wt}$
take the coefficient of $1\in H$. Composition with $\lambda_1$
is an isomorphism
\[
 \Hom_{\La}(C,\La)\xrightarrow{\sim}
                   \Hom_{\Lambda_{\rm wt}}(C,\Lambda_{\rm wt}).
\]
Its inverse sends $f$ to $x\mapsto\sum_{h\in H}f([h]^{-1}x)[h]$.
This proves the asserted description over $\La$. Injectivity of $u$
is \cite[Proposition 3.3.2]{FK}, formulated for arbitrary tame level
prime to $p$.

\smallskip
\noindent\emph{Freeness over the full weight ring.}
The last clause of \cite[1.6.5]{FK} imposes $p\nmid\varphi(M)$.
We supply a separate argument. At level $n=Mp$ the group $H$
acts freely on the complex curve $Y_1(n)$. Indeed, a nonidentity
element of $H$ has order a power of $p$ on the marking, whereas
the order of an automorphism of a complex elliptic curve fixing the
origin divides $4$ or $6$.
The action is free at cusps as well. A cusp is indexed by
$(a,b)$ with $a$ taken modulo $n$, $b$ modulo $D_a=\gcd(a,n)$
and $(b,D_a)=1$, up to simultaneous sign
\cite[1.3.2--1.3.4]{FK}. If $h$ fixes it, then
\[
        ha\equiv\pm a\bmod n,\qquad hb\equiv\pm b\bmod D_a
\]
with the same sign. The component at $p$ of $h$ is $1$, forcing
the positive sign. At each $\ell\mid M$ one congruence gives
$h\equiv1\bmod\ell$. The kernel of reduction on
$(\ZZ/\ell^{v_\ell(M)})^\times$ is an $\ell$-group, so $h=1$.

A finite equivariant triangulation of the compact curve with the cusps
as vertices gives complexes of projective $k[H]$-modules. For the open
curve one may use the complement of small invariant cusp discs.
One obtains such triangulations by subdividing the quotient by the
finite diamond group at the branch values and lifting the cells.
The projector $e_\theta$ kills $H^0$ and, for the compact curve,
$H^2$, since $\theta\ne1$. Only $H^1$ survives. In a bounded complex
of projectives over $k[H]$ with this property the remaining cohomology
is projective. Indeed one splits successively from the top by
projectivity and from the bottom by injectivity of finite projectives
over the symmetric algebra $k[H]$. The ordinary and local projections
on cohomology preserve projectivity. As $k[H]$ is local, the resulting
modules are free.

Integral Betti cohomology here is torsion free. By comparison and
weight two control the modules just computed are the reductions of
$\TT,\widetilde{\TT}$ modulo $(p,T)$. Lifts of a $k[H]$-basis
define a surjection from a free $\La$-module by Nakayama's lemma.
The two sides are free of equal rank over $\Lambda_{\rm wt}$, so the
map is an isomorphism. Finally both ordinary quotients are
$\Lambda_{\rm wt}$-free by the dual descriptions, and we check
below that they are direct summands over $\La$.

For $g\in G_{\Qp}$ let $\nu(g)$ be its unramified $\Zp$-coordinate,
normalized by $\nu(\Fr_p)=1$. On the ordinary closed quotient
$g$ acts by $a_1(g)=U_p^{\nu(g)}$. On the submodule the scalar is
\[
       a_2(g)=\kappa_p(g)[a(g)]U_p^{-\nu(g)} .
\]
Indeed the determinant after the twist in \eqref{eq:ordinary}
is $\kappa_p(g)[a(g)]$ by \cite[1.7.14]{FK}. The identity on the
total quotient ring gives the identity on the free $A$-line.
We choose $g_0$ with $(\bar\theta\omega)(g_0)\ne1$.
Then $a_2(g_0)-a_1(g_0)$ is a unit. The two factors
$\rho(g_0)-a_i(g_0)$ have product zero, where $\rho$ denotes
the action on $\TT$. Thus the projector onto $\TT_{\subm}$ is
\[
          e_2=\frac{\rho(g_0)-a_1(g_0)}{a_2(g_0)-a_1(g_0)} .
\]
This proves that $A$ and $\TT_{\quo}$ are finite projective,
hence free over $\La$. Quotienting \eqref{eq:addedboundary}
by the common ordinary submodule on the two curves gives
\begin{equation}\label{setup:qboundary}
 0\longrightarrow\TT_{\quo}\longrightarrow
 \widetilde{\TT}_{\quo}\longrightarrow C\longrightarrow0.
\end{equation}
This sequence splits over $\La$ since $C$ is free. Duality over
$\Lambda_{\rm wt}$ and the coefficient-of-one formula therefore
give freeness of $\widetilde A$ over $\La$.

\smallskip
\noindent\emph{Frobenius on the open quotient.}
The equality $\Fr_p=U_p$ on the open ordinary quotient requires
one more argument. For a prime $q\ge7$ with $q\nmid Mp$ put
\begin{equation}\label{eq:addedpol}
 \mathcal P_q=
 \prod_{J_0\subseteq E}
       \big(T^*(q)-[q]_{J_0}-q[q]_{-J_0}\big).
\end{equation}
It kills $C$ by Lemma~\ref{lem:addedboundary}. On every closed
weight two lattice its determinant is nonzero. In a complex
embedding the good eigenvalues on cusp forms have absolute value
at most $2\sqrt q$ by the Ramanujan bound in weight two. The
subtracted quantity has absolute value at least $q-1>2\sqrt q$.
This argument includes oldforms. It proves injectivity on
the closed ordinary quotient by finite level control and passage
to the limit. Now $\Fr_p-U_p$ kills the closed ordinary quotient
and has image in it by Lemma~\ref{lem:addedboundary}. Its image
is killed by $\mathcal P_q$, so it is zero.
\end{proof}

The same projector formula defines $e_2$ on the open curve.
Indeed the kernel in its ordinary sequence is still the closed
ordinary submodule. The expression for $a_2$ in $\widetilde A$
acts on it through $A$, and $a_1$ acts on the open quotient by
the preceding Frobenius calculation. Their difference remains a unit. The complementary
idempotent $e_1=1-e_2$ identifies its image with the ordinary
quotient by projection. These are decompositions of Hecke modules.
The chosen inclusion of the quotient need not respect $G_{\Qp}$.

\subsection{The Eisenstein period and the congruence ideal}
We compute the congruence ideal from a primitive vector in the open
lattice. This order of argument fixes the map to the Eisenstein
quotient before any description of the latter as a cyclic module.
\smallskip
\noindent\emph{The period.}
Before projection to $\theta$, the Eisenstein series has
coefficients in $\QQ[(\ZZ/n)^\times/\{\pm1\}]$. With
$\eta_n^{\rm full}$ denoting the sum in \eqref{eq:eta} before
projection, the series is
\[
 E_n=\eta_n^{\rm full}+\sum_{j\ge1}\left(\sum_{\substack{d\mid j\\(d,n)=1}}
             d[d]\right)q_{\rm an}^j .
\]
We integrate coefficient by coefficient before the $p$-adic
projection. A class in compactly supported cohomology corresponds
by duality to a cycle $\gamma$ on the open curve. Its period is
\begin{equation}\label{eq:period}
             \Phi_r(\gamma)=-2\int_\gamma E_n(z)\,dz .
\end{equation}
The twisted pairing explains both the factor $-2$ and the
integrality of the projected period in $\Lambda_r^\iota(1)$.
For a compactly supported class $x$ and a class $y$ on the open
curve, the pairing at level $r$ is
\[
 \langle x,y\rangle_r=
 \sum_{d\in(\ZZ/n)^\times}
     \Tr\big(x\cup\langle d\rangle\tau_n U_p^r y\big)[d].
\]
Here $\langle d\rangle$ acts as $[d]$, $\tau_n z=-1/(nz)$ and
$\Tr$ is the cohomological trace. We use the full group ring
pairing of \cite[1.6.2--1.6.3, 1.6.7]{FK}, with the compactly
supported argument on the left.
Equivalently one takes the negative of the open-by-compact
pairing in \cite[1.6.7]{FK}, with the inputs interchanged.
The formula follows by graded commutativity, adjunction and
$\tau_n[d]=[d]^{-1}\tau_n$. The factor $U_p^r$ gives trace compatibility.

We check perfectness at finite level.
Before block projection the coefficient of $1$ is
$\Tr(x\cup\tau_n U_p^r y)$. Ordinary Poincar\'e duality pairs
compact support with open cohomology. The adjoint of $U_p$ is
$\tau_n U_p\tau_n^{-1}$, so $\tau_n$ sends the ordinary
part to the part for the adjoint projector. Also $U_p^r$ is
invertible on the ordinary part. Hecke self-adjointness for the
twisted pairing then permits localization on both arguments.
On $e_\theta$ the coefficient of $1$ in $\Lambda_r$ is
$|\Delta'|$ times the original identity coefficient. This is a
unit multiple, and $\Lambda_r$ is self-dual over $\cO$ by this
coefficient functional. Thus the compact lattice is the
$\Lambda_r$-dual of the open one, with twist $\iota(1)$.
The transition maps on the pairings are group ring projections.
By weight two control and freeness of $\widetilde{\TT}$, the
inverse limit identifies the compact lattice with the corresponding
$\La$-dual. No averaging over $H$ occurs.

For the period we pair $x=\operatorname{PD}(\gamma)$ with
$y=\kappa(g^{-1})$, where $g=g_{0,1/n}$ is the Siegel unit.
The class $y$ is Eisenstein with $U_p=1$, so $U_p^r$ fixes it.
If $E_{n,1}$ denotes the coefficient of the identity in the group
ring modulo sign, then \cite[(6)]{Lens} gives
\[
       \frac{1}{2\pi i}\,d\log(g\circ\tau_n)=-E_{n,1}(z)\,dz .
\]
With the Kummer convention of Section~\ref{sec:G}, the form for
$\kappa(g^{-1})$ is $+d\log(g)/(2\pi i)$. After applying $\tau_n$,
each of the terms $d=1,-1$ therefore contributes
$-\int_\gamma E_{n,1}(z)\,dz$ to the identity coefficient.
Diamond translation gives the other coefficients and proves
\eqref{eq:period}. Smoothing makes the unit class integral on
this component, as explained below and before \eqref{g:period}.

\begin{lemma}\label{setup:primitive}
The system $t_g=(\kappa(g_{0,1/n}^{-1}))_r$ on the block belongs
to $\widetilde{\TT}$. It is fixed by Galois, has Hecke action
$\epsilon$, and satisfies $\partial_0(t_g)=-\eta$.
Its image in $\widetilde{\TT}_{\quo}$ is primitive over $\La$.
Its full boundary is
\begin{equation}\label{eq:addedsiegel}
 \partial t_g=-\sum_{J_0\subseteq E}
       m_{J_0} n_{J_0}\eta_{L-J_0}v_{J_0}.
\end{equation}
\end{lemma}
\begin{proof}
The projected classes $\kappa(g_{0,1/n}^{-1})$ form an integral
system $t_g$. Indeed, the exclusion of $\theta=\omega^{-2}$ gives
a residue class $c$ with $c^2\theta(c)\not\equiv1\bmod p$.
We may take $c$ prime to $6Mp$ by the Chinese remainder theorem.
The smoothing factor $c^2-[c]^{-1}$ is then a unit in $\La$.
Indeed its reduction is $c^2-\bar\theta(c)^{-1}\ne0$.
The smoothed class of the inverse unit is this factor times $t_g$,
by the diamond convention and \cite[2.1.1--2.1.2]{FK}.
Since $p\mid n$, every preimage of a point of order $n$ under multiplication by $p$ has
order $pn$. Trace therefore sums over all $p^2$ preimages.
The distribution relation \cite[2.1.2]{FK} for the smoothed unit
gives compatibility in the tower.

The Siegel unit on the universal marking is defined over $\QQ$
in rational units, and its smoothed version is integral.
At a cusp $(a,b)$ the order of $g_{0,1/n}$ is
$n B_2(a/n)/(2D_a)$ with $0\le a<n$.
The three formulas for the boundary action, together with the
Bernoulli distribution relation, show that the orders have
Eisenstein action. For example, when $\ell\mid D_a$, the sum
of $B_2(a'/n)$ over $\ell a'=a$ is $\ell^{-1} B_2(a/n)$.
The same action holds on the class, since a difference with
zero orders lies in the Galois invariants of the closed Tate
module. Those invariants vanish by finiteness of the rational
torsion of the Jacobian. Thus the ordinary and Eisenstein
projections preserve the class after the block projection.
The order of $g_{0,1/n}$ at the Tate marking $q_{\rm an}^{b/n}$
is $nB_2(b/n)/2$. The inverse unit negates this order and
\eqref{g:order} negates it again. Hence $\partial_0(t_g)_r$
has coefficient $nB_2(b/n)/2$ at $[b]_n$, with one term per sign class.
This yields $\partial_0 t_g=-\eta$.

More generally, for $J_0\subseteq E$ set $D_*=d_{J_0}$ and $m=n/D_*$.
The order formula and \eqref{g:order} give
the coefficient at $v_{J_0}$ as
\[
 \frac m4\sum_{z\in(\ZZ/m)^\times}
 \sum_{b\in(\ZZ/D_*)^\times} B_2(z/m)[(z,b)].
\]
Here $(z,b)$ is the diamond with the indicated components.
The factor $1/4$ includes division by two for the common sign.
The inner sum contributes $m_{J_0}n_{J_0}$ to the lift of the
$z$-diamond. The outer sum with its scalar gives
$-\eta_{L-J_0,r}$. Multiplication by $n_{J_0}$ makes the choice of
lifts immaterial.

Suppose $t_g\in\mathfrak n\widetilde{\TT}$. At $n=Mp$ the
operator $N_H=\sum_{h\in H}[h]$ kills the augmentation ideal of
$H$, and $T$ acts as zero. Multiplication by $N_H$ and reduction
modulo $p$ would therefore give
\[
 \sum_{a\in(\ZZ/n)^\times/\{\pm1\}}
       \bar\theta(a)\,\kappa({}_cg_{0,a/n})=0
       \quad\text{in }H^1_{\et}(Y_1(n)_{\overline{\QQ}},k(1)).
\]
Here we multiplied first by the smoothing unit $c^2-[c]^{-1}$.
The coefficient follows by reindexing $e_\theta N_H$ by the
inverse diamond, and the factor $2/|\Delta'|$ has been removed.

We choose an $\mathbb F_p$-linear functional $\lambda:k\to\mathbb F_p$
nonzero on $-c^2+\bar\theta(c)^{-1}$. For each $a$ we take an integer
$r_a$ lifting $\lambda(\bar\theta(a))$. By Kummer theory the function
\[
                 \prod_a({}_cg_{0,a/n})^{r_a}
\]
would then be a $p$-th power in the geometric function field.
The root would be defined over a finite extension $K$ of $\Qp$,
after the chosen embedding and enlargement to include $\mu_n$.
Evaluation on the Tate curve with $q_{\rm an}=z^n$ and marking
$z$ embeds this function field over $K$ in
$\operatorname{Frac}(\cO_K[[z]])$. Indeed the Tate curve and
marking are defined over $\cO_K[[z]][1/z]$ and the map is
dominant by the nonconstant $j$-invariant.

After division by its initial monomial and leading constant, the
product is a unit of $\cO_K[[z]]$ with constant coefficient $1$.
The Tate product in \cite[2.1.1--2.1.2]{FK} gives its linear
coefficient modulo the maximal ideal as
\[
                 -c^2 r_1+r_{c^{-1}}
              =\lambda(-c^2+\bar\theta(c)^{-1})\ne0 .
\]
In fact the factors at $a$ begin, after normalization, with
$(1-z^a)(1-z^{n-a})$ for $0<a<n$ up to factors of order at
least two in the unit expansion. Smoothing takes the $c^2$-th
power and divides by the corresponding product at $ca$.
If a root existed, its order would be one $p$-th of the initial
order and its leading constant would be a root of the leading
constant. The normalized root would be integral over
$\cO_K[[z]]$, hence a unit of that ring by normality.
Reduction to characteristic $p$ makes the nonzero linear
coefficient impossible. This proves primitivity in
$\widetilde{\TT}$. Finally $e_2 t_g=0$ because $g_0$ fixes
$t_g$ and $U_p t_g=t_g$. The direct summand $e_1\widetilde{\TT}$
therefore contains the same primitive vector.
\end{proof}

\begin{proposition}\label{prop:addedgeom}
The map $\Lambda\to A/I$ identifies $A/I$ with
$R=\Lambda/\mathfrak J_L$. The period \eqref{eq:period} induces
a surjection $\phi:\TT\to Q=R^\iota(1)$ and an exact sequence
of $R[G_{\QQ}]$-modules
\begin{equation}\label{eq:eis}
 0\longrightarrow P_L\longrightarrow\overline{\TT}=\TT/I\TT
        \xrightarrow{\phi}Q\longrightarrow0,
 \qquad P_L=S/IS .
\end{equation}
The action on $P_L$ is trivial. The section at $p$ is unique
and is induced by $\TT_{\subm}$. Projection identifies $S$
and $\widetilde S$ with the respective ordinary quotients.
These statements specialize to every $r\ge1$, with
$R_r=\Lambda_r/\mathfrak J_L\Lambda_r$.
\end{proposition}

\begin{proof}
Dualizing the sequence of ordinary quotients gives
\[
 0\longrightarrow C^\vee\longrightarrow\widetilde A
   \longrightarrow A\longrightarrow0.
\]
The last arrow is $\widetilde A$-linear. It is therefore
restriction followed by multiplication by the image of $1$.
Surjectivity makes that image a unit of $A$. In
$\widetilde A^\vee$ the class $t_g$ is $v\epsilon$ for
$v\in\Lambda^\times$, since it is primitive and killed by
$\ker\epsilon$. Thus $v\epsilon(C^\vee)$ consists of the
evaluations of all boundary functionals on $\partial t_g$.
Each coefficient of \eqref{eq:addedsiegel} can be evaluated
independently. Since $v$ and all $m_{J_0}$ are units, we find
\[
 \epsilon(C^\vee)=\mathfrak J_L,\qquad
 A/I=\widetilde A/(C^\vee+\ker\epsilon)=\Lambda/\mathfrak J_L .
\]

In particular the two maps from $\widetilde A$ to $R$, through
$A$ and through $\epsilon$, agree. By the twisted perfect pairing,
the kernel of the projection from compactly supported to closed
cohomology is the dual of $C$ with twist $\iota(1)$.
The image of this kernel under the period is the same ideal with
that twist. Primitivity gives surjectivity of the period on the
whole compact lattice. Reduction now gives $\phi$, with the
specified period normalization.
If $R=0$, the localized cuspidal algebra vanishes by Nakayama's
lemma. Then the open lattice is $C$ and is entirely plus.
In this case the ordinary submodule vanishes and projection
identifies the open plus part with the open ordinary quotient.
If $R\ne0$, then $A$ is local with maximal ideal
$\m=I+\mathfrak n A$ and residue field $k$.
We take $1\in R$ with the fixed Tate generator as basis of $Q$.
Galois and Hecke equivariance of $\phi$ follow from the twisted
pairing and the transformation properties of $t_g$.

For $R\ne0$ the map $\phi$ vanishes on $S$ by parity and
on $e_1\TT$ by the $g_0$-eigenvalue, since $U_p=1$ on $Q$.
Its restriction to $e_2\TT\simeq A$ thus induces an isomorphism
modulo $I$. As $\phi$ is onto and vanishes on the plus part,
$\TT^-\to e_2\TT$ is surjective modulo $I$. Nakayama's lemma
gives surjectivity over $A$. The two modules have the same rank over
$\Lambda_{\rm wt}$. To check the ranks, specialize at $T=0$ and invert $p$.
The weight two space is a sum of two-dimensional Galois
representations with their degeneracy multiplicities. Each has
one eigenvalue of each sign under complex conjugation, by the
determinant formula of \cite[1.7.14]{FK}. Thus $\TT^-$ has
half the rank of $\TT$, as does $e_2\TT$ by \eqref{eq:ordinary}. Hence the projection
is an isomorphism. Since $\TT^-$ maps isomorphically onto
$e_2\TT$ and $e_2 S\subseteq I e_2\TT$, projection
$S\to\TT_{\quo}$ is surjective modulo $I$ and therefore
surjective. Equality of ranks again gives an isomorphism.
The open assertion follows by comparing the plus part of
\eqref{eq:addedboundary} with \eqref{setup:qboundary}.
In particular
\[
                   S\simeq A^\vee,\qquad
                   \widetilde S\simeq\widetilde A^\vee .
\]
Both are faithful over their respective Hecke algebras by
biduality, which also gives $\End_A(S)=A$ and
$\End_{\widetilde A}(\widetilde S)=\widetilde A$.

These identifications give the asserted exact sequence.
For every good prime $q$ the relation
\[
 \rho(\Fr_q)^2-T^*(q)\rho(\Fr_q)+q[q]=0
\]
holds on the lattice by \cite[1.7.14]{FK}. In weight two the
same quadratic acts on every degeneracy copy, so this step
requires no semisimplicity of the bad operators. Modulo $I$,
continuity and Chebotarev give the relation with roots
$1,\delta_R(g)=\kappa_p(g)\overline{[a(g)]}$ for every $g$.
On the kernel $P_L$ of $\phi$, the actions of $g$ and
$\varsigma g$ coincide and the two values of $\delta_R$ are
opposite. Subtraction gives trivial Galois action.
The section at $p$ is the inverse on the ordinary submodule,
unique by the distinct residual eigenvalues. Finally the extension
splits as a sequence of $R$-modules because $Q$ is free of rank one.
Hence it stays exact at finite level. The period and the ideal
specialize by their formulas above. Remark~\ref{rem:addedfraction}
relates this description to the fractional ideal in \cite{Lens}.
\end{proof}

We write $t_p:\overline{\TT}\to P_L$ for the projection
along the local section at $p$. This choice agrees with Steps 1
and 2 of \cite{Lens}.

\subsection{Comparison of period generators}

\begin{remark}\label{rem:addedfraction}
We compare both the ideal and its period generator with
\cite[pp.~9--11]{Lens}. At level $r$ put
\[
 \mathcal F_r=\sum_{J_0\subseteq E}
  \Lambda_r\frac{n_{J_0}\eta_{L-J_0,r}}{\eta_{L,r}}
             \subset\Lambda_r[1/p].
\]
The denominator is invertible over $\Lambda_r[1/p]$ by the
Bernoulli formula. The omitted Euler factors are nonzero since
$\ell\zeta\ne1$ for a root of unity $\zeta$.
In the rational common Eisenstein eigenspace, the empty
coefficient determines all others. Indeed for a nonempty $J_0$
and $i\in J_0$ the relation $U_{\ell_i}=1$ determines the
$J_0$-coefficient from that of $J_0-\{i\}$ since
$1-\ell_i[\ell_i]_{-J_0}$ is invertible over $\Lambda_r[1/p]$.
Formula \eqref{eq:addedsiegel} supplies every such rational
vector by scaling. The possible integral vectors therefore have
empty coefficients in $\mathcal F_r^{-1}$, and every element
of this inverse occurs. For any full lattice $F$ stable under
$\Lambda_r$, the condition $xF\subseteq\Lambda_r$ is equivalent
to $[1](xF)\subseteq\cO$ by translation. Thus the inverse
fractional ideal here is the lattice dual for the coefficient of
one, and $(F^{-1})^{-1}=F$. Here $[1](y)$ denotes the
coefficient of the identity in the finite group ring over
$\cO$ after the $\theta$-projection.
Sharifi's formula gives
$\eta_{L,r}(\mathcal F_r^{-1})^{-1}\cap\Lambda_r
 =\mathfrak J_L\Lambda_r$. This check only uses biduality at
finite level.

For the quotient map itself, the Kummer class of
$g_{0,1/n}^{-1}$ in Step~1 of \cite{Lens} is our $t_g$ at this
level. It is integral on our block by the smoothing unit of
Lemma~\ref{setup:primitive}. Restricting a functional on the
full open lattice to Sharifi's modified lattice does not change
its evaluation at $t_g$. Two compactly supported lifts of a
closed class differ by a boundary functional and therefore give
the same evaluation modulo $\mathfrak J_L\La_r$. This identifies
the two quotient maps, including the generator. The sign of
$\partial t_g$ in \eqref{eq:addedsiegel} comes from passage
from orders to homological boundaries, as in \eqref{g:order}.
\end{remark}

\begin{remark}
We also compare with the earlier quotient map on the components
treated in \cite[Proposition 2.35 and Remark 2.36]{Sh21}.
Here $L=\varnothing$ and $H=1$. Write $b$ for the element of
$\widetilde A$ corresponding to the basis of $C^\vee$ dual to
$v_\varnothing$. We have $v\epsilon(b)=-\eta$ for the unit $v$
in the proof of Proposition~\ref{prop:addedgeom}.
The element $b$ kills $\TT$ and acts by
$\epsilon(b)$ on the quotient line. Thus $b\widetilde{\TT}$
is generated by $t_g$, since $b t_g=\epsilon(b)t_g$ and
$\partial_0t_g=-\eta$. More explicitly, if $\partial_0 y=1$
then $t_g+\eta y\in\TT$. Applying $b$ and cancelling the
regular element $\eta$ gives $b y=v^{-1}t_g$. The quotient by
$b\widetilde{\TT}$ is the Drinfeld--Manin modification.
Let $e$ be the compatible class of $\{0\to\infty\}$ and let
$e_{\rm DM}$ be its image in the modification. Since
$\partial_0 e=-1$ and $\partial_0 t_g=-\eta$, the class
$h=t_g-\eta e$ lies in $\TT$. Its image in the modification is
$-\eta e_{\rm DM}$. In particular $\eta e_{\rm DM}$ is a
closed class, even though $e_{\rm DM}$ need not be one.

For $y\in\TT$ we remove the extra Tate twist in \eqref{g:rel}
and pass to the inverse limit to obtain a compactly supported
lift $\widetilde y$. We denote the image of
$y$ modulo $I$ by $\bar y$. The tower pairing
$\langle\, ,\,\rangle$ retains the operator $U_p^r$ in the
second argument at each level. On closed classes it is alternating,
as one sees from the first Fourier coefficient in
\cite[Proposition 1.6.6(1)--(2)]{FK}. Modulo $\eta$ we obtain
\[
 \phi(\bar y)
   =\langle\widetilde y,t_g\rangle
   =\langle\widetilde y,h\rangle
   =-\langle y,\eta e_{\rm DM}\rangle
   =\langle\eta e_{\rm DM},y\rangle .
\]
The term $\eta\langle\widetilde y,e\rangle$ vanishes by integrality.
Compatibility with the closed pairing then allows us to replace
$\widetilde y$ by $y$. Only at this point do we interchange the
two arguments.

The series $\xi$ of \cite[Definition 2.32]{Sh21} on the
$\theta^{-1}$-component equals $2\eta$. Indeed, at
$T=\rho(t)-1$ for a finite order character $\rho$ of $\Gamma$,
both series have value $L_{(Mp)}(-1,\theta\rho^{-1})$ by
\eqref{eq:eta} and the interpolation formula
\cite[4.1.1, 6.1.6]{FK}. Here the Euler factors at primes
dividing $Mp$ are omitted. Fourier inversion at each finite level
gives the asserted equality. In the same pairing the quotient map
of \cite[Proposition 2.35 and Remark 2.36]{Sh21} is therefore
\[
 \phi_{\rm old}(\bar y)
   =\langle\xi e_{\rm DM},y\rangle\bmod\eta
   =2\phi(\bar y).
\]
In the construction of \eqref{eq:addedU}, a lift of a fixed element
of $Q$ through $2\phi$ is half a lift through $\phi$. Thus with
the arithmetic identification \eqref{xa:sh} fixed we obtain
$\Upsilon=2\Upsilon_{\rm old}$, as in \cite[Remark 9]{Lens}.
The calculation $\Phi_r j_r=2\eta_r$ in \eqref{g:period} gives
a second check at the cusp at infinity.
\end{remark}

\subsection{The extension on inertia invariants}

We pull back the extension of Proposition~\ref{prop:addedgeom}
along $\La^\iota(1)\to Q$, then twist by one. This gives
\begin{equation}\label{eq:addedpullback}
 0\longrightarrow P_L(1)\longrightarrow\cE_L
       \longrightarrow V=\La^\iota(2)\longrightarrow0 .
\end{equation}
It splits over $\La$. In the closed complex we need exactness
on the stalks of the ordinary direct image $j_*$ from the open
base. At an added prime this concerns the pullback, since taking
inertia invariants need not commute with reduction modulo
$\mathfrak J_L$.

\begin{lemma}\label{lem:addedstalk}
Sequence \eqref{eq:addedpullback} stays exact on inertia
invariants at every prime dividing $M$. The same holds after
specialization at any $r$, also with coefficients reduced modulo
$p^b$ for $b\ge1$.
\end{lemma}
\begin{proof}
At $\ell\mid M_0$, the group
$K_\ell=\ker(I_\ell\to\Zp(1))$ acts on $V$ through a
nontrivial prime-to-$p$ character. The last term has zero
invariants, even with the stated reductions.

Suppose $\ell=\ell_i$ with $i\in L$. Let $F$ be a lift of
arithmetic Frobenius. On the original closed lattice we claim
that for every $\tau\in I_\ell$
\begin{equation}\label{eq:addedlocalrel}
 \big(U_\ell\rho(F)-\ell[a(F)]\big)(\rho(\tau)-1)=0 .
\end{equation}
This identity accounts for the possible ramification of the
extension in Step~3 of \cite{Lens}. We check it at fixed
weight two level over $\overline{\Qp}$. By newform theory
\cite{Li}, the closed cohomology is the sum of the Galois
representations of newforms at divisors of the level with
their degeneracy multiplicities. If the new level is prime
to $\ell$, inertia acts trivially. This case requires no
diagonalization of $U_\ell$.

Otherwise $\ell$ occurs exactly once in the new level. All
degeneracies from this level are at primes other than $\ell$.
They commute with $U_\ell$, as is also seen by the commutation
of coefficient extraction at $\ell$ with $q_{\rm an}\mapsto
q_{\rm an}^d$ for $(d,\ell)=1$. Let $f$ be the normalized
newform giving the eigenvalues of the dual operators $T^*$ at
the new level. For Kato's operators $T$ the corresponding
form is the coefficientwise conjugate $f^*$, as in
\eqref{k:hecke}. Thus the Tate twist in $\TT$ gives
$V_{f^*}(1)\simeq V_f^\vee$, and $U_\ell$ acts by $a_\ell(f)$
on every copy \cite[6.3, (14.10.1)]{Kato}. This scalar is
nonzero by localization. By \cite[(14.10.2)--(14.10.3)]{Kato},
$V_f^{I_\ell}$ is a line on which inverse arithmetic Frobenius
acts by $a_\ell(f)$. Hence on $V_f^\vee$ the quotient dual to
this line has Frobenius $a_\ell(f)$. Its kernel contains the
image of $\rho(\tau)-1$. On the kernel Frobenius acts by
$\ell[a(F)]/a_\ell(f)$, by the determinant. This proves
\eqref{eq:addedlocalrel}, including when inertia is unipotent.
The weight two lattices have no $p$-torsion. Taking their limit
proves the identity integrally.

On $\overline{\TT}$ the first factor of \eqref{eq:addedlocalrel}
becomes $\rho(F)-\delta_R(F)$, with
$\delta_R(g)=\kappa_p(g)\overline{[a(g)]}$. Its image lies in
$P_L$, so the product in the reverse order is also zero. Thus
$F$ commutes with inertia on the extension. The group $K_\ell$
acts trivially on both graded pieces, and hence trivially on
the extension, since the remaining upper triangular unipotent
group is pro-$p$. We choose $\tau_i$ lifting a generator of
$I_\ell/K_\ell$ with $[a(\tau_i)]=h_i$. The tame relation
$F\tau_i F^{-1}=\tau_i^\ell$ modulo $K_\ell$ gives
$\rho(\tau_i)^{p^{a_i}}=1$ on $\overline{\TT}$.

For a lift $e$ of $1\in Q$ write
$\tau_i e=h_i e+b_i$ with $b_i\in P_L$. Iteration gives
$n_i b_i=0$. Consequently in the pullback a lift of $1$ given
by $(e,1)$ yields the invariant lift $n_i(e,1)$ of $n_i$.
The twist is unramified here. The invariants of $V$ are exactly
$n_iV$, by comparison of the coefficients of the powers of
$h_i$ in the regular representation. The same argument works
at finite level and modulo $p^b$. It includes $a_i=0$, when
$n_i=1$. This proves surjectivity on every required stalk.
\end{proof}

\section{The two maps and corestriction}\label{sec:maps}
We use the arithmetic groups of Section~\ref{sec:coh} and
the period quotient of Section~\ref{sec:addedgeom} at $M=M_L$.
The order of the two Kummer classes, the convention for the
fiber differential and the generator of $Q$ all enter the
comparison. We fix these choices before changing the level.

\subsection{The map to arithmetic cohomology}\label{sec:paths}
A row $(u,v)$ modulo $n$ is primitive if $\gcd(u,v,n)=1$.
It lifts to the bottom row of a matrix
$\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)
\in\mathrm{SL}_2(\ZZ)$. The symbol $[u:v]_r$ is the image under
$\tau_n$ of the path from $b/d$ to $a/c$. If both entries are nonzero modulo
$n$ the path is relative to cusps away from zero. On this relative
module the rule
\begin{equation}\label{eq:varpi}
 [u:v]_r^+\longmapsto
   \big(\kappa(1-\zeta_n^u)\cup\kappa(1-\zeta_n^v)\big)^+
\end{equation}
kills the Eisenstein ideal by \cite[Theorem~1.2]{Xu}, in the form
of \cite[Theorem~1]{Lens}. The comparison of the Steinberg symbol
with this ordered cup uses the norm residue map
\cite{Tate76}. In our tower
we also use \cite[Theorem~5.2.3(1)--(2)]{FK} for the
Eisenstein property and compatibility with trace. For changes
of level see \cite{Williams,LW}. The $U_p=1$ relation allows
the ordinary projection.

\smallskip
\noindent\emph{Comparison of the paths.}
In \cite[Section~3.1]{Sh11}, $(u,v)$ lifts to the top row $(a,b)$
of a matrix in $\mathrm{SL}_2(\ZZ)$ with bottom row $(c,d)$.
Sharifi's path runs from $-b/(dn)$ to $-a/(cn)$.
For the same pair our matrix is
$\left(\begin{smallmatrix}-c&-d\\a&b\end{smallmatrix}\right)$.
Applying $\tau_n$ to the path from $-d/b$ to $-c/a$ gives the path
from $b/(dn)$ to $a/(cn)$. Complex conjugation carries Sharifi's
path to ours and preserves the order of the endpoints. The plus
projections therefore agree, with the Kummer factors in the order
of \eqref{eq:varpi}.

The modified winding element provides a check on the order of
the two entries. At $n=Mp$ we have $\{0\to\infty\}=-[0:1]_1$.
The formula for $U_p$ on full relative homology
\cite[(2.8) and proof of Theorem~1.1.2]{FKS} gives
\[
 (U_p-1)\{0\to\infty\}=-\sum_{a=1}^{p-1}[aM:1]_1 .
\]
Each term on the right has nonzero entries. The product formula
$\prod_{a=1}^{p-1}(1-\zeta_p^a)=p$ and graded commutativity now
identify the image under \eqref{eq:varpi} with the plus part of
\[
 -\kappa(p)\cup\kappa(1-\zeta_n)
       =\kappa(1-\zeta_n)\cup\kappa(p).
\]
This gives the second identity of \cite[Theorem 10]{Lens}
on the $\theta$-part at this level.

\subsection{Closed symbols in the tower}
For $a,b\in\ZZ$ with $p\nmid b$ and $(a,b,M)=1$, put
$a_r=p^{r-1}a$. The notation $(a:b)\in\widetilde S$ refers to
the system of ordinary localized plus projections of $[a_r:b]_r$.

These symbols are compatible under trace. Indeed, for the top
row $(i,j)$ and bottom row $(pk,l)$ at level $pn$, the path after
projection is the one with rows $(i,pj)$ and $(k,l)$ at level $n$.
This follows by applying $\tau_{pn}$ to the two endpoints.

The systems with $a$ unrestricted generate $\widetilde S$ over
$\La$. Indeed at level $Mp$ the rows with second entry prime
to $p$ generate by interchange of the two entries. Weight two
control and Nakayama's lemma give generation in the tower.
For the corresponding description at full conductor see also
\cite[Lemmas~3.2.5 and~3.3.8]{FK}. The closed module requires
a condition on the first entry that is uniform in the added primes.

\begin{lemma}\label{lem:addedsymbol}
The systems $(a:b)$ with
\[
       (a,b,M)=1,\qquad p\nmid b,\qquad M_0p\nmid a
\]
belong to $S$ and generate it over $\La$.
\end{lemma}
\begin{proof}
At level $n$, put $g=(a_r,n)$, where $a_r=p^{r-1}a$.
By \cite[Lemma~3.3.11]{FK} the endpoint indexed by $a_r$ has
label
\[
 \big((n/g)b^{-1}\bmod n,\ (a_r/g)^{-1}\bmod n/g\big).
\]
Here $b^{-1}$ is taken modulo $g$. The other endpoint has the
interchanged formula. Thus $D_x=n/g$ at the first endpoint.
Since every retained $D_x$ divides $\prod_{i\in L}\ell_i$,
membership in a retained stratum would require
$M_0p^r\mid a_r$ or $M_0p^r\mid b$.

At $n=Mp$, every absolute cycle is represented by a sum of
Manin edges with total boundary zero. We mark the vertices corresponding to endpoint
indices divisible by $M_0p$. No edge has two marked vertices,
by primitivity at $p$. The relation $[a:b]=-[b:-a]$ allows us
to orient all incident edges with the marked index first. At a fixed marked
vertex their coefficients sum to zero. With a common choice of
sign the incident rows have the same $a$ modulo $n$, and $b$
ranges over a single class modulo $(a,n)$, by the cusp
description of \cite[3.3.11]{FK}. Hence each difference is a
sum of successive differences with step $a$. The Manin relation
\[
                    [a:b]-[a:a+b]=[a+b:b]
\]
writes each as an edge with both indices prime to $p$. This
removes every marked vertex. The remaining edges can be oriented
with $p\nmid b$. After projection they generate the closed
module at $Mp$. Their compatible lifts lie in $S$ by the first
part, so weight two control and Nakayama's lemma conclude the proof.
\end{proof}

The residue calculation in \cite[5.3.3--5.3.5]{FK} shows
that the restriction of \eqref{eq:varpi} to absolute homology
lands in the closed group. In particular the integral map is
\begin{equation}\label{eq:addedvarpi}
 \varpi_L:P_L\longrightarrow
 Y_L=\left(\varprojlim_r H^2_{\et}
   (\cO_{F_r}[1/p],\Zp(2))^+\right)_\theta .
\end{equation}
Theorem~5.3.5(2) there gives its finite level maps.
We use $J\varpi_L$ also for its image in open cohomology via
\eqref{xa:sh}.

When $L=L_p$, write $\operatorname{pr}^{\circ}$ for reduction
modulo $(n_i:i\in L)$. By $\La$-linearity, $\varpi_L$ induces
$\varpi_L^\circ:P_L^\circ\to Y_L^\circ$. We use $J$ on this
target for the composite
\[
    Y_L^\circ\lhook\joinrel\longrightarrow Z_L^\circ
          \xrightarrow[\sim]{J} H^2_{\mathrm{op}}(V^\circ)
\]
of \eqref{xa:norm} and \eqref{xa:beta}. This gives
$J\varpi_L^\circ\operatorname{pr}^\circ
=\operatorname{pr}^\circ J\varpi_L$ on $P_L$.
The first arrow is an integral injection. Its cokernel may be
nonzero. We use the connecting map $\beta_{\eta^\circ}$ of
\eqref{xa:beta} with $R^\circ=\La^\circ/(\eta^\circ)$.

\subsection{The connecting map}

Let $t_p:\cE_L\to P_L(1)$ be the retraction at $p$ associated
to the section in Proposition~\ref{prop:addedgeom} by pullback
and twist. For a compact module $N$ we put
\[
 C_{c,p}(N)=\Fib(C_{\ur}(N)\xrightarrow{\res_p}C_p(N)),\qquad
 \mathcal F_L=\Fib(C_{\ur}(\cE_L)
                         \xrightarrow{t_p\res_p}C_p(P_L(1))).
\]
By Lemma~\ref{lem:addedstalk} the sequence
\begin{equation}\label{eq:addedfib}
 0\longrightarrow C_{c,p}(P_L(1))\longrightarrow\mathcal F_L
                 \longrightarrow C_{\ur}(V)\longrightarrow0
\end{equation}
is exact. Indeed the global and local cochains admit lifts by
the module splitting in \eqref{eq:addedpullback}. At a residue
field the norm lifts in the proof of Lemma~\ref{lem:addedstalk}
provide continuous sections on the coefficient modules.
The quotient of $C_{c,p}(P_L(1))$ by $C_c(P_L(1))$ consists of
the residue field complexes. They have cohomology only in degrees
zero and one. Thus inclusion gives an isomorphism on $H^3$.
Together with Lemma~\ref{lem:pcoh} this gives the last arrow in
\begin{equation}\label{eq:addedU}
 \Upsilon_L:Y_L\xrightarrow[\sim]{J}H^2_{\ur}(V)
   \xrightarrow{\partial_L}H^3(C_{c,p}(P_L(1)))
   \xrightarrow[\sim]{\inv}P_L .
\end{equation}
Here $\partial_L$ is the boundary of \eqref{eq:addedfib}.
The finiteness required in Lemma~\ref{lem:pcoh} follows since
$P_L$ is finite over $R$ and $\eta_L$ is distinguished up to a
unit by the proof of Proposition~\ref{prop:addedopen}. This is the
construction of \cite[Step~3, pp.~13--14]{Lens}.

By Lemma~\ref{lem:pcoh} in degrees two and three,
$H^2_{\ur}(\cE_L)\to H^2_{\ur}(V)$ is an isomorphism. If $z$
is a cocycle lifting $Jy$ in cohomology, \eqref{eq:fib} gives
\begin{equation}\label{eq:addedlocal}
          \Upsilon_L(y)=-\inv_p[t_p\res_p z].
\end{equation}
Indeed the lift $(0,z)$ in the middle fiber has differential
$(-t_p\res_p z,0)$.

This sign comes from the position of the restriction map.
For the description of reciprocity by connecting maps and
the cup product with an extension class, see
\cite[Propositions~2.3.3 and~2.4.3]{Sh22}.

\begin{remark}\label{rem:strict}
When $L=\varnothing$, we may also compute the same map on
strict complexes. Write $\pi:V\to Q(1)$ for reduction and
use $t_p$ also for the retraction on $\overline{\TT}(1)$.
The fiber $\mathcal F$ of
$t_p\res_p:C_s(\overline{\TT}(1))\to C_p(P(1))$ fits into
\[
 0\longrightarrow C_c(P(1))\longrightarrow\mathcal F
       \longrightarrow C_s(Q(1))\longrightarrow0 .
\]
If $\partial$ is its boundary, then
\begin{equation}\label{eq:U}
 \Upsilon:Y\xrightarrow{\pi_*J}H_s^2(Q(1))
   \xrightarrow{\partial}H_c^3(P(1))\xrightarrow{\inv}P .
\end{equation}
Indeed, first pulling back along $\pi$ gives the strict
sequence for $\cE_\varnothing$. Inserting zero residue field
cochains maps it to \eqref{eq:addedfib}. On the right this
is a quasi-isomorphism by the local vanishing at $M_0$.
On the left it induces an isomorphism in degree three by
Lemma~\ref{lem:pcoh}. Naturality gives \eqref{eq:U} with the
same sign. We use this description in Appendix~\ref{app:generator}.
\end{remark}

\subsection{Removing one prime}

Here $M=M_L$ as in Section~\ref{sec:setup}. For $i\in L$ we put
$\ell=\ell_i$ and use $-i$ for $L-\{i\}$ in level subscripts.
At each $r$ put $N=M_{L-\{i\}}p^r$. We use the two morphisms
$X_1(N\ell)\to X_1(N)$ induced by
$\pi_1(z)=z$ and $\pi_2(z)=\ell z$. On homology put
\[
 d_i=\pi_{1*}-[\ell]_{-i}\pi_{2*}.
\]
On the point models the first map multiplies the marking by
$\ell$. The second takes the quotient by the subgroup of order
$\ell$ that it generates and uses the image of the marking.
In particular both maps are defined over $\QQ$.
We use $\cor_i$ for cyclotomic corestriction and $\res_i$ for
restriction, always with the indicated projections.

\begin{lemma}\label{lem:addedtrace}
The maps $d_i$ induce maps of the Eisenstein extensions in
Proposition~\ref{prop:addedgeom}. On $Q$ the map is induced by
$\operatorname{pr}_{\{i\}}$. Writing $d_i^+$ for the induced map
on the plus parts, we have
\begin{equation}\label{eq:addedtrace}
 \varpi_{-i}d_i^+=\cor_i\varpi_L,\qquad
 d_i^+\Upsilon_L=\Upsilon_{-i}\cor_i,\qquad
 \res_i\cor_i=m_i n_i\quad\text{on }Y_L .
\end{equation}
These identities hold at finite level and in the tower.
\end{lemma}
\begin{proof}
\emph{Hecke operators and the period.}
On closed homology the oldform relations are
\[
 \pi_{1*}U_\ell=T_\ell\pi_{1*}-[\ell]_{-i}\pi_{2*},
 \qquad \pi_{2*}U_\ell=\ell\pi_{1*}.
\]
Indeed, for $\alpha=f(z)\,dz$ the two pullbacks are
$f(z)\,dz$ and $\ell f(\ell z)\,dz$. Comparing Fourier
coefficients of index $m$ gives
\[
 U_\ell\pi_1^*\alpha=\pi_1^*T_\ell\alpha-
                  \pi_2^*\langle\ell\rangle\alpha,\qquad
 U_\ell\pi_2^*\alpha=\ell\pi_1^*\alpha.
\]
The term of $T_\ell$ involving the coefficient of index
$m/\ell$ is exactly the one removed by the second pullback. The conjugate differentials
give the second Hodge summand, and torsion freeness gives the
integral equalities. Thus
\[
   d_i(U_\ell-1)=(T_\ell-1-\ell[\ell]_{-i})\pi_{1*}.
\]
All the other Hecke relations commute with the two pushforwards.
The induced map on Eisenstein quotients therefore exists before
any claim of surjectivity. It respects the projections to the
chosen blocks since diamonds act through the lower group.
The maps commute with pushforward in the $p$-tower.

We abbreviate $\operatorname{pr}_{\{i\}}$ to $\operatorname{pr}$. The Fourier
expansion of the Eisenstein series and \eqref{eq:addeddistribution}
give
\[
 \operatorname{pr} E_{N\ell}(z)=E_N(z)-\ell[\ell]_{-i} E_N(\ell z),
 \qquad
 \operatorname{pr}\Phi^{(N\ell)}=\Phi^{(N)}d_i .
\]
The second identity follows by integration since $\pi_2^*dz=\ell\,dz$.
It applies on open homology. Both pushforwards take cusp loops to
cusp loops, so the upper period ideal maps into the lower one.
This also follows on every generator of \eqref{eq:addedideal}
from $\operatorname{pr}n_i=p^{a_i}$ and \eqref{eq:addeddistribution}.
The induced map on $Q$ is the stated projection, with the
generator fixed by the period. The sections at $p$ are compatible.
Indeed the possible difference is a map from the upper quotient
to the lower kernel. The difference of the scalar actions of
$g_0$ on the source and target reduces to
$(\bar\theta\omega)(g_0)-1\ne0$ by the choice of $g_0$ in Section~\ref{sec:addedgeom}.
It is therefore a unit, so the map vanishes.

\smallskip
\noindent\emph{The arithmetic maps.}
After inverting $\ell$, restriction followed by corestriction
is multiplication by $\ell-1$. The composition in the other order
is the group sum over $(\ZZ/\ell\ZZ)^\times$. On our upper block
that sum is $m_i n_i$. The equalities hold on the closed groups
because localization in degree two is injective. At finite level
its kernel is an image of the sum of
$H^0(\mathbb F_v,\Zp(1))=0$ over removed primes $v$.
This also shows that corestriction is the group ring projection
under \eqref{xa:sh}. On the open base this is the sum over the
fibers of the permutation set. The corestrictions to the two
real subfields commute with this sum by transitivity.

The level formula of Lecouturier and Wang
\cite[Theorem~1.4(ii)]{LW} gives the first identity of
\eqref{eq:addedtrace} on the open arithmetic groups.
One takes the single cusp at infinity so that the source is
absolute homology, and uses compatibility of the norm residue
map with transfer. In our convention the lower diamond
$[\ell]_{-i}$ acts on the target by $(\sigma_\ell^{\mathrm{full}})^{-1}$.
The closed assertion follows by the same injection.

For the second identity we use the two pulled-back extensions
\eqref{eq:addedpullback}. We compute both on the open base
with $pM$ inverted and restore the tame stalks by \eqref{eq:ur}.
At $\ell$ the lower coefficients are unramified and have their
full stalk. For the upper coefficient $V$ the map of stalks
sends $n_i v$ to $p^{a_i}\operatorname{pr}(v)$, with no
division by $p^{a_i}$. The other stalk maps are the restrictions
of the coefficient maps to inertia invariants. Exactness in
both rows follows from Lemma~\ref{lem:addedstalk}. This gives
a map of \eqref{eq:addedfib} to the lower sequence, with $d_i^+$
on the left coefficients and $\operatorname{pr}$ on the right.
Naturality of the boundary and the invariant proves the formula.
\end{proof}

\section{The Galois isomorphism}\label{sec:A}

Throughout this section $M=M_L$ is a squarefree enlargement of
$M_0$, possibly with $L=\varnothing$. We write $\La=\La_L$,
$R=\La/\mathfrak J_L=A/I$ and
\[
 \Delta_p=(\ZZ/p\ZZ)^\times,\qquad \theta_p=\theta|_{\Delta_p},
\]
where $\Delta_p\subset\Delta_M$ has trivial component modulo $M$.
Our first aim is to prove the following assertion.

\begin{proposition}\label{prop:addedcm}
The map $\Upsilon_L:Y_L\longrightarrow P_L$ is surjective.
\end{proposition}

We follow Vatsal \cite{Vatsal}, Ohta \cite{Ohta} and
Vu \cite[Section~4.3]{Vu}. All references to \cite{Ohta} in this
section are to Part~II. Ohta's Theorems (5.1.4) and (6.2.2)
require $p\nmid\varphi(M)$ and a nontrivial subgroup of
$\Delta_p$ acting trivially on the relevant component. We explain
separately how to dispense with each condition.

Failure of surjectivity would give a constant quotient of
order $p$ of $J_1(Mp)[p]$. To obtain it we test the residual
extension against compactly supported cohomology. This allows
the same proof at all levels, since it does not require a local
splitting at the added primes.

The quotient defines an \'etale cover of the modular curve.
The first geometric issue is to show that its fibers at certain
CM points are unramified at $p$. For $\theta_p\ne1$ the local map
lifts to a morphism of $p$-divisible groups, even for faithful
$\theta_p$. For $\theta_p=1$ the cover descends to a semistable
curve over a field unramified at $p$.

The second issue is to find one prime of reduction at which
all these fibers split. We apply Ohta's stabilization theorem
over an intermediate field and use Shapiro's lemma to handle
the possible $p$-part of the tame extension. Reduction at the
chosen prime then contradicts Ihara's theorem.

Once surjectivity is known, a comparison of Fitting ideals gives
injectivity. Neither argument uses the zeta maps or the formula
for the inverse.

\subsection{Duality with compact support}
If $R=0$, then $P_L=0$. Suppose $R\ne0$. With $\mathfrak a_H$
the augmentation ideal of $\cO[H]$, the maximal ideal of $A$
is $\m=(p,T,I,\mathfrak a_H)$ and $A/\m=k$. Put
$\delta=\bar\theta\omega$ and $W=k(\delta)$.
By Proposition~\ref{prop:addedgeom} the local section identifies
$\TT_{\subm}/I\TT_{\subm}$ with $Q$ over $G_{\Qp}$. Thus
$\TT_{\subm}/\m\TT_{\subm}$ has character $\delta|_{G_{\Qp}}$.

\begin{lemma}\label{lem:addedquot}
If $\Upsilon_L$ is not onto, there is a nonzero $G$-invariant
$k$-linear functional
\[
  \lambda_0:\TT/\m\TT\longrightarrow k
\]
vanishing on the image of $\TT_{\subm}$.
\end{lemma}

\begin{proof}
Both $Y_L$ and $P_L$ are killed by $\mathfrak J_L$ by
Propositions~\ref{prop:addedfit} and~\ref{prop:addedgeom}. Hence
the $\La$-linear map $\Upsilon_L$ is $R$-linear. Its cokernel
is nonzero and finitely generated over $R$. Nakayama's lemma gives a
nonzero $A$-linear $\lambda:P_L\to k$ annihilating
$\Upsilon_L(Y_L)$. The untwisted extension of
Proposition~\ref{prop:addedgeom} splits over $R$ as a sequence
of modules, since its quotient $Q$ is free of rank one over $R$.
Reducing modulo $\m$ and pushing out by $\lambda$ gives an exact
sequence
\[
      0\longrightarrow k\longrightarrow E_\lambda
                \xrightarrow{\mathrm{pr}} W\longrightarrow0 .
\]
We show that the corresponding class in $H^1(G,W^\vee)$
vanishes, where $W^\vee=\Hom_k(W,k)$.

\smallskip
\noindent\emph{The connecting homomorphism.}
The pullback extension \eqref{eq:addedpullback} and
\eqref{eq:addedfib} give a commutative diagram with exact rows
\[
\begin{array}{ccccccccc}
0&\to&C_c(P_L(1))&\to&C_c(\cE_L)&\to&C_c(V)&\to&0\\
 &&\downarrow &&\downarrow &&\downarrow\\
0&\to&C_{c,p}(P_L(1))&\to&\mathcal F_L&\to&C_{\ur}(V)&\to&0 .
\end{array}
\]
The middle arrow inserts zero residue field cochains and applies
$t_p$ to the local homotopy at $p$. The right arrow inserts the
same zeros and forgets the homotopy at $p$. These prescriptions
commute with \eqref{eq:fib}. The left arrow induces an isomorphism
on $H^3$ by Lemma~\ref{lem:pcoh}.

The map $\cE_L\to E_\lambda(1)$ obtained by projection, reduction
and pushout also maps the top row to the compactly supported
complexes of the twisted residual extension. Its maps at the ends
are induced by $\lambda$ and the reduction $V\to W(1)$.
Writing $\partial_{\lambda,c}$ for the latter connecting
homomorphism, naturality and \eqref{eq:addedU} give
\[
 \inv\partial_{\lambda,c}\big(\im(H_c^2(V)\to H_c^2(W(1)))\big)
                \ \subseteq\ \lambda\Upsilon_L(Y_L)=0 .
\]
The map in parentheses is onto. Indeed, complex conjugation
acts as $+1$ on $V$ and hence on $K=\ker(V\to W(1))$. For each
finite $G$-quotient $K'$ of $K$, it acts as $-1$ on the
Pontryagin dual of $K'$ twisted by one. Its invariants vanish,
so Poitou--Tate duality gives $H_c^3(K')=0$. Passage to the
inverse limit is exact on these finite cohomology groups.
Thus $H_c^3(K)=0$, which proves the surjectivity.

\smallskip
\noindent\emph{The order of the cup product.}
For a $k$-linear section $s$ of $\mathrm{pr}$ the extension
class is represented by $b_s(g)=gsg^{-1}-s\in W^\vee$.
We use $s$ also for the induced section after twisting by one.
For a compactly supported two-cocycle $((l_v)_v,c)$, the
differential of the lift $((s l_v)_v,sc)$ is
\[
 \big((-\res_v b_s\cup l_v)_v,\ b_s\cup c\big).
\]
Indeed, $d(sc)=s(dc)+b_s\cup c$. Locally the analogous
formula for $s l_v$ and the relation $d l_v=-\res_v c$ give
the minus sign. Thus $\partial_{\lambda,c}$ is left cup
product with $[b_s]$. The pairing
\[
 H^1(G,W^\vee)\times H_c^2(W(1))\longrightarrow H_c^3(k(1))
                         \xrightarrow{\inv} k
\]
is perfect by Poitou--Tate duality
\cite[Remark~2.17(b)]{Sh21}. Indeed, composition with
$\operatorname{Tr}_{k/\mathbb F_p}$ gives the usual Pontryagin
pairing. We conclude that $[b_s]=0$.

A $G$-equivariant retraction of $E_\lambda$ onto $k$, composed
with $\TT/\m\TT\to E_\lambda$, gives $\lambda_0$. Its restriction
to $P_L/\m P_L$ is induced by $\lambda$ and is nonzero. It
vanishes on the image of $\TT_{\subm}$ since
$\delta|_{G_{\Qp}}\ne1$.
\end{proof}

\subsection{The quotient of the Jacobian}
Assume for the moment that $\Upsilon_L$ is not surjective.
Put $n=Mp$, $X_n=X_1(n)$ and $J_n=\operatorname{Pic}^0(X_n)$.
We use the model over $\QQ$ that parametrizes a point of
order $n$ away from the cusps \cite[1.1.1--1.1.3]{FK}.
Kummer theory identifies $T_pJ_n$ with
$H^1_{\et}(X_{n,\overline{\QQ}},\Zp(1))$. Projection to our
summand and weight two control in Proposition~\ref{setup:control}
give a surjection of lattices
\begin{equation}\label{a:control}
 T_pJ_n\otimes_{\Zp}\cO\twoheadrightarrow \TT/T\TT .
\end{equation}
Indeed, at $r=1$ the group ring projection in
\cite[Proposition~1.5.8]{FK} has kernel $(T)$ on $\La$.
The ordinary and local Hecke summands are images of idempotents,
and $e_\theta$ averages only over $\Delta'$. Thus the map
respects Galois and diamond actions and retains the full action
of $H$. Compare \cite[(6.2.4)--(6.2.6)]{Ohta}, where the
cohomology is untwisted.

Reduction modulo $\m$ followed by $\lambda_0$ from
Lemma~\ref{lem:addedquot} gives a nonzero functional on the target of
\eqref{a:control}. Its pullback is nonzero on $T_pJ_n\otimes1$
since this subset spans the source over $\cO$. Composing with
an $\mathbb F_p$-linear form on $k$ nonzero on that image gives
a $G_{\QQ}$-equivariant surjection
\begin{equation}\label{a:lambda}
        b:T_pJ_n\longrightarrow\mathbb F_p
\end{equation}
with trivial action on the target.

At a fixed decomposition group above $p$, the specialization
$U=\TT_{\quo}/T\TT_{\quo}$ is an unramified finite free
$\Zp$-module. Indeed $\TT_{\quo}$ is unramified and free over
$\La$. We have a $G_{\Qp}$-equivariant factorization
\begin{equation}\label{a:factor}
  T_pJ_n\xrightarrow{\ r\ } U
       \xrightarrow{\ \bmod p\ } U/pU
       \xrightarrow{\ \nu_b\ }\mathbb F_p .
\end{equation}
The first arrow $r$ is the composite of $v\mapsto v\otimes1$,
\eqref{a:control} and the projection to $U$. To construct the
last arrow we use right exactness of \eqref{eq:ordinary} modulo
$\m$. Lemma~\ref{lem:addedquot} shows that $\lambda_0$ descends to
$\TT_{\quo}/\m\TT_{\quo}$. Thus $\nu_b$ is the composite
\[
 U/pU\longrightarrow\TT_{\quo}/\m\TT_{\quo}
    \xrightarrow{\ \lambda_0\ } k\longrightarrow\mathbb F_p ,
\]
where the last arrow is the chosen linear form.
In particular, the first arrow of \eqref{a:factor} is defined
integrally on the full Tate module. Since $b$ is globally invariant,
conjugating this factorization gives one at every decomposition
group above $p$.

\subsection{Local evaluations at \texorpdfstring{$p$}{p}}
We work over $K_0=\QQ(\mu_n)$. Ohta's curve $X_1^\mu(n)$ classifies,
away from the cusps, embeddings $\mu_n\hookrightarrow E[n]$.
Evaluation at $\zeta_n$ gives an isomorphism
$X_1^\mu(n)_{K_0}\simeq X_{n,K_0}$ compatible with diamonds.
We denote by $x_\infty$ the point corresponding to the rational
cusp at infinity on the $\mu$-model. Write
$\alpha:X_n\to J_n$ for the Abel--Jacobi map based at $x_\infty$.
This map is defined over $K_0$. The functional $b$ of
\eqref{a:lambda} induces a surjection
$J_n[p]\to\ZZ/p\ZZ$ over $\QQ$ by the identification
$T_pJ_n/pT_pJ_n=J_n[p](\overline{\QQ})$.

\smallskip
For an abelian variety $B$ in characteristic zero and a
homomorphism $a:B[p]\to\ZZ/p\ZZ$, write $\mathcal Z(B,a)$ for
the pushout of the $B[p]$-torsor $[p]:B\to B$ along $a$.
We also write $a$ for the corresponding map $T_pB\to\mathbb F_p$.
A fiber over a local field is unramified if inertia acts trivially
on its geometric points.

We will study the evaluations of $\alpha^*\mathcal Z(J_n,b)$
at finite extensions of the completions of $K_0$ above $p$.

\smallskip
\noindent\emph{A quotient with good reduction when $\theta_p\ne1$.}
For $\theta_p\ne1$ we need a factorization of $b$ through
an abelian variety with good reduction over $K_0$ above $p$.
We construct the maps integrally and use an isogeny only to
verify good reduction.

For $a\in\Delta_p$, let $\langle a\rangle_p$ denote the diamond
with $p$-component $a$ and tame component one. We use the
endomorphism and factorization
\[
  d_p=(p-1)\id_{J_n}-\sum_{a\in\Delta_p}\langle a\rangle_p,
       \qquad C=d_p(J_n),\qquad
  J_n\xrightarrow{j}C\xrightarrow{i}J_n ,
\]
where $i$ is the inclusion and $ij=d_p$.
In particular $ji=[p-1]_C$ since $d_p^2=(p-1)d_p$ and $j$ is
surjective. Whether diamonds act by pullback or pushforward, their
sum is unchanged because inversion permutes $\Delta_p$.
It acts by zero on the target of \eqref{a:control}, since
$\sum_{a\in\Delta_p}\theta_p(a)=0$. Therefore
\[
 b\circ T_p(d_p)=(p-1)b,\qquad
 b_C=(p-1)^{-1}b\circ T_p(i),\qquad
 b=b_C\circ T_p(j),
\]
with $(p-1)^{-1}$ taken in $\mathbb F_p$. In fact $T_p(j)$
is split surjective since $ji=[p-1]_C$.

On cotangent spaces $d_p^*$ kills the trivial $\Delta_p$-component
and acts by $p-1$ on its complement. Its image is the sum of
the weight two cusp spaces whose characters have conductor
divisible by $p$. This includes oldforms from lower tame levels.
At level $Mp$ the sum is precisely $V_1$ in
\cite[(3.1.6)]{Cais}. By \cite[Propositions~3.1.9 and~3.1.13]{Cais}
the quotient $B_1$ with connected kernel and cotangent image
$V_1$ acquires good reduction over $\Qp(\mu_p)$. The hypotheses
are satisfied since $p>2$, $p\nmid M$ and $Mp>4$.

For a place $v\mid p$ put $F=K_{0,v}$. The roots of unity in
$F$ identify the level structures, and hence the diamond sums,
on our curve and on the model of \cite[Section~3.1]{Cais}.
As $i^*$ on cotangent spaces is surjective, $j^*$ has the
same image as $d_p^*=j^*i^*$. Thus $(\ker j_F)^0$ and the
kernel of the quotient to $B_{1,F}$ have the same tangent
space, the annihilator of $V_1$. They coincide, since their
scheme-theoretic intersection has this same tangent space and
is smooth in characteristic zero. It follows that $B_{1,F}$
is isogenous to $C_F$. The N\'eron--Ogg--Shafarevich criterion
now gives good reduction of $C_F$.

\begin{lemma}\label{a:etale}
Suppose $\theta_p\ne1$. Let $v\mid p$ be a place of $K_0$ and $F'/K_{0,v}$ a finite
extension. For every $y\in J_n(F')$ the fiber of
$\mathcal Z(J_n,b)$ at $y$ is unramified over $F'$.
\end{lemma}

\begin{proof}
For $F=K_{0,v}$, let $\mathcal C$ be the abelian scheme over
$\cO_F$ with generic fiber $C_F$. The unramified lattice $U$ in
\eqref{a:factor} defines an \'etale $p$-divisible group $\mathcal U$
over $\cO_F$. Indeed, finite unramified $G_F$-modules correspond
to finite \'etale commutative group schemes over this henselian ring.
The modules $U/p^mU$, with transition maps given by multiplication
by $p$, give the required system. Its Tate module is $U$.
The same equivalence extends $\nu_b$ to a morphism
$\mathcal U[p]\to\underline{\ZZ/p\ZZ}$.

The definition of $b_C$ and \eqref{a:factor} give
\[
 b_C=(p-1)^{-1}\nu_b\circ(\bmod p)\circ r\circ T_p(i).
\]
The integral $G_F$-map $r\circ T_p(i):T_pC\to U$ induces compatible
maps on the generic $p^m$-torsion for every $m$, since $F$ has
characteristic zero. These maps define a morphism of $p$-divisible
groups over $F$. By Tate's theorem
\cite[Theorem~4]{Tate}, it extends uniquely to a
morphism
\[
       \mathcal C[p^\infty]\longrightarrow\mathcal U
\]
over $\cO_F$. Indeed $\cO_F$ is a noetherian integrally closed
domain with fraction field of characteristic zero. The restriction
to $p$-torsion, followed by $(p-1)^{-1}\nu_b$, extends $b_C$ to
$\mathcal C[p]\to\underline{\ZZ/p\ZZ}$.

The pushout of $[p]$ on $\mathcal C$ along this last map is
finite \'etale. It becomes a trivial constant torsor after the
faithfully flat base change $[p]$, and finite \'etale morphisms
descend along this cover.

On the generic fiber $b=b_C\circ T_p(j)$ gives
\[
         \mathcal Z(J_n,b)\simeq j^*\mathcal Z(C,b_C).
\]
Indeed, $j$ takes a $p$-division point of $y$ to one of $j(y)$.
The factorization of $b$ makes this map compatible with the
pushout relations. It induces an equivariant map of torsors under
the same constant group, hence an isomorphism.
By properness, $j(y)$ extends to an $\cO_{F'}$-point of
$\mathcal C$. Pullback along this point extends the fiber at $y$
to a finite \'etale scheme over $\cO_{F'}$, proving the assertion.
\end{proof}

The order of these operations matters. Tate's theorem extends the
map on $p$-divisible groups before reduction modulo $p$ and imposes
no bound on $e(F/\Qp)$. For finite flat groups killed by $p$ the
analogous statement fails here. For example, over $F$ a choice
of $\zeta_p$ identifies $\mu_p$ with the constant group of order
$p$, but the special fiber of $\mu_p$ is connected.

\smallskip
\noindent\emph{The case $\theta_p=1$.}
In this case $M\ge M_0\ge5$. Indeed $M_0=1$ would give the
excluded trivial character, there is no character of conductor
two, and the primitive characters of conductors three and four
are odd.
Over $K_M=\QQ(\mu_M)$ we consider
\[
 X'=X_1^\mu(Mp;\Delta_p),\qquad J'=\operatorname{Pic}^0(X'),
 \qquad f:X_n\longrightarrow X' .
\]
This is the quotient of \cite[Definition (5.1.6)]{Ohta}.
Over $K_0$ the map $f$ first converts the point of order $Mp$
to a $\mu_{Mp}$-level structure and then forgets the generator
at $p$. It remembers only the tame embedding and the cyclic
subgroup of order $p$. In particular $f$ descends to $K_M$,
since $\Gal(K_0/K_M)$ changes the chosen generator only by
diamonds in $\Delta_p$. The image of $x_\infty$ is the rational cusp at
infinity of $X'$. The Abel--Jacobi map based there is denoted by $\alpha':X'\to J'$.

\begin{lemma}\label{a:semi}
Suppose $\theta_p=1$. At each $v\mid p$ of $K_0$ and for every
finite extension $F'/K_{0,v}$, the fiber of
$\alpha^*\mathcal Z(J_n,b)$ over $x\in X_n(F')$ is unramified
if $x$ is noncuspidal and its elliptic curve has potentially
good ordinary reduction at $v$.
\end{lemma}
\begin{proof}
The degree of $f$ is $p-1$. There are $p-1$ generators
of the subgroup of order $p$, and the tame marking rules out
nontrivial automorphisms. The endomorphism $f^* f_*$ of $J_n$
is the sum of the diamonds in $\Delta_p$. Each acts trivially
on the target of \eqref{a:control}. Thus
\[
 b'=(p-1)^{-1} b\circ T_p(f^*):T_pJ'\longrightarrow\mathbb F_p,
 \qquad b=b'\circ T_p(f_*) .
\]
The homomorphism $b'$ is surjective and defined over $K_M$.
Because $f_*\alpha=\alpha'f$, the torsor on $X_n$ over $K_0$
is the pullback by $f$ of $(\alpha')^*\mathcal Z(J',b')$.
Let $B'$ be the kernel of the induced map $J'[p]\to\ZZ/p\ZZ$.
The isogeny representing $\mathcal Z(J',b')$ is
$J'/B'\to J'$ induced by multiplication by $p$. Its kernel is
the constant group $\ZZ/p\ZZ$. In particular $J'$ has positive
dimension and $\alpha'$ is nonconstant.

Let $F$ be the completion of $K_M$ below $v$. Its absolute
ramification index is $1$. The Deligne--Rapoport model of
$X'$ over $\cO_F$ is semistable. Its only nonsmooth points
lie over supersingular points of $X_1^\mu(M)$ by
\cite[Theorem (5.2.4)]{Ohta}. The Jacobian $J'$ has semistable
reduction by \cite[Corollary (5.2.5)]{Ohta}, as does the source
of the isogeny by isogeny invariance. These statements use
$p\nmid M$ and $M\ge5$. In \cite[Section~5.2]{Ohta}, Ohta retains the hypotheses of his main
theorem. We explain which of them enter here. For $A=\Delta_p$ in his notation
the model is the usual $\Gamma_1(M)\cap\Gamma_0(p)$ model,
with the tame marking written in $\mu$-form. In the
Deligne--Rapoport argument cited in the proof of (5.2.4),
the change from full tame level to this marking is \'etale
near the supersingular points. Indeed, tame torsion is finite
\'etale and the marking has no stabilizer. Equivalently,
one can choose a complementary tame basis vector \'etale
locally. This argument applies on the entire noncuspidal
locus. At a cusp the change of tame level changes the Tate
parameter by a power dividing $M$, leaving the quotient
formally smooth after unramified base change. Thus the
description of the special fiber uses no invertibility
assumption on $\varphi(M)$.

Properness extends $f(x)$ to an $\cO_{F'}$-point of this model.
Its projection to tame level reduces to an ordinary point.
This can be checked after a finite extension giving good
ordinary reduction, since the tame marking extends there and
the model is separated. Hence the section meets the smooth
locus. Proposition (4.2.1) and Corollary (4.2.4) of \cite{Ohta}
now show that its fiber is unramified over $F'$.
The inequality $e(F/\Qp)=1<p-1$ enters in (4.2.1) over $F$.
The evaluation in (4.2.4) allows arbitrary finite $F'/F$.
\end{proof}

\subsection{The CM points and the contradiction}
We formulate the common geometric argument with precisely the
local condition used in the proof. In the following lemma
$m$ is a tame level and $N=mp$ is the full level.

\begin{lemma}\label{a:cm}
Let $m\ge5$, $p\nmid m$, $N=mp$ and $E=\QQ(\mu_N)$.
Write $\mathcal X=X_1^\mu(N)_{\cO_E[1/N]}$ and let
$\mathcal Z\to\mathcal X$ be a finite \'etale $\ZZ/p\ZZ$-torsor.
Assume the following for every $v\mid p$ and finite extension
$F'/E_v$. If $x\in\mathcal X(F')$ is a noncuspidal point whose
elliptic curve has potentially good ordinary reduction, the fiber
at $x$ is unramified over $F'$. Then the generic fiber of
$\mathcal Z$ is geometrically disconnected.
\end{lemma}

\begin{proof}
Suppose the generic fiber is geometrically connected. We will
choose a prime $q$ at which the reduced cover splits at every
supersingular point. The choice must work for CM lifts of
arbitrarily large conductor, so we first bound their splitting
fields uniformly in a ring class tower.

\smallskip
\noindent\emph{The auxiliary fields.}
We need an imaginary quadratic field $K$ in which all primes
dividing $N$ split, with $\cO_K^\times=\{\pm1\}$.
Dirichlet's theorem supplies a prime $d>3$ with
$d\equiv-1\bmod 8N$. Then $K=\QQ(\sqrt{-d})$ has discriminant
$-d\equiv1\bmod 8N$, as required. Since $p$ splits in $K$ and
is totally ramified in $\QQ(\mu_p)$, we have
$K\cap\QQ(\mu_p)=\QQ$. Chebotarev therefore gives an odd prime
$l\nmid N$ split in $K$ with $l\not\equiv1\bmod p$.
These choices satisfy \cite[(2.1.1)--(2.1.2)]{Ohta}.

For each prime power dividing $N$ exactly, we choose the
corresponding power of one of the two primes of $K$ above it.
Their product is an ideal $\mathfrak c$ with
$\cO_K/\mathfrak c\simeq\ZZ/N\ZZ$. We take the ray class field $K_{(N)}^{\rm ray}$
of modulus $N\cO_K=\mathfrak c\overline{\mathfrak c}$.
The full modulus allows us to treat all choices of a generator
at level $N$ at once. For $t\ge0$, write
$\mathcal O_t=\ZZ+l^t\cO_K$ and let $H_t$ be its ring class field. In particular $H_0$ is the Hilbert
class field. We put
\[
 \widetilde H_0=E K_{(N)}^{\rm ray},\qquad
 \widetilde H_t=\widetilde H_0 H_t,\qquad
 \widetilde H_\infty=\bigcup_{t\ge0}\widetilde H_t .
\]
The field $\widetilde H_0$ contains $H_0$, is abelian over
$K$ and is unramified over $K$ outside $N$. Its degree over $H_0$
need not be prime to $p$.

\smallskip
\noindent\emph{A common bound on the splitting fields.}
Let $D_H$ be the Sylow $p$-subgroup of
$\Gal(\widetilde H_0/H_0)$ and put
\[
 F_0'=\widetilde H_0^{D_H},\qquad F_t'=F_0'H_t,
 \qquad D_t=\Gal(\widetilde H_t/F_t').
\]
Then $D_t$ is a subgroup of $D_H$. The field $F_0'$ satisfies
\cite[(2.1.4)]{Ohta}. It is abelian over $K$, unramified above $l$,
ramified only at split primes of $K/\QQ$ and of degree prime to
$p$ over $H_0$. For a number field $L$ over $K$, write
$G_{L,m}$ for the Galois group of the maximal extension of $L$
unramified outside the primes over $m$. Denote
$\dim_{\mathbb F_p}H^1(G_{L,m},\mathbb F_p)$ by $h(L)$.
The primes of $K$ above $m$ are split over $\QQ$ and do not
divide $p$. Corollary (2.1.8) of \cite{Ohta} with $r=1$
bounds $h(F_t')$ independently of $t$, since the compositum
of all corresponding cyclic extensions eventually comes by
base change from a fixed finite layer. For the elliptic modular
density theorem of Hida used in that argument, see
\cite[Theorem (2.3.4)]{OhtaDensity}. Compare also
\cite[Corollary 4.3.6 and Lemma 4.3.7]{Vu}.

The extension $\widetilde H_t/F_t'$ is unramified outside $m$.
Indeed this follows by base change away from $mp$. At a prime
above $p$ the ray class modulus has exponent at most one.
Its local inertia image has order dividing $p-1$, since $p$
splits in $K$. The same holds for the cyclotomic field in the
compositum. Both inertia actions factor through the tame cyclic
quotient of order $p-1$, so the inertia in $\widetilde H_0/K$
has order prime to $p$. It intersects $D_H$ trivially.
This proves the assertion at $p$ as well.

Consequently $G_{\widetilde H_t,m}$ identifies with the open
subgroup of $G_{F_t',m}$ cut out by $\widetilde H_t$. Indeed
taking the normal closure of an extension unramified outside $m$
preserves that property here. Shapiro's lemma gives
\[
 H^1(G_{\widetilde H_t,m},\mathbb F_p)
   \simeq H^1(G_{F_t',m},\mathbb F_p[D_t]).
\]
Every composition factor of the regular representation of the
finite $p$-group $D_t$ over $\mathbb F_p$ is trivial. The long
exact sequences for a composition series give
\[
 h(\widetilde H_t)\le |D_t|\,h(F_t')\le |D_H|\,h(F_t').
\]
Thus the dimensions on the left are uniformly bounded.

Restriction from $\widetilde H_t$ to $\widetilde H_{t+1}$
is injective on these character groups. Indeed the relative
degree divides $[H_{t+1}:H_t]$, which is prime to $p$ by the
ring class number formula and $p\nmid l(l-1)$. The dimensions
therefore stabilize and restriction becomes bijective.
Writing $L_t$ for the compositum of the cyclic extensions of
$\widetilde H_t$ of degree $p$ unramified outside $m$, we obtain
an integer $t_0$ such that
\begin{equation}\label{a:stab}
 L_t=L_{t_0}\widetilde H_t\qquad(t\ge t_0).
\end{equation}
Indeed each character at level $t$ is the restriction of a
character at level $t_0$.

For a noncuspidal $x\in\mathcal X(\widetilde H_t)$ with
potentially good ordinary reduction at every place over $p$,
the fiber splits over $L_t$. Its splitting field has degree
one or $p$ since Galois acts by translations. Outside $N$
properness extends the point to an integral section and
\'etaleness gives unramifiedness. At $p$ we use the hypothesis
of the lemma. Only primes over $m$ remain.

\smallskip
\noindent\emph{Choice of the reduction prime.}
We apply Chebotarev to the normal closure of $L_{t_0}$ over
$\QQ$. There is an unramified prime $q>3$, $q\nmid Nl$, with Frobenius
in the class of complex conjugation. Restriction to $K$ and $E$
shows that $q$ is inert in $K$ and $q\equiv-1\bmod N$.
The Frobenius of $q\cO_K$ in the normal closure is the square
of a complex conjugation, hence trivial. Thus $q\cO_K$
splits completely in $L_{t_0}/K$. It also splits
completely in every $H_t/K$ since its contraction to the order
of conductor $l^t$ is the principal proper ideal generated by
$q$. By \eqref{a:stab}, $L_t=L_{t_0}H_t$ for $t\ge t_0$.
Consequently all places over $q$ in these fields have residue
field $\mathbb F_{q^2}$.

\smallskip
\noindent\emph{Reduction of CM points.}
We fix a place of $\overline{\QQ}$ above $q$. Let $B$ be a complex
elliptic curve with endomorphism ring $\cO_K$. As in
\cite[(3.1.3)--(3.1.5)]{Ohta}, consider the points of $X_0(N)$
represented by
\[
 B/D\longrightarrow B/(D+B[\mathfrak c]),
\]
where $D$ ranges over cyclic subgroups of $l$-power order.
Since $q$ is inert in $K$ and $q\nmid Nl$, the reduction
theorem of Vatsal and Cornut \cite{Vat02,Cornut}, in the form
of \cite[Theorem~(3.1.7)]{Ohta}, says that these points reduce
onto the geometric supersingular locus of $X_0(N)$.

We explain why all lifts of these points to $X_1^\mu(N)$
are defined over $\widetilde H_\infty$. This is the field
inclusion needed from \cite[Lemma~(3.2.1)]{Ohta}. The curve
$B/D$ has endomorphism ring $\mathcal O_t$ for some $t$, since
the isogeny has $l$-power degree. Choose a model over
$H_t=K(j(B/D))$. By Stevenhagen's theorem in the form of
\cite[Theorem~1.4]{BC}, the action on its
$N$-torsion modulo $\mathcal O_t^\times=\{\pm1\}$ becomes
trivial over the $N$-ray class field of the order $\mathcal O_t$.

In this situation that field equals $H_tK_{(N)}^{\rm ray}$.
Indeed, in the finite ideles of $K$ put
\[
 U_t=\widehat{\mathcal O}_t^{\,\times},\qquad
 U_t(N)=\{u\in U_t:u\equiv1\bmod N\widehat{\mathcal O}_t\}.
\]
Since $l\nmid N$ we have $U_t(N)=U_t\cap U_0(N)$. Moreover
\[
       K^\times U_t\cap K^\times U_0(N)=K^\times U_t(N).
\]
Indeed, if $au=bv$ with $a,b\in K^\times$, $u\in U_t$ and
$v\in U_0(N)$, then $b/a=u/v$ belongs to
$K^\times\cap U_0=\{\pm1\}\subset U_t$. Hence $v\in U_t(N)$.
The equality of fields follows by class field theory.

Over $\widetilde H_t$ we also have $\mu_N$. An embedding of
$\mu_N$ is specified by the image of $\zeta_N$, and a point
and its negative give isomorphic marked curves. Thus every
lift is rational over $\widetilde H_t$. To see that their
reductions exhaust the supersingular locus of $X_1^\mu(N)$,
one may extend the local field until the chosen CM isogeny
has good reduction. Its cyclic kernel is finite \'etale of
order $N$ and specialization identifies the geometric generators
in the two fibers. This gives the lifting assertion of
\cite[Proposition~(3.2.5)]{Ohta} with our larger ray field.

Now let $\bar x$ be any geometric supersingular point on
$X_1^\mu(N)$. The preceding argument gives a lift $x$ over
$\widetilde H_t$, with $t\ge t_0$ after enlarging the field.
It also shows that $\bar x$ is rational over $\mathbb F_{q^2}$.
The CM $j$-invariant is integral, and $p$ splits in $K$ and
is prime to the conductor. Thus $x$ has potentially good ordinary
reduction at every place over $p$, as in
\cite[Lemma~(5.3.8)]{Ohta}. Its fiber splits over $L_t$.
The residue field at a place of $L_t$ over our chosen place
is still $\mathbb F_{q^2}$. Pulling the cover back along the
integral section defined by $x$ gives a finite \'etale scheme
over a discrete valuation ring. Since its generic fiber splits,
normality gives a split scheme. In particular the fiber over
$\bar x$ splits over $\mathbb F_{q^2}$.

\smallskip
\noindent\emph{Passage to full level.}
The total space of the torsor is smooth and proper over the base.
By smooth proper base change in degree zero, its reduction at
our place over $q$ is geometrically connected, hence geometrically
irreducible. Let $X(N)^{(\zeta_N)}$ be the full level curve over
$\mathbb F_{q^2}$ with fixed Weil pairing $\zeta_N$. It is
Ihara's model by \cite[Remark (3.2.6)]{Ohta}, since $q\equiv-1\bmod N$.
The map to $X_1^\mu(N)$ retains the second vector in the order
of \cite[1.1.5]{FK} as the image of $\zeta_N$. It has degree $N$
since the other vector can be changed by any multiple of the
retained one. At the cusp above $\infty$ the retained vector
on the Tate curve is $\zeta_N$. The other vector is $q_{\rm T}^{1/N}$
or its inverse, according to the Weil pairing convention.
Here $q_{\rm T}$ is the Tate parameter. With $z=q_{\rm T}^{1/N}$,
the map on completed local rings is
\[
 \overline{\mathbb F}_q[[q_{\rm T}]]
       \longrightarrow \overline{\mathbb F}_q[[z]],
       \qquad q_{\rm T}\longmapsto z^N .
\]
Thus the cover is totally ramified at this cusp.

The pullback of the reduced torsor remains geometrically connected.
Otherwise its geometric monodromy would be a proper subgroup of
$\ZZ/p\ZZ$, hence trivial. Over $\overline{\mathbb F}_q$ the
degree $p$ function field extension of the reduced torsor would
then embed in the full level extension. Total ramification at the
cusp forces every nontrivial subextension to ramify there.
This contradicts \'etaleness.

We have obtained a nontrivial geometrically irreducible \'etale
cover of Ihara's curve. Every supersingular point still splits
completely, since it lies over a supersingular point at level
$\Gamma_1(N)$. Ihara's theorem excludes any nontrivial unramified extension
of the function field in which all these places split
completely \cite[Main Theorem, form $\mathrm{MT}\,2$]{Ihara}.
This is the required contradiction.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:addedcm}]
Suppose that $\Upsilon_L$ is not surjective and let $b$ be as in
\eqref{a:lambda}. We consider the torsor
$\alpha^*\mathcal Z(J_n,b)$ over $K_0$ on the $\mu$-model,
enlarging the level below if necessary.

This pullback extends to a finite \'etale torsor on the smooth
proper curve over $\cO_{K_0}[1/n]$. Indeed the relative Jacobian is an
abelian scheme there and its $p$-torsion is finite \'etale.
The map $b$ on the generic $p$-torsion extends uniquely by
normality of the base. The cusp section gives the requisite
extension of $\alpha$.

The generic fiber of this torsor is geometrically connected.
Over $\overline{\QQ}$, the total space of the torsor on $J_n$
is the quotient of $J_n$ by the kernel of $b:J_n[p]\to\mathbb F_p$.
This quotient is connected, so the torsor has nonzero class in
$H^1_{\et}(J_{n,\overline{\QQ}},\mathbb F_p)$.
Pullback by $\alpha$ is an isomorphism on this group. Indeed,
after identifying $\mathbb F_p$ with $\mu_p$ over $\overline{\QQ}$,
Kummer theory identifies pullback with the map on Picard
$p$-torsion. On both varieties this torsion lies in $\operatorname{Pic}^0$
since the N\'eron--Severi groups are torsion-free. The map on
$\operatorname{Pic}^0$ is the canonical isomorphism $J_n^\vee\to J_n$
up to sign. Hence the class on the curve is nonzero as well.
Its geometric monodromy is a nontrivial subgroup of the group
of prime order $\ZZ/p\ZZ$, so it is surjective.

The evaluations required in Lemma~\ref{a:cm} are unramified
by Lemma~\ref{a:etale} applied to $\alpha(x)$ when $\theta_p\ne1$,
and by Lemma~\ref{a:semi} when $\theta_p=1$. If $M\ge5$, we have contradicted
Lemma~\ref{a:cm} with $m=M$.

For $M<5$ we have $\theta_p\ne1$. Dirichlet's theorem and $p\ge5$ give a prime
$l_0\nmid Mp$ with $l_0\not\equiv\pm1\bmod p$ and $Ml_0\ge5$.
Over $\QQ(\mu_{Ml_0p})$ we pull the torsor back along the
forgetful morphism $X_1^\mu(Ml_0p)\to X_1^\mu(Mp)$, as in
\cite[after (5.1.7)]{Ohta}. Its geometric degree is $l_0^2-1$.
Indeed, a generic level $Mp$ object has no automorphisms, and
the extra structure amounts to a nonzero $l_0$-torsion point.
Since $p\nmid(l_0^2-1)$, this extension of geometric function
fields is linearly disjoint from the cyclic degree $p$ extension
defined by the torsor. The pullback is thus geometrically connected.
The condition on evaluations persists by Lemma~\ref{a:etale},
which allows all finite local extensions. Finally
$p\nmid Ml_0$, so Lemma~\ref{a:cm} at the enlarged
level gives the same contradiction.
\end{proof}

\subsection{Injectivity over the integral group ring}

\begin{proposition}\label{prop:iso}
For every $L$, including $L=\varnothing$, the Galois map
\[
                   \Upsilon_L:Y_L\xrightarrow{\sim}P_L
\]
is an isomorphism of $\La_L$-modules.
\end{proposition}

\begin{proof}
We keep the abbreviations $\La=\La_L$ and $R=\La/\mathfrak J_L$.
If $R=0$, Proposition~\ref{prop:addedfit} gives $Y_L=0$ and
Proposition~\ref{prop:addedgeom} gives $P_L=0$. Assume $R\ne0$.
By Propositions~\ref{setup:control} and~\ref{prop:addedgeom},
\[
            S\simeq \TT_{\quo}\simeq\Hom_{\La}(A,\La).
\]
In particular, $S$ is a faithful $A$-module. If $aS=0$, every
$f\in A^\vee$ satisfies $f(a)=(af)(1)=0$. Since $A$ is finite
free over $\La$, this forces $a=0$. Consequently
\[
 \Fitt_{A,0}(S)\subseteq\operatorname{Ann}_A(S)=0,\qquad
 \Fitt_{R,0}(P_L)=\Fitt_{A,0}(S)R=0.
\]
Here we used $P_L=S\otimes_A R$ and base change of Fitting
ideals. Applying base change again, now along $\La\to R$, gives
$\Fitt_{\La,0}(P_L)\subseteq\mathfrak J_L$ because
$P_L\otimes_{\La}R=P_L$. On the other hand,
Propositions~\ref{prop:addedfit} and~\ref{prop:addedcm} give
\[
  \mathfrak J_L=\Fitt_{\La,0}(Y_L)
      \subseteq\Fitt_{\La,0}(P_L).
\]
The inclusion follows by adjoining relations to a presentation
of $Y_L$ to present its quotient $P_L$. We have equality over
the integral group ring, even when $\mathfrak J_L$ is not
principal.

To detect the kernel of the surjection, consider
\[
       \La[1/p]=\cO[[T]][1/p][H].
\]
The base $\cO[[T]][1/p]$ is a regular Noetherian domain of
dimension one. Indeed $\cO[[T]]$ is regular local of dimension
two, its maximal ideal contains $p$, and the prime $(T)$
survives localization. The group algebra is finite \'etale
over this base, since $H$ is finite abelian of $p$-power order.
Explicitly, each cyclic factor adjoins a root of
$X^{p^a}-1$, whose derivative is a unit at that root.
Hence the localization of $\La[1/p]$ at each maximal ideal
is a discrete valuation ring.

Both modules are killed by $\eta_L\in\mathfrak J_L$, which is
a non-zero-divisor by Proposition~\ref{prop:addedopen}. After
localization at any of the above maximal ideals the two modules
thus have finite length. The valuation of the zeroth Fitting
ideal of a finite length module over a discrete valuation ring
is its length, by elementary divisors. The two lengths agree,
so the localized surjection is an isomorphism. This proves
$\ker(\Upsilon_L)[1/p]=0$. Finally $Y_L$ embeds in the
$\cO$-free module $Z_L$ by Proposition~\ref{prop:addedopen}.
The kernel has no $p$-torsion and must vanish.
\end{proof}

The use of a faithful module here is related to the modular
proof of the main conjecture in \cite[pp.~7--8]{Lens}.
It remains to determine the value of the inverse on a
symbol. For example, on $\cO[[T]]/(T^2)$ multiplication by
$1+T$ is an automorphism indistinguishable from the identity
after multiplication by $2T$. To identify the inverse we will
keep track of the maps themselves in the two cusp calculations.

\par\addvspace{1.8em}
\phantomsection
\addcontentsline{toc}{part}{Part II. Identification of the inverse}
\begin{center}
{\large\bfseries Part II. Identification of the inverse}
\end{center}
\nopagebreak

\section{Integral zeta maps and the two cusp calculations}\label{sec:G}

We use Kato's zeta elements \cite{Kato} in the fixed-level
construction of Fukaya and Kato \cite{FK}. The relation between
Coleman power series for $K_2$ and $p$-adic zeta functions of
modular forms goes back to Fukaya \cite{Fu03}. In the spirit of
the integral refinement of Fukaya, Kato and Sharifi \cite{FKS},
we keep one smoothing operator throughout the tower. We prove
integrality on the original Manin symbols, retaining the entire
Sylow $p$-subgroup $H$ of the diamond group.

We use the same ordered cup of Siegel units at two sets of cusps.
At the cusps above zero, its geometric order determines the
Eisenstein reduction of the first local coordinate
$xZ_{\mathscr D}$ (Proposition~\ref{g:zero}). At the cusps above
infinity, specialization of the cup computes the image of the
zeta map on the norm quotient under $\beta_{\eta^\circ}$ (Proposition~\ref{g:infinity}).
The calculation at zero holds over the entire Hecke algebra.
At infinity we work with $L=L_p$, including $L=\varnothing$,
and pass to the quotient by the separate norms before dividing
the period. We keep integral coefficients throughout both
calculations.

\subsection{Duality and the edge map}

There are two independent levels. At the modular level
$n=Mp^r$ with $r\ge1$, the curves are
$\mathcal X_r=X_1(n)$ and $\mathcal Y_r=Y_1(n)$.
At the cyclotomic level we use $m=p^s$ with $s\ge0$.
Let $\QQ_s$ be the maximal subfield of $\QQ(\mu_m)$ of $p$-power
degree, $\Gamma_s=\Gal(\QQ_s/\QQ)$, and
$\mathcal O_s=\mathcal O_{\QQ_s}[1/Mp]$. In particular
$\QQ_0=\QQ_1=\QQ$. We use $\sigma_b$ for the image of $b$ in
$\Gamma$ and also for its projection to $\Gamma_s$.

We take Poincar\'e duality with the class of the path on the left.
For Hochschild--Serre we put arithmetic cochains first. Explicitly,
\begin{equation}\label{g:pd}
 \int\operatorname{PD}(\gamma)\wedge h=\int_\gamma h,\qquad
 d_{\rm tot}=d_G+(-1)^i d_{\rm geom}
 \quad\text{in arithmetic degree }i .
\end{equation}
The test class $h$ has compact support when $\gamma$ is a relative
path. We suppress the Betti twist generator $2\pi i$.

For $\mathcal U=\mathcal X_r$ or $\mathcal Y_r$, the edge map
after character projection is an isomorphism
\[
 \operatorname{HS}_{\rm ar}:
 H^2_{\et}(\mathcal U_{\mathcal O_s},\Zp(2))_\theta
 \xrightarrow{\ \sim\ }
 H^1\big(\mathcal O_s,H^1_{\et}(\mathcal U_{\overline{\QQ}},
                         \Zp(2))_\theta\big).
\]
For finite coefficients, the higher direct images on the
arithmetic base are locally constant by smooth proper base
change and the localization sequence for the finite \'etale
cusp divisor. Their stalks are the geometric cohomology groups.
In degrees zero and two the diamond action is trivial, so
$e_\theta$ leaves only degree one. We identify cohomology on the
base with continuous Galois cohomology, then take inverse limits.
The edge map commutes with trace, restriction and the Hecke
correspondences.

Here is a cochain model that also applies to the restriction
to the cusps used below. With finite coefficients, take the
filtered direct limit of the \'etale cochain complexes over finite
Galois covers of the arithmetic base, using a functorial resolution.
The cohomology of this complex of discrete Galois modules is the
geometric cohomology. Indeed, after a finite cover trivializing
the higher direct images, their positive-degree cohomology dies
in the direct limit by the $K(\pi,1)$ property for $p$ on the
base and its finite covers \cite[proof of Proposition~2.3]{Schmidt}.
Here $p$ is odd and is inverted on the base. Cartan--Leray
descent thus gives the double complex in \eqref{g:pd}.
For the cusp divisor the complex is quasi-isomorphic to its
degree-zero cocycles. To use the latter as the target of an
actual cochain map, replace the curve complex by its homotopy
pullback along this quasi-isomorphism. This replacement preserves
the curve complex up to quasi-isomorphism and is concentrated
in nonnegative degrees.

For a local parameter $z$ at a cusp, let $v_z$ be the geometric order
normalized by $v_z(\kappa(z))=1$. We check its sign on paths.
With the \v Cech differential on local roots given by $r_j/r_i$,
the geometric Kummer class of a unit $g$ is represented over
$\mathbb C$ by $-d\log(g)/(2\pi i)$. To see why, let
$l_i=\log(g)/(2\pi i)$ on a cover admitting local logarithms.
The integral cocycle $l_j-l_i$ reduces modulo $p^a$ to the Kummer
cocycle given by the roots $\exp(2\pi i l_i/p^a)$.
With total differential $\delta_{\check C}+(-1)^i d_{\rm dR}$
in \v Cech degree $i$, subtracting the total differential of
$(l_i)$ leaves $-dl_i$. This calculation uses integral cohomology
before reduction modulo $p^a$.

Let $h_z$ be the differential of a cutoff function equal to one
near the cusp and zero outside a small disc. Stokes' formula gives
$\int d\log(g)\wedge h_z/(2\pi i)=\operatorname{ord}_z(g)$.
On the other hand $\int_\gamma h_z$ is the coefficient
$\partial_z\gamma$ of this cusp in the boundary of $\gamma$.
The local Kummer class of the parameter generates the cohomology
of the punctured disc. Hence
\begin{equation}\label{g:order}
                v_z(\operatorname{PD}(\gamma))=-\partial_z\gamma .
\end{equation}
In particular $[0:1]_r$ goes from $\infty$ to $0$. Its homology
boundary at $0$ has coefficient $1$, and its geometric Kummer
order there is $-1$.

\begin{conventionremark}[Comparison of signs]
In \cite[Remark 2.6, (2.1)]{Sh21} the form attached to a unit
$g$ is $+d\log(g)/(2\pi i)$. There the order of $g$ is the
coefficient of the cusp in the boundary of the corresponding
path. With our \v Cech differential the form has the opposite sign. We keep the path class on the left in
\eqref{g:pd}, so the sign change appears in \eqref{g:order}.
The arithmetic Kummer cocycle is still
$\sigma\mapsto\sigma(g^{1/p^a})/g^{1/p^a}$.

There is a second choice in the definition of the period.
In \eqref{eq:period} we put the compactly supported class on
the left and the class of $g_{0,1/n}^{-1}$ on the right.
The latter contributes $+d\log(g_{0,1/n})/(2\pi i)$ before
the Atkin--Lehner involution. Thus the identity coefficient of
the period is $-2\int_\gamma E_{n,1}(z)\,dz$, as in
\cite[Step~1, (6)]{Lens}. We compute the connecting map at
infinity below with these conventions. The factor of two
in \eqref{g:period} agrees with the corestriction in
\eqref{xa:sh},
cf.\ \cite[Remark~9]{Lens}.
\end{conventionremark}

\subsection{From Siegel units to integral zeta maps}

The three-term relation for symbols of Siegel units is one
obstacle to integrality. Goncharov \cite{Goncharov} and Brunault \cite{Br08} developed a motivic approach to this
relation. At level $N$, \cite[Section~3]{Br25} gives a proof after
inverting $6N$. Busuioc, Park, Patashnick and Stevens \cite{BPPS}
give a construction with values in Beilinson--Kato distributions.
Here $p$ divides the level, so the issue is to control the integral
image of a smoothed cup without assuming that smoothed symbols
generate the localized lattice.

The curve $Y(m,nm)$ parametrizes elliptic curves with points
$P',Q'$ generating a copy of $\ZZ/m\oplus\ZZ/(nm)$.
The map to $\mathcal Y_r$ retains $mQ'$. The Weil pairing of
$P'$ and $nQ'$ specifies the cyclotomic component over $\QQ(\mu_m)$.
The unit of index $(i/m,k/(nm))$ is attached to $iP'+kQ'$.
In the standard Tate marking this point has parameter
$h=(q')^{i/m}\zeta_{nm}^k$, where $q'=q_{\rm an}$.

Let $c,d>1$ be prime to $6Mp$. The expansion of the smoothed unit
$\,{}_c g_{i/m,k/(nm)}$ at this marking is $\,{}_c\Theta(h)$,
where \cite[Proposition~1.3(3)]{Kato} and \cite[2.1.1]{FK} give
\begin{align*}
 \gamma_{q'}(h)&=\prod_{j\ge0}(1-(q')^jh)
                   \prod_{j\ge1}(1-(q')^jh^{-1}),\\
 {}_c\Theta(h)&=(q')^{(c^2-1)/12}(-h)^{(c-c^2)/2}
           \frac{\gamma_{q'}(h)^{c^2}}{\gamma_{q'}(h^c)} .
\end{align*}
For $c\equiv1\bmod nm$, dividing the smoothed class by $c^2-1$
in additive notation defines $g_{i/m,k/(nm)}$ in the rationalized
unit group. For any admissible $c$ the relation in that group is
$\,{}_cg_{\alpha,\beta}=g_{\alpha,\beta}^{c^2}/g_{c\alpha,c\beta}$.
All cups below use the integral smoothed units.

For $\widetilde S$ we use the generators $(a:b)$ of
Section~\ref{sec:maps} with $p\nmid b$ and $(a,b,M)=1$.
For $S$ we impose $M_0p\nmid a$ as well, by
Lemma~\ref{lem:addedsymbol}. We write $a_r=p^{r-1}a$.

We fix the auxiliary integers for the entire tower by
\begin{equation}\label{g:smooth}
 c=d=1+6Mp,\qquad
 \mathscr D=(c^2-\sigma_c)(d^2-\sigma_d[d]^{-1}),\qquad
 \mathscr D_0=\mathscr D\big|_{X=0}.
\end{equation}
Here $\mathscr D\in\La[[X]]$, and we use the same notation for
its images in coefficient algebras. The four-term combination
of \cite[2.4.6]{FK} on a tower symbol is
\[
 c^2d^2(a:b)-d^2\sigma_c(ca:b)
       -c^2\sigma_d(a:db)+\sigma_{cd}(ca:db)
 =\mathscr D(a:b).
\]
Indeed $ca_r=da_r=a_r$ modulo $n$, and multiplication of both
entries by $d$ acts as $\langle d\rangle_{\rm FK}=[d]^{-1}$
by \cite[2.4.1(2)]{FK}. We incorporate $\mathscr D$ in the image of each original
generator. For this, choose a matrix
$\left(\begin{smallmatrix}i&j\\k&l\end{smallmatrix}\right)
\in\operatorname{SL}_2(\ZZ)$ with $(k,l)\equiv(a_r,b)\pmod n$.
The two rows of its transpose specify the points $iP'+kQ'$ and
$jP'+lQ'$. Starting with the ordered cup
\[
 \kappa({}_c g_{i/m,k/(nm)})\ \cup\
 \kappa({}_d g_{j/m,l/(nm)})
\]
we take the trace from $Y(m,nm)$ to $\mathcal Y_r$ over
$\QQ(\mu_m)$ and then corestrict to $\QQ_s$. We denote the
result by $C_{r,s}(a_r,b)\in H^2_{\et}((\mathcal Y_r)_{\mathcal O_s},\Zp(2))$,
suppressing $c,d$ in the notation. This is the trace of
\cite[2.4.2]{FK} with the additional corestriction in \cite[Remark 3.2.2]{FKS}. For $s=0$
we require $M_0p\nmid a$. The two units in this case are
$\,{}_c g_{0,a_r/n}$ and $\,{}_d g_{0,b/n}$.

\smallskip\noindent
\emph{The two transition maps.}
Independence of the matrix follows from \cite[2.4.2]{FK}, and
the cyclotomic norm is \cite[Proposition~2.4.4]{FK}.
For the modular trace take $k\equiv a_r\bmod n$, $l\equiv b\bmod pn$
with $(pk,l)=1$, and $il-pkj=1$. For instance, fix $l=b$ and
choose $k$ prime to each prime divisor of $b$ outside $n$ by
the Chinese remainder theorem. Primitivity handles the other
prime divisors of $b$. The matrices defining the two cups have rows
\[
 \begin{pmatrix}i&pk\\j&l\end{pmatrix}
 \quad\text{at }pn,\qquad
 \begin{pmatrix}i&k\\pj&l\end{pmatrix}
 \quad\text{at }n.
\]
Under $(P',Q')\mapsto(P',pQ')$ the Weil pairing component is
unchanged. The first unit upstairs is pulled back from downstairs.
As $Q'$ runs through the $p^2$ lifts, the points $jP'+lQ'$ run
through all $p$-division points of $pjP'+l(pQ')$, since $p\nmid l$.
Every lift is admissible since $p\mid n$ and the Weil pairing
is unchanged. The distribution relation for the second smoothed
unit \cite[2.1.2]{FK} and the projection formula give the lower
cup. This applies also at $s=0$ when $M_0p\nmid a$.

\smallskip\noindent
\emph{Changing the smoothing integers.}
At fixed modular level let $c',d'>1$ be prime to $6Mp$ and
congruent to $1$ modulo $n$, and set
$\mathscr D'=(c'^2-\sigma_{c'})(d'^2-\sigma_{d'})$.
For $s\ge1$ the cups with the indicated auxiliary integers satisfy
\begin{equation}\label{g:cross}
 \mathscr D' C^{c,d}_{r,s}(a_r,b)=
 \mathscr D C^{c',d'}_{r,s}(a_r,b).
\end{equation}
For an integer $f$ prime to $6Mp$, let $\mu_f$ act on a Siegel
unit by scaling its marked point by $f$. The identity of units
in \cite[Proposition~1.3(2)]{Kato} gives
\[
 (f^2-\mu_f)\kappa({}_e g)=(e^2-\mu_e)\kappa({}_f g).
\]
It holds integrally, even if $e$ and $f$ have a common factor.

Scaling the points in the two rows $(i,k),(j,l)$ by $e,f$
contributes $\sigma_{ef}$ after trace and changes the indices to
$(ek,fl)$. Indeed the matrix with rows $(f^{-1}i,ek),(e^{-1}j,fl)$
has determinant $1$ modulo $nm$ and lifts to $\mathrm{SL}_2(\ZZ)$.
Pullback along $(P',Q')\mapsto(efP',Q')$ gives the scaled rows,
and covers $\zeta_m\mapsto\zeta_m^{ef}$. Simultaneous scaling of
the two indices by $f$ with the Weil pairing fixed acts by $[f]^{-1}$
via $(P',Q')\mapsto(f^{-1}P',fQ')$. As all four integers fix
$a_r$ modulo $n$, scaling the second index alone has the same
effect. Thus the two scaling operations on the entries become
$\sigma_e$ and $\sigma_f[f]^{-1}$, respectively, after trace.
For $e=c'$ and $f=d'$ the diamond factor is trivial at level
$n$. Applying the Kummer identity in each entry of the cup
and then tracing proves \eqref{g:cross}.

\smallskip\noindent
\emph{Integral relations.}
To specify the target over the tower, write
$\widetilde W=\widetilde{\TT}(1)[[X]]$, with the action on the
power series factor given by $\sigma_{a(g)}^{-1}$ for $g\in G$.
Shapiro's lemma identifies $H^1(G,\widetilde W)$ with the inverse
limit of $H^1(\mathcal O_s,\widetilde{\TT}(1))$ under corestriction.

At a fixed $r$, we write $N=\widetilde{\TT}_r(1)$ for the ordinary
localized open lattice at level $n$ with the extra twist. The
group $H^1(G,N[[X]])$ is torsion free over $\cO[[X]]$.
Indeed, by \eqref{eq:addedboundary} and \eqref{eq:eis}, the
composition factors of $N/pN$ have characters $\omega$ and
$\bar\theta\omega^2$, allowing repetitions. One may see this by
filtering by powers of the maximal Hecke ideal on the closed lattice. On the boundary, Galois translates
the root labels through the groups $D_i$ after the
$\theta$-projection. These $p$-groups have only trivial simple
constituents before twisting. Both characters
are nontrivial on $\Delta'$, so their kernels cannot cover
$\Delta'$. Lift an element outside both kernels to $g\in G$
with trivial $\Gamma$-component. Then $g-1$ is invertible on
$N/pN$, hence on $N$ and on $N[[X]]/h$ for every nonzero
$h\in\cO[[X]]$. Since $N$ is free over $\cO$, the coefficient
sequence for multiplication by $h$ yields
\[
 H^1(G,N[[X]])[h]
  =\im\big(H^0(G,N[[X]]/h)\longrightarrow H^1(G,N[[X]])\big)=0 .
\]

At fixed $n$, \cite[Theorem~3.1.5 and Propositions~3.1.7--3.1.8]{FK}
give a Hecke-linear map after inverting the regular cyclotomic
scalars. We use the extra twist of Proposition~3.1.8 and then
corestrict to $\QQ_s$. For $s\ge1$, restriction after this
corestriction is $p-1$ times the projector to the trivial
Teichm\"uller component of the twisted system. We use actual
corestriction throughout. In the balanced tensor product,
conjugation on the twisted symbol acts as $\sigma_{-1}^{\mathrm{full}}$.
Its image $\sigma_{-1}$ in $\Gamma$ is trivial. Thus projection
to the plus part introduces no further factor. The two path conventions agree on the plus
part by Section~\ref{sec:paths}.

Let $z_r$ denote this localized map, with the sign chosen to
give the negative of the arithmetic-first edge of the ordered cup.
For $c',d'\equiv1\bmod n$, Proposition~3.1.8(i) gives
\[
 \mathscr D' z_r([a_r:b]_r^+)
     =-\big(\operatorname{HS}_{\rm ar}
                         C^{c',d'}_{r,s}(a_r,b)\big)_{s\ge1}.
\]
Here and below we project both sides to the ordinary localized
$\theta$-component. The constant term
$(c'^2-1)(d'^2-1)$ of $\mathscr D'$ is nonzero. We may therefore
cancel $\mathscr D'$ in the localized target after applying
\eqref{g:cross}, obtaining
\[
 \mathscr D z_r([a_r:b]_r^+)
     =-\big(\operatorname{HS}_{\rm ar} C^{c,d}_{r,s}(a_r,b)\big)_{s\ge1}.
\]
Only the cyclotomic scalars have been inverted. The right side
belongs to $H^1(G,N[[X]])$, which injects into this localization.
Consequently every linear or Hecke relation among these projected
symbols holds integrally among the corresponding systems of cups.
No projection on a character of $H$ is needed.

The trace calculation on the generators now gives a
$\widetilde A[[X]]$-linear map
$\widetilde Z_{\mathscr D}:\widetilde S[[X]]\to H^1(G,\widetilde W)$.
Indeed, we may test a relation at each $r$ and take inverse
limits as in Section~\ref{sec:coh}. On the closed source we
use the classes at $s=0$ for the generators of
Lemma~\ref{lem:addedsymbol}. The two formulas are
\begin{align}
 \widetilde Z_{\mathscr D}((a:b))&=
   -\big(\operatorname{HS}_{\rm ar} C_{r,s}(a_r,b)\big)_{r,s\geq1},
       \label{g:Z}\\
 Z^\sharp_{\mathscr D}((a:b))&=
   -\big(\operatorname{HS}_{\rm ar} C_{r,0}(a_r,b)\big)_{r\geq1}
       \qquad(M_0p\nmid a).
       \label{g:sharp}
\end{align}
Ordinary projection and localization on the $\theta$-block are
understood on the right. Write $Z_{\mathscr D}$ for the restriction
of the first map to $S_B=S[[X]]$, where $B=A[[X]]$. The norm
to $m=1$ in \cite[Proposition~2.4.4]{FK} introduces $1-U_p$,
so on the indicated generators
\begin{equation}\label{g:norm}
        \ev_0 Z_{\mathscr D}=u Z^\sharp_{\mathscr D}\ev_0 .
\end{equation}
We will prove that the second formula respects all relations
and that both maps lift to the cohomology of the compactified
curve. In the target, $\TT_B^\dagger$ denotes $\TT[[X]]$
with action $g\mapsto\kappa_p(g)\sigma_{a(g)}^{-1}\rho(g)$.
The subscript $\mathrm{op}$ imposes the unramified condition at
the primes of $M_0$ only. It refers to the arithmetic base.

\subsection{A fixed local coordinate at the prime \texorpdfstring{$p$}{p}}
Sharifi's intermediate Coleman map and local zeta map
\cite[Theorem~4.15 and Proposition~4.23]{Sh21} explain how a
local comparison can be made before specializing the cyclotomic
variable. Here we need a coordinate on cochains that also works
on the image lattices of Section~\ref{sec:K}.

We work over the full coefficient ring $\La$, before
passing to any norm quotient. This construction is local
and applies to every level $M_L$.

We use two local parameters. The variable $w$ will specialize
to $u=1-U_p$, while $X$ retains the cyclotomic action. Over
$\cC=\La[[w,X]]$ the universal rank one representation of
$G_{\QQ_p}$ has character
\[
     \kappa_p(g)(1-w)^{\nu(g)}(1+X)^{-\chi(\kappa_p(g))}.
\]
Its residual representation is $k(1)$, with cohomology of
dimensions $0,2,1$ in degrees $0,1,2$ by local Kummer theory
and duality. Here is the coefficient argument for the local model.
Truncating at two-cocycles gives a complex of flat
$\cC$-modules, as in Proposition~\ref{prop:addedopen}.
Indeed, continuous cochains lift under surjections of compact
finitely generated modules, and two-cocycles lift because the
kernel has zero cohomology in degree three. Applying a finite
presentation therefore identifies the complex on any finitely
generated $\cC$-module with the tensor product of the complex on
$\cC$ with that module. Reducing successively by $X,w,T,p$ and
using compact Nakayama gives finite generation of cohomology.
Thus Lemma~\ref{lem:minimal} and the residual dimensions give
a minimal model $\cC^2\to\cC$ in degrees one and two. We fix
a comparison with local cochains. It is functorial for coefficient
maps by the tensor description.
\begin{lemma}\label{lem:local}
There is a choice of bases with differential $(-w,X)$. At $w=X=0$
the target coordinate is the invariant and the first basis
vector is $\kappa(p)$. At $w=0$ the first coordinate $x$ sends
the compatible local classes
\[
 \mathbf c_s=\cor_{\QQ_p(\mu_{p^s})/(\QQ_s)_p}
                         \kappa(1-\zeta_{p^s}),\qquad s\ge1,
\]
to $1$ in the inverse limit. Here $\QQ_s$ is the subfield of
$p$-power degree in $\QQ(\mu_{p^s})$ of index $p-1$.
\end{lemma}
\begin{proof}
At $w=X=0$, Kummer and the local invariant identify degrees one
and two with free modules of ranks two and one over $\La$.
The differential there is zero. We lift the basis $\kappa(p)$,
$\kappa(t)$ in degree one and the class of invariant one in degree
two. With the local Artin
map sending $p$ to arithmetic Frobenius, local duality gives
\[
 \inv(\nu\cup\kappa(p))=1,\qquad
 \inv((\chi\circ\kappa_p)\cup\kappa(t))=-1
\]
and the cross terms vanish, cf.\ \cite[Lemma 4.7]{Sh21}.
In fact the Artin image of the unit $t$ acts by $t^{-1}$ on
$p$-power roots of unity.

The linear part of the differential is the connecting map for
reduction from $\cC/(w,X)^2$ to $\cC/(w,X)$. We may compute it
on cochains by this functoriality. For a cocycle $z$ at the
origin let $\widetilde z$ be its constant lift. The inhomogeneous differential is
$g\widetilde z(h)-\widetilde z(gh)+\widetilde z(g)$. Only its
first term varies with the action. Hence
\[
 d\widetilde z(g,h)\equiv
   -\big(w\nu(g)+X\chi(\kappa_p(g))\big)\,g z(h)
                     \pmod{(w,X)^2},
\]
where the action on the right is the one at the origin.
This is a left cup product. Applying the two invariant formulas
to $z=\kappa(p),\kappa(t)$ gives the linear term $(-w,X)$.
Each higher order term belongs to $(w,X)^2$, so the full row is
$(-w,X)C$ for a matrix $C\equiv1\bmod(w,X)$. A change of basis
by $C^{-1}$ gives the exact row.

At $w=0$ the kernel is the first line. The cyclotomic norm
relations make the classes $\mathbf c_s$ compatible under
corestriction. By Shapiro they give a class $\mathbf c$ in
this kernel. Its specialization at $X=0$ is $\kappa(p)$ since
$N_{\QQ_p(\mu_p)/\QQ_p}(1-\zeta_p)=p$. Thus the first coordinate
of $\mathbf c$ is a unit congruent to one modulo $X$. Dividing
all three coordinates by a common lift of this unit to $\cC$
preserves the row and the invariant at the origin.
\end{proof}

\subsection{The integral comparison at the two cusps}
\begin{proposition}\label{prop:addedzeta}
At every squarefree enlargement, the formulas
\eqref{g:Z} and \eqref{g:sharp} give Hecke-linear maps
\[
 Z_{\mathscr D}:S_B\longrightarrow H^1_{\mathrm{op}}(\TT_B^\dagger),
 \qquad
 Z^\sharp_{\mathscr D}:S\longrightarrow H^1_{\mathrm{op}}(\TT(1)).
\]
They satisfy \eqref{g:norm}. For the first coordinate $x$ of
Lemma~\ref{lem:local} one has
\begin{equation}\label{eq:addedq}
 xZ_{\mathscr D}=q_{\mathscr D}\id_{S_B},\qquad
 q_{\mathscr D}\in B,\qquad
 \bar q_{\mathscr D}=-\overline{\mathscr D}\,\sigma(\eta)
                         \quad\text{in }D .
\end{equation}
If $L=L_p$, projection to $Q^\circ(1)$ induces
$\bar Z_{\mathscr D}^{\sharp,\circ}:P_L^\circ
\to H^1_{\mathrm{op}}(Q^\circ(1))$. One has
\begin{equation}\label{eq:addedbeta}
 \beta_{\eta^\circ}\bar Z_{\mathscr D}^{\sharp,\circ}
   =\mathscr D_0 J\varpi_L^\circ
   \colon P_L^\circ\longrightarrow H^2_{\mathrm{op}}(V^\circ).
\end{equation}
\end{proposition}

The proof is given in three steps. Lemma~\ref{g:strict} constructs
the lifts. Propositions~\ref{g:zero} and~\ref{g:infinity} prove
\eqref{eq:addedq} and \eqref{eq:addedbeta}, respectively.

\subsection{Closed lifts and the local conditions}

\begin{lemma}\label{g:strict}
The maps of Proposition~\ref{prop:addedzeta} exist, are
Hecke-linear and satisfy \eqref{g:norm}. Their images in
the cohomology of the open curve determine them uniquely.
\end{lemma}
\begin{proof}
At level $r$ let $S_r$ be the specialization of $S$ by
Proposition~\ref{setup:control}. The same $g-1$ is invertible on $C_r(1)[[X]]$,
also at $X=0$ and modulo every $p^b$. Hence the boundary has
zero arithmetic invariants and its first cohomology is
$p$-torsion-free. The polynomial $\mathcal P_q$ of
\eqref{eq:addedpol} kills the boundary. Its nonzero determinant
on $S_r$ over $\cO$ kills the boundary image of the level $r$
map on $S_r[[X]]$. Indeed, the image in the boundary is zero
on $\mathcal P_q S_r[[X]]$ by Hecke linearity, and this submodule
contains $(\det\mathcal P_q)S_r[[X]]$ by the adjugate identity. Thus this image vanishes.
The lift to the closed curve is unique.

At $s=0$ we use Lemma~\ref{lem:addedsymbol}. For a retained
stratum put $D_*=d_{J_0}$ and $m_*=n/D_*$. A Tate marking at
a cusp of this stratum has the form
\[
       \zeta_{D_*}^{B'}q_{\rm an}^{A'/m_*},
       \qquad (A',m_*)=(B',D_*)=1 ,
\]
since $(m_*,D_*)=1$. Its residue field is
$\QQ(\mu_{D_*})$. Indeed the first label of order $m_*>2$
fixes the sign, and the second is a primitive root label.
A parameter is $q_{\rm an}^{1/m_*}$.
Neither $a_r$ nor $b$ is divisible by $m_*$. Therefore both
Tate arguments have nonzero fractional exponent after translation,
also after smoothing. In the Tate product the factors with strictly positive
exponent have constant term one. Translating the smoothed
arguments to fractional exponents between zero and one
multiplies their leading coefficients only by signs and powers
of $\zeta_{D_*}$, by the translation formula following
\eqref{g:trace}. The leading coefficients thus lie in
$\pm\mu_{D_*}$.
Their Kummer classes vanish in this field since $p\nmid D_*$.
In particular $h_2\kappa(A_1)-h_1\kappa(A_2)=0$ in the notation
of that calculation. Shapiro on each cusp orbit thus gives zero
boundary integrally. This proves existence and uniqueness of
the closed lifts in \eqref{g:sharp} on these generators.

Uniqueness makes both lifts compatible with trace.
The cyclotomic norm formula \cite[Proposition~2.4.4]{FK} gives
$\ev_0 Z_{\mathscr D}=u Z^\sharp_{\mathscr D}\ev_0$ on generators.
Multiplication by $u$ on $H^1(G,\TT(1))$ is injective. In fact
$u$ is injective on $\TT$. The element $g$ chosen above works
at every level. Its operator $g-1$ is also invertible on the
closed lattices by the same composition-factor argument. The
inverses commute with trace and $u$, giving an inverse on
$\TT(1)/u$. The coefficient sequence
therefore proves the assertion. Any linear or Hecke relation
between the generators in \eqref{g:sharp} now follows by
multiplying by $u$ and applying \eqref{g:norm}. This proves
well-definedness over the closed curve, with the specified sign.

It remains to impose the unramified conditions at the primes
dividing $M_0$. For either coefficient module $N$,
inflation--restriction and the defining fiber identify
$H^1_{\mathrm{op}}(N)$ with the kernel of
\[
 H^1(G,N)\longrightarrow
       \bigoplus_{\ell\mid M_0}H^1(I_\ell,N)^{\Fr_\ell=1}.
\]
Indeed inflation induces an isomorphism in degree zero and an
injection in degree one.

Put $K_\ell=\ker(I_\ell\to\Zp(1))$ and $W_\ell=\TT^{K_\ell}$.
The group $K_\ell$ has pro-order prime to $p$, so its image on
$\TT$ is finite of order prime to $p$. In fact the kernel of
reduction modulo the maximal ideal of the weight ring is pro-$p$.
Averaging makes $W_\ell$ a direct summand over $\Lambda_{\rm wt}$.
We claim that $W_\ell=\TT^{I_\ell}$. It suffices to check this
on the rational weight two spaces. Every newform constituent has
the full exponent at $\ell$ because the residual character has
that conductor. All degeneracies are away from $\ell$, so $U_\ell$
acts on each copy by $a_\ell(f)\ne0$ as in the proof of
\eqref{eq:addedlocalrel}. By \cite[(14.10.2)--(14.10.3)]{Kato}
the space $V_f^{I_\ell}$ is a line and the determinant on $K_\ell$
is nontrivial. Hence $V_f^{K_\ell}=V_f^{I_\ell}$.
Dualizing the $K_\ell$-average gives the same equality for
$V_f^\vee$. This proves the claim by passage to the integral
lattices and the limit.

The Tate twist cancels in taking homomorphisms from $\Zp(1)$,
so for $N=\TT_B^\dagger$ the summand on the right is
\[
 \ker(\Fr_\ell-\sigma_\ell\mid W_\ell[[X]]).
\]
It vanishes. Indeed $W_\ell$ is finite free over $\Lambda_{\rm wt}$
by the averaging idempotent. Over the fraction field of this weight
ring the nonconstant series $(1+X)^{\chi(\ell)}$ is transcendental
over the constant field. Indeed its formal derivative is nonzero,
whereas every algebraic series over a constant field of
characteristic zero has zero derivative by separability.
Here $\chi(\ell)\ne0$ since $\ell$ is not a root of unity.
Thus $\Fr_\ell-\sigma_\ell$ has nonzero determinant.
At $X=0$ the corresponding summand is a submodule of $W_\ell$,
on which $u$ is injective. Equation~\eqref{g:norm} then gives
the unramified condition for $Z^\sharp_{\mathscr D}$ as well.
Uniqueness of the lifts preserves that equation.
\end{proof}

\subsection{The scalar at the zero cusps}

We compute $xZ_{\mathscr D}$ modulo $I$ by first determining a
scalar over the full Hecke algebra. This avoids any assumption
on the annihilator of $P$ and follows the method of Fukaya and
Kato in their regulator formula
\cite[3.3.9--3.3.12 and the proof of Theorem~8.1.2(1)]{FK}.

We use the model of Lemma~\ref{lem:local}. Its construction
depends only on local cohomology. The row is $(-w,X)$ and the
first coordinate $x$ sends the compatible classes
\[
 \mathbf c_s=\cor_{\QQ_p(\mu_{p^s})/(\QQ_s)_p}\kappa(1-\zeta_{p^s})
 \quad(s\ge1)
\]
to $1$ at $w=0$ in the limit. The model starts in degree one,
so the coordinate of a class in this degree is defined on its
unique representative. To apply it to the ordinary quotients on
the open and closed curves we let $w$ act by $u$. Inclusion of
one quotient in the other and projection to the zero cusps via
$\pi_0\partial$ are maps of coefficients for this same model.
On the latter quotient $w=0$. This is a change of coefficients
on the cochain model of Lemma~\ref{lem:local}. Projection
from the plus parts to the ordinary quotients in
Proposition~\ref{prop:addedgeom} respects the boundary maps.

Composing $\widetilde Z_{\mathscr D}$ with restriction at $p$, projection
to the ordinary quotient and the first coordinate gives a
$\widetilde A[[X]]$-linear endomorphism $x\widetilde Z_{\mathscr D}$ of
$\widetilde S[[X]]$. Hida duality
identifies $\widetilde S$ with $\Hom_{\La}(\widetilde A,\La)$.
Dualizing again over $\La$ identifies each Hecke-linear
endomorphism with multiplication by a unique scalar in
$\widetilde A$. This also holds with $X$ adjoined. Let
$\widetilde q_{\mathscr D}$ be the scalar of $x\widetilde Z_{\mathscr D}$, and let
$q_{\mathscr D}\in B$ and $q_{\rm Eis}\in\La[[X]]$ be its cuspidal and
Eisenstein images. Thus
\[
 xZ_{\mathscr D}=q_{\mathscr D}\id_{S_B},\qquad
 (\pi_0\partial)\,x\widetilde Z_{\mathscr D}
                =q_{\rm Eis}(\pi_0\partial).
\]
The two maps from $\widetilde A$ to $R$ in
Proposition~\ref{prop:addedgeom} coincide. Hence $q_{\mathscr D}$
and $q_{\rm Eis}$ have the same image in $D=R[[X]]$, regardless
of whether $P$ is faithful over $R$.

\begin{proposition}\label{g:zero}
One has $q_{\rm Eis}=-\mathscr D\,\tilde\sigma(\eta)$ in
$\La[[X]]$. In particular \eqref{eq:addedq} holds.
\end{proposition}
\begin{proof}
The boundary of $(0:1)$ generates the zero cusp quotient, so it
suffices to compute $q_{\rm Eis}$ on this class. At level $n$,
the zero cusp with Tate marking $q_{\rm an}^{b/n}$ has label
$[b]_n$, with $b$ taken modulo $n$ and up to sign.
The homology boundary of $(0:1)$ at the zero cusps is $[1]_n$,
so its geometric Kummer order there is $-[1]_n$ by
\eqref{g:order}. On this boundary $U_p=1$ and the Hecke action
is Eisenstein by Lemma~\ref{lem:addedboundary}. Thus the ordinary and
Eisenstein projections preserve the calculation.

\smallskip\noindent
\emph{The branches at a zero cusp.}
Throughout this calculation $s\ge1$ and $w$ denotes the integer $nm$.
We use $K=\QQ_p(\mu_m)$ and the local
parameters $z=q_{\rm an}^{1/n}$ and $z'=q_{\rm an}^{1/w}$, so
$(z')^m=z$. Over the marking $q_{\rm an}^{d_0/n}$,
with $(d_0,n)=1$, the lifts on the chosen Weil pairing component
are
\[
 Q'=\zeta_m^a(z')^b,\qquad P'=\zeta_m^i(z')^{ny},\qquad
 b\equiv d_0\bmod n,\qquad ib-nay\equiv\epsilon\bmod m .
\]
Indeed the first congruence comes from $mQ'=q_{\rm an}^{d_0/n}$.
The second is the determinant of the coordinates of $P'$ and
$nQ'$ in the basis $\zeta_m,q_{\rm an}^{1/m}$.
The sign $\epsilon=\pm1$ depends on the order in the Weil pairing.
Here $b$ runs modulo $w$, and $a,i,y$ run modulo $m$. This gives
$m^2$ choices of $Q'$ and $m$ choices of $P'$ for each $Q'$.

The automorphism $z'\mapsto\zeta_m z'$ sends
$(a,i)$ to $(a+b,i+ny)$. Since $b$ is prime to $m$, each orbit
has a unique representative with $a=0$. Then $i=\epsilon b^{-1}$
modulo $m$. Thus the $m^2$ branches are indexed by $(b,y)$,
each with field $K((z'))$ of degree $m$ over $K((z))$.
In particular the residue field of each branch is $K$.
The degree $m$ is a ramification index and contributes no
multiplicity in the next formula.

\smallskip\noindent
\emph{The ordered cup on a branch.}
The projection formula gives, for $A_0\in K^\times$,
\begin{equation}\label{g:trace}
 \cor_{K((z'))/K((z))}
 \big(\kappa(A_0)\cup\kappa(z')\big)
 =\kappa(A_0)\cup\kappa(z).
\end{equation}
Indeed $N(z')=z$ because $m$ is odd. With the
convention of \eqref{g:pd}, the coefficient of $\kappa(z)$ in
bidegree $(1,1)$ is $+\kappa(A_0)$ because the arithmetic
cochain comes first. The reversed cup has the opposite sign.
A cup of constants contributes nothing to this coefficient,
and $\kappa(z')$ has square zero since $2$ is a unit.
Finally, $1+z'K[[z']]$ is uniquely $p$-divisible. Thus if the
two units have leading terms $A_1(z')^{h_1}$ and
$A_2(z')^{h_2}$, the traced geometric coefficient is
\[
                       h_2\kappa(A_1)-h_1\kappa(A_2) .
\]

The auxiliary integers remain fixed. The identity matrix in
the definition of $C_{r,s}(0,1)$ gives parameters
$\zeta_m^{\epsilon b^{-1}}(q')^{y/m}$ and $(q')^{b/w}$,
where $0\le y<m$ and $0<b<w$.
Each parameter has the form $h=\alpha(q')^\lambda$ with
$\alpha\in\mu_m$ and $0\le\lambda<1$. The order of
$\,{}_e\Theta(h)$ in $z'$ is
\[
 \frac{w}{2}\left(e^2B_2(\lambda)-B_2(\{e\lambda\})\right).
\]
Indeed, for $j=\lfloor e\lambda\rfloor$ and
$h_0=\alpha^e(q')^{\{e\lambda\}}$, iteration of
$\gamma_{q'}(q'h_0)=-h_0^{-1}\gamma_{q'}(h_0)$ gives
\[
 \gamma_{q'}((q')^j h_0)=
 (-h_0)^{-j}(q')^{-j(j-1)/2}\gamma_{q'}(h_0).
\]
Substituting in the product yields the stated order. For
$\lambda>0$ in our two parameters, $e\lambda$ is not an integer
since $(e,w)=1$. Thus the leading coefficient is a root of unity.
For $\lambda=0$ the coefficient, up to a root of unity, is
$(1-\alpha)^{e^2}/(1-\alpha^e)$.

The norm to $(\QQ_s)_p$ sends each of these roots of unity
to a root of order prime to $p$, since $(\QQ_s)_p$ contains no
primitive $p$-th root of unity. Thus their Kummer classes vanish
after corestriction. Only $y=0$ contributes. On this branch
\[
 \cor\kappa(A_1)=(c^2-\sigma_c)\sigma_b^{-1}\mathbf c_s,
 \qquad
 h_2=\frac w2\big(d^2 B_2(b/w)-B_2(\{db/w\})\big).
\]
Here $\epsilon$ disappears because $-1$ has trivial image in
$\Gamma_s$.

\smallskip\noindent
\emph{The scalar and its integrality.}
The minus sign in \eqref{g:Z} cancels the order $-1$ of the
input. To recover the scalar acting on the boundary we sum over
$b\equiv d_0\bmod n$ at each cusp, then weight that sum by
$[d_0]_n$. The summand is unchanged by $b\mapsto-b$, so summing
over cusps gives half the sum over all units modulo $w$. The
coefficient of $\mathbf c_s$ is
\[
 (c^2-\sigma_c)\frac{w}{4}
 \sum_{b\in(\ZZ/w)^\times}
   \big(d^2 B_2(b/w)-B_2(\{db/w\})\big)[b]_n\sigma_b^{-1}.
\]
Reindexing the second Bernoulli term by $b'=db$ changes
$[b]_n\sigma_b^{-1}$ to $[d]_n^{-1}\sigma_d[b']_n\sigma_{b'}^{-1}$.
The displayed multiplier is therefore $\mathscr D Q_{n,m}$ with
\begin{equation}\label{g:bern}
 Q_{n,m}=\frac w4\sum_{b\in(\ZZ/w)^\times}
             B_2(b/w)[b]_n\sigma_b^{-1}.
\end{equation}
This coefficient is integral. By \eqref{eq:eta} at level
$w=Mp^{r+s}$ it is the image of $-\eta$ under
$[b]\mapsto[b]_n\sigma_b^{-1}$. The latter rule respects the
$\Delta'$-projection because $\sigma_\delta=1$ for $\delta\in\Delta'$.

Let $q_{r,s}$ be the image of $q_{\rm Eis}$ in
$\Lambda_r[\Gamma_s]$. On the zero cusp quotient
$1-U_p=0$, so Lemma~\ref{lem:local} identifies local Iwasawa
cohomology in degree one with the line generated by $\mathbf c$.
After taking weight coefficients $\Lambda_r$, the quotient
of this line by $\sigma_t^{p^{s-1}}-1$ injects into
$H^1((\QQ_s)_p,\Lambda_r(1))$. This follows by applying Shapiro
to the coefficient sequence for multiplication by
$\sigma_t^{p^{s-1}}-1$. The image of the generator is
$\mathbf c_s$. Therefore the branch calculation reads
\[
 (q_{r,s}-\mathscr D Q_{n,m})\mathbf c_s=0 .
\]
The injection gives $q_{r,s}=\mathscr D Q_{n,m}$. Passing to the
limit gives $q_{\rm Eis}=-\mathscr D\,\tilde\sigma(\eta)$ in
$\La[[X]]$. Its image in $D$ is $\overline q_{\mathscr D}$,
as claimed.
\end{proof}

\subsection{The relative extension at infinity}

For a single Siegel unit, the leading coefficient at infinity
already gives a cyclotomic unit. Sharifi \cite[pp.~15--16, 22]{Lens}
describes the construction with Wake and its weight two antecedents
in work of Anderson, Harder and Brinkmann. Here we need the
specialization of an ordered cup of two units. We first identify
the generator of the relative term that fixes its sign.

Assume $L=L_p$, allowing $L=\varnothing$. We put
$V_r=\Lambda_r^\iota(2)$ and
$Q_r=(\Lambda_r/\mathfrak J_L\Lambda_r)^\iota(1)$. A superscript
$\circ$ still denotes the quotient by the norms. Let $\mathcal D_r$
denote the cusp divisor of $\mathcal X_r$ and write a bar over a curve
for its base change to $\overline{\QQ}$. With the projections of
Section~\ref{sec:addedgeom} the relative cohomology sequence of
$(\mathcal X_r,\mathcal D_r)$, with the extra Tate twist, becomes
\begin{equation}\label{g:rel}
 0\longrightarrow K_r
 \longrightarrow H_c^1(\overline{\mathcal Y}_r,\cO(2))_{\rm loc}
 \longrightarrow H^1(\overline{\mathcal X}_r,\cO(2))_{\rm loc}
 \longrightarrow 0 .
\end{equation}
Before projection the kernel consists of functions on the cusps
modulo constants, with twist two. After localization $K_r$
is the sum of the twisted function spaces on
\[
                  D_x=n/d_{J_0},\qquad J_0\subseteq E.
\]
To see this, first project to $\theta$,
which kills constants. The cusp correspondence of
\cite[1.3.5, 5.1.5--5.1.6]{FK} acts on functions by
\[
 (U_\ell f)(x,b)=
 \begin{cases}
   \sum_{\ell x'=x} f(x',b), &\ell\mid D_x,\\
   \ell f(x,\ell^{-1}b), &\ell\nmid D_x .
 \end{cases}
\]
In the second line the inverse is taken modulo $D_x$.
Thus $U_{\ell_i}$ takes the indicated summand for $J_0$ into
those for $J_0$ and, if $i\in J_0$, $J_0-\{i\}$. Its diagonal
action is that of Lemma~\ref{lem:addedboundary}, since the
$x$-label now varies on $J_0$ and the $b$-label on its complement.
The good operator acts by
$f(q^{-1}x,b)+q f(x,q^{-1}b)$, giving the same good eigenvalue
as there. The primes dividing $M_0p$ preserve each summand and
act diagonally by $[\ell]_{J_0}$. Hence the entire sum survives
localization. It is saturated because it is a direct summand
by support after $\theta$-projection. Its rank is the rank
of $C_r$, which by twisted duality equals the rank of $K_r$.
This proves the assertion integrally.

The summand with $J_0=\varnothing$ comprises the functions
supported on the cusps at infinity, given by $x=0$. With the
fixed Tate generator we send $1$ to the characteristic function
of the cusp with marking $\zeta_n$, after projection. Its
diamond translates identify this summand with $V_r$. Indeed,
the Galois element taking $\zeta_n$ to $\zeta_n^b$ translates
the function by $[b]_n$ before twisting. Write
\[
          j_r:V_r\longrightarrow K_r,\qquad
          \pi_\infty:K_r\longrightarrow V_r
\]
for the inclusion and the projection by support, cf.\
\cite[1.6.7, 6.2.5, 9.2.6--9.2.8]{FK}. We only require
$\pi_\infty$ to be Galois equivariant. The off-diagonal terms
of $U_{\ell_i}$ can contribute to the infinity summand.

By Lemma~\ref{setup:primitive}, the projected Kummer class
of $g_{0,1/n}^{-1}$ gives an integral, Galois-equivariant period
$\Phi_r$ as in \eqref{eq:period}. We continue to denote its
extra twist on the middle term of \eqref{g:rel} by $\Phi_r$,
now with target $V_r$. We claim
\begin{equation}\label{g:period}
                 \Phi_r j_r=2\eta_r .
\end{equation}
The sign follows from the relative differential
$(b,a)\mapsto(-db-\res a,da)$ of \eqref{eq:fib}, with the cusp
cochain first.
Before projection let $\mathbf 1_\infty$ be the characteristic
function of the chosen cusp. If $f$ is a cutoff equal to one
there and zero near the other cusps, then
\[
   (\mathbf 1_\infty,0)+d_{\rm rel}(0,f)=(0,df).
\]
By \eqref{g:pd} this represents the negative of a positively
oriented small loop. Indeed, for a closed test form $h$, Stokes'
formula on the complement of a smaller disc gives
$\int df\wedge h=-\int_{\partial{\rm disc}}h$, where the
circle on the right is oriented counterclockwise. The cusp has width one, so the
integral of $E_n(z)\,dz$ around the positive loop is its constant
term $\eta_r$ after projection. The multiplier $-2$ in
\eqref{eq:period} gives \eqref{g:period}.

For any other summand choose $i\in J_0$. The
inertia at $\ell_i$ fixes its functions, since the root label
has order prime to $\ell_i$. On $V_r^\circ$ the difference
$h_i-1$ is injective. In fact
\[
    (h_i-1)\sum_{k=0}^{p^{a_i}-1} k h_i^k=p^{a_i}-n_i,
\]
and $\La_r^\circ$ is $\cO$-free by division by the monic
polynomials $n_i$. Thus $\operatorname{pr}^\circ\Phi_r$ kills
every such summand by Galois equivariance. Combining this with
\eqref{g:period}, we obtain
\[
  \operatorname{pr}^\circ\Phi_r|_{K_r}
      =\eta_r^\circ\,(2\operatorname{pr}^\circ\pi_\infty).
\]
Multiplication by $\eta_r^\circ$ is injective integrally,
since in characteristic zero the quotient retains only a
subset of the characters and $\eta_r$ is nonzero at each.
It follows also that $\eta^\circ$ is regular by passage to
the limit.

The next comparison is the specialization at infinity in the
Fukaya--Kato argument \cite[5.3.10--5.3.11, 9.2.1--9.2.5]{FK}.
See also \cite[Theorem~5.20]{Sh21}. We give the calculation with
our ordered cup and with $\eta^\circ$ as the defining relation, following
the correction in \cite[Theorem~8 and Remark~9]{Lens}.

\begin{proposition}\label{g:infinity}
The projected class $\bar Z_{\mathscr D}^{\sharp,\circ}$ is
well defined on $P_L^\circ$ and satisfies \eqref{eq:addedbeta}.
\end{proposition}
\begin{proof}
The projection factors through $P_L^\circ$ by Hecke
linearity, since the norms and $I$ kill $Q^\circ$. Write $\delta_r$
for the connecting map from arithmetic degree one to degree two
of \eqref{g:rel} on the base with $Mp$ inverted.

\smallskip\noindent
\emph{The edge and the connecting map.}
Let $C$ be a degree two class on the localized component of the
closed curve. Work first in the $\theta$-part of the cochain
model following \eqref{g:pd}, with finite coefficients. The
bidegree $(0,2)$ component can be removed by a coboundary since
geometric cohomology in degree two vanishes on this part.
We may thus represent $C$ by $a+b$ of bidegrees $(1,1)$ and $(2,0)$,
respectively, with
\[
 d_{\rm geom}a=0,\qquad d_Ga=-d_{\rm geom}b,\qquad d_Gb=0 .
\]
The edge class is represented by the image of $a$ in geometric
cohomology. Since the cusp complex is concentrated in degree
zero, $(0,a)$ is a lift of this representative to the relative
complex. With $d_{\rm rel}$ its geometric differential,
the arithmetic coboundary is
\[
 d_G(0,a)=(0,-d_{\rm geom}b)
     =(-\res b,0)-d_{\rm rel}(0,b).
\]
In this model $\res b$ represents restriction of $C$ to the
cusps. Taking geometric cohomology removes the last term, so
the connecting class is represented by $-\res b$. This identity
is functorial for the Hecke correspondences, hence passes to
the localization, and then to integral coefficients by passage
to the inverse limit.

Identify the functions on the full orbit of infinity with
$\cO[G_r^+]$ by sending the characteristic function of the
chosen marking to the group identity, before the Tate twist.
Its $\theta$-part is $\Lambda_r$. Inverse Shapiro on this orbit
means restriction to $F_r^+$ and evaluation at the chosen marking.
As in \eqref{xa:sh}, the coefficient of the identity is taken in
the full group algebra, with the projected summand viewed inside
it. In these Shapiro coordinates the identity becomes
\begin{equation}\label{g:sign}
 \pi_{\infty *}\delta_r(\operatorname{HS}_{\rm ar} C)
        =-\,C|_{\infty}.
\end{equation}
This spells out the sign in the comparison of
\cite[Lemmas 9.2.5 and 9.2.7]{FK} for our choice of differential.

\smallskip\noindent
\emph{The factor in the Bockstein.}
By \eqref{eq:addedideal},
$Q_r^\circ(1)=V_r^\circ/\eta_r^\circ V_r^\circ$.
The period induces a morphism of short exact sequences
\[
\begin{array}{ccccccccc}
 0&\to& K_r&\longrightarrow&
 H_c^1(\overline{\mathcal Y}_r,\cO(2))_{\rm loc}
 &\to&H^1(\overline{\mathcal X}_r,\cO(2))_{\rm loc}&\to&0\\
 &&\downarrow &&\downarrow &&\downarrow\\
 0&\to& V_r^\circ &\xrightarrow{\eta_r^\circ}& V_r^\circ
 &\to&Q_r^\circ(1)&\to&0 .
\end{array}
\]
The three vertical maps are $2\operatorname{pr}^\circ\pi_\infty$,
$\operatorname{pr}^\circ\Phi_r$ and $\operatorname{pr}^\circ\phi_r$,
respectively. If $\beta_{\eta_r^\circ}$ denotes the connecting map
for the lower row, naturality gives
\[
 \beta_{\eta_r^\circ}(\operatorname{pr}^\circ\phi_r)_*
       =2(\operatorname{pr}^\circ\pi_\infty)_*\delta_r.
\]
We use the lower row with integral coefficients. Multiplication
by $\eta_r^\circ$ need not be injective modulo a power of $p$.

\smallskip\noindent
\emph{Specializing the cup.}
By Lemma~\ref{g:strict}, the projected class in \eqref{g:sharp}
lifts to closed cohomology. The edge isomorphism identifies this
lift with a degree two class on the closed curve. Its restriction
at infinity can therefore be computed on the open curve by
tangential specialization \cite[5.1.2--5.1.3]{FK}. By
\cite[Theorem 5.1.9]{FK}, specialization of the smoothed cup
is unchanged by the ordinary projector and annihilates Eisenstein
ideal multiples of the cup. After $\theta$-projection the full
Hecke algebra modulo the Eisenstein relations is local, since
it is a quotient of $\Lambda_r$. The idempotent complementary
to the Eisenstein summand therefore belongs to the Eisenstein
ideal. Projecting to the Eisenstein summand preserves the value.
Diamond translation induces the corresponding character
projection on the full cyclotomic field by
\cite[Proposition~5.1.4]{FK}.

For $j\not\equiv0\bmod n$, write $L_j=\kappa(1-\zeta_n^j)$
and $R_j=\kappa(\zeta_n^j)$. Complex conjugation takes $L_j$ to
$L_j-R_j$, since the Kummer class of $-1$ vanishes. Removing the
parameter power from $\,{}_cg_{0,j/n}$ gives leading coefficient
with Kummer class
\[
 c^2L_j-L_{cj}+\frac{c-c^2}2R_j=c^2L_j^+-L_{cj}^+ .
\]
Indeed $L_j^+=L_j-R_j/2$ and $R_{cj}=cR_j$.
The minus parts $R_j/2$ are multiples of $R_1$ and their pairwise
cups vanish by graded commutativity. The mixed cups have minus
sign under complex conjugation. Thus
$L_i^+\cup L_j^+=(L_i\cup L_j)^+$.
Expanding the two smoothed entries in order, we obtain
\[
 \big(c^2L_{a_r}^+-L_{ca_r}^+\big)
       \cup\big(d^2L_b^+-L_{db}^+\big).
\]
Since $ca_r=da_r=a_r$ modulo $n$, this equals the value of
\eqref{eq:varpi} on $\mathscr D_0[a_r:b]_r^+$. In this identity
$[d]^{-1}$ acts on $F_r$-cohomology by the automorphism
$\zeta_n\mapsto\zeta_n^d$.

Let $y$ be the class over $F_r^+$ obtained in these coordinates from
the closed lift of the projected cup $C_{r,0}(a_r,b)$, before
the minus sign in \eqref{g:sharp}. Its restriction to $F_r$ is the value just computed.
The two minus signs in \eqref{g:sharp} and \eqref{g:sign} cancel.
The Bockstein therefore gives the image of $2y$ after projection
to the norm quotient. The factor $2$ comes from the left vertical
arrow in the diagram. For $F_r/F_r^+$ we have
$2y=\cor\res(y)$. This is exactly the corestriction in
\eqref{xa:sh}.

Finally, the sequences for $\eta^\circ$ and $\eta_r^\circ$
give compatible connecting maps. The local
complexes at $M_0$ vanish for these coefficients. Passing to
the limit therefore gives
\[
 \beta_{\eta^\circ}\bar Z_{\mathscr D}^{\sharp,\circ}
       \operatorname{pr}^\circ
   =\mathscr D_0\operatorname{pr}^\circ J\varpi_L
   =\mathscr D_0 J\varpi_L^\circ\operatorname{pr}^\circ
      \qquad\text{on }P_L .
\]
Surjectivity of $P_L\to P_L^\circ$ proves \eqref{eq:addedbeta}.
\end{proof}

\subsection{Injectivity of the smoothing factor}
For $L=L_p$ the following lemma allows cancellation at the
end of the diagonal calculation. It applies also for $L=\varnothing$.
\begin{lemma}\label{xa:smooth}
For the smoothing integers in \eqref{g:smooth}, the image of
$\mathscr D_0$ acts injectively on $Z_L^\circ$.
\end{lemma}
\begin{proof}
Put $T_*=t^2-1$. Since $d=c$ is trivial modulo $Mp$ and
$\chi(d)$ is a unit, the series
$d^2-[d]^{-1}=t^{2\chi(d)}-(1+T)^{\chi(d)}$
is $T-T_*$ times a unit. Also $c^2-1$ is $p$ times a unit.
The module $Z_L^\circ$ is finite free over $\cO$ by
Lemma~\ref{lem:addednorm}. To prove injectivity it suffices
to show that its quotient by $T-T_*$ is finite.
By \eqref{xa:cc} this quotient is
$H^2(G,V^\circ/(T-T_*))$. The action can
be read off before inverting $p$. On setting $T=T_*$ the
pro-$p$ factor in $[a(g)]$ cancels the pro-$p$ factor of
$\kappa_p(g)^2$. The action therefore factors through
$\Gal(\QQ(\mu_{Mp})/\QQ)$. Over $F_1=\QQ(\mu_{Mp})$ the
coefficient is trivial. Brumer's theorem on Leopoldt's
conjecture for abelian fields \cite{Brumer} gives
$H^2_\Sigma(F_1,\Qp)=0$. Indeed the ranks in global class field
theory give $\dim H^1_\Sigma(F_1,\Qp)=1+r_2(F_1)$, where $r_2$
counts pairs of complex places. Adding primes away from $p$
does not change this rank since their local unit groups have
finite pro-$p$ quotient. The global Euler characteristic formula
then gives the vanishing. Restriction to $F_1$ is injective after
inverting $p$ by transfer. This proves the required finiteness.

\end{proof}

\section{Galois complexes and local coordinates}\label{sec:complex}

Through Section~\ref{sec:xd} let $L=L_p$, so $p\mid\ell_i-1$
for every $i\in L$. We include the empty set. Our aim is to
identify the inverse on the quotient by the norms. Each additional
prime contributes a pair of coordinates to the open complex.
We keep these coordinates until we have computed their effect
on the determinant and on the lift of a closed class.

The same first local coordinate at $p$ must work on the original
lattice, its quotient by the norms, and the image lattice at each
classical point. Neither the ordinary quotient over the Hecke algebra
nor the change to an image lattice need be flat. We first construct
cochains over the algebra generated by the Galois action and then
change coefficients on that complex.

Wake \cite[Theorem~1.2 and Corollary~1.4]{WakeH} gave examples
in which the full Hecke algebra fails to be Gorenstein.
In his setting, the full algebra is weakly Gorenstein if and
only if $\coker\Upsilon$ and $X_\vartheta/\xi_\chi X_\vartheta$
are both finite \cite[Theorem~1.3]{WakeE}. Here we use the
notation of Section~\ref{sec:intro}. Our construction concerns
the cuspidal algebra $A$ and allows $S$ to be nonfree over $A$.

\subsection{The algebra acting on the lattice}
Superscripts $\circ$ denote reduction by $(n_i:i\in L)$.
Thus $R^\circ=\La^\circ/(\eta^\circ)$ by \eqref{eq:addedideal}.
We assume $r_L>0$. Otherwise $Z_L=0$ and the assertion of Proposition~\ref{prop:addedinverse} is automatic.
Put
\[
 \mathcal B=A^\circ[[X]],\qquad
 \mathcal S=S^\circ[[X]],\qquad
 D^\circ=R^\circ[[X]] .
\]
We write $I^\circ$ for the image of $I$, and $\m^\circ$ for the
maximal ideal of $A^\circ$. Bars mean reduction by $I^\circ$.
We abbreviate $P_L,\Upsilon_L,\varpi_L$ to $P,\Upsilon,\varpi$.
By Proposition~\ref{prop:addedgeom},
\[
 e_1\TT^\circ\simeq S^\circ\simeq\Hom_{\La^\circ}(A^\circ,\La^\circ),
 \qquad e_2\TT^\circ\simeq A^\circ .
\]
The map from $S^\circ$ to $e_1\TT^\circ$ is induced by projection.
We use this isomorphism to identify the two modules. Duality
commutes with reduction by the norms since $A$ is finite free
over $\La$. Thus $S^\circ$ is faithful. For the second summand we lift
the period generator of $Q^\circ$ to $e_2\TT^\circ$. This is
an $A^\circ$-basis by Nakayama's lemma.

The quotient $\La^\circ$ is finite free over $\cO[[T]]$ by
division by the monic polynomials $n_i$ in $h_i$. After inverting
$p$ the quotient is the summand cut out by
\[
                 e_L=\prod_{i\in L}(1-n_i/p^{a_i}).
\]
In particular $u=1-U_p$ is regular on both $A^\circ$ and
$S^\circ$ by \cite[Proposition~3.3.2]{FK} on the original
lattices, followed by this projection and $p$-torsion-freeness.

For $L=\varnothing$ we have $e_L=1$. At this level the
quotient by the norms changes no module, $Y_L=Z_L$, and
$C_{\mathrm{op}}=C_{\ur}$. We use the conventions that an
empty product is one and the determinant of a matrix of size
zero is one.

\subsection{A dense set of weight two points}

For each $r\ge 2$, let $n=Mp^r$ and let $\psi$ run over the
characters of $\Gamma$ of exact conductor $p^r$. We use all points
$\nu_f:A^\circ\to\overline{\QQ}_p$ above the weight
\[
                  T=[t]^{-1}-1\longmapsto\psi(t)^{-1}-1 .
\]

Here and below a point is an $\cO$-algebra map. We first take
the whole fiber over $\Lambda_{\rm wt}$, then split it in
characteristic zero. In particular we retain every character
of $H$ occurring in the summand cut out by $e_L$.
We index the points by normalized eigenforms
$f=\sum_{m\ge1}a_m(f)q_{\rm an}^m$ of nebentype $\varepsilon_f$,
with the convention
\[
  \nu_f(T^*(\ell))=a_\ell(f)\quad(\ell\text{ prime}),\qquad
  \nu_f([d])=\varepsilon_f(d)\quad((d,n)=1).
\]
This includes the eigenvalues of $U_\ell$ at every $\ell\mid n$.
The use of dual operators accounts for the conjugation in the
cohomological quotient below.

\begin{lemma}\label{k:density}
For all sufficiently large $r$, every such $f$ is a newform of
weight two and level $n$ with nebentype of conductor $n$. Moreover
$\nu_f(u)\ne0$. For any $r_0$, the intersection of the kernels of
the points with $r\ge r_0$ in $A^\circ$ is zero.
\end{lemma}

\begin{proof}
By Proposition~\ref{prop:addedgeom}, reducing $A$ and $\TT$
modulo $(1+T)^{p^{r-1}}-1$ gives the ordinary localized Hecke
algebra and lattice of level $n$ by the natural projections.
After extending scalars to $\overline{\QQ}_p$ we take the
$\psi$-part, apply $e_L$ and decompose under $H$. Each resulting nebentype
is of the form $\theta\alpha\psi$ for a character $\alpha$ of $H$.

At every prime of $M_0$ the reduction of this character
forces the full conductor exponent. For every $i\in L$ the
character $\alpha|_{D_i}$ is nontrivial by the choice of $e_L$.
Thus the tame conductor is exactly $M$. Its conductor at $p$ is
$p^r$ because $r\ge2$ and the restriction of $\theta$ at $p$
is at most tamely ramified. Inversion preserves both conductors.

Since the nebentype already has conductor $n$, no form of lower
level can contribute. By the newform theorem with character
\cite{Li}, this space of cusp forms is a direct sum of simultaneous
eigenlines, each eigensystem occurring once. By Eichler--Shimura
and adjunction the dual operators act semisimply on the closed
cohomology, with multiplicity two for each eigensystem. This
remains true on the ordinary localized summand. Thus the fiber
of $A^\circ$ embeds in the product of the copies of
$\overline{\QQ}_p$ given by the points above this weight.

We have seen that $u=1-T^*(p)$ acts injectively on $A^\circ$.
The determinant of multiplication by $u$ on the finite free
$\Lambda_{\rm wt}$-module $A^\circ$ is therefore nonzero. By Weierstrass preparation
it has only finitely many zeros in the open unit disc. Discarding
finitely many conductors makes $\nu_f(u)$ nonzero at every remaining
point.

Now let $h\in A^\circ$ vanish at every point above the remaining weights.
The product embedding shows that $h$ specializes to zero at each
of these weights. In a $\Lambda_{\rm wt}$-basis of $A^\circ$, every coefficient of $h$
thus vanishes at infinitely many distinct points of the open disc.
A second application of Weierstrass preparation gives $h=0$.
\end{proof}

\subsection{The classical quotients and the Hecke convention}

Fix a point $\nu_f$ as in
Lemma~\ref{k:density}. Since $\nu_f$ records eigenvalues of
the dual Hecke operators, we use Kato's quotient for $g=f^*$,
where the star conjugates all Fourier coefficients.
Let $E_g$ be the number field generated by the coefficients of $g$.
It is stable under complex conjugation \cite[Section 6.3]{Kato}.
Its completion at the place determined by $\nu_f$ is denoted by
$K_f$. The valuation ring and residue field are $\cO_f$ and $k_f$.
The field $K_f$ contains the values of $\varepsilon_f$ and hence
those of $\theta$ on $\Delta'$, so $\cO_f$ contains $\cO$.
Since $\nu_f(T)$ is in the maximal ideal of $\cO_f$, the map on
$\Lambda_{\rm wt}$ is local. Finiteness of $A^\circ$ over this
ring gives $\nu_f(A^\circ)\subset\cO_f$ by integrality. The
contraction of the maximal ideal of $\cO_f$ contains $(p,T)$,
so it equals $\m^\circ$ since $A^\circ/(p,T)$ is local Artinian.
We extend $\nu_f$ coefficientwise to $\mathcal B$ and write
\[
        L_f=\cO_f[[\Gamma]]=\cO_f[[X]],\qquad D_f=L_f[1/p].
\]
The ring $D_f$ consists of power series over $K_f$ whose coefficients
have a common denominator. It is a principal ideal domain by
\cite[(12.1.3)]{Kato}. The bound on denominators is essential for
the descent in Section~\ref{sec:alg}.

\smallskip
\noindent\emph{Hecke operators.}
We denote Kato's quotient map in each realization by
$\operatorname{pr}_g$ \cite[Sections 6.3, 8.3 and 9.4]{Kato}.
In Betti cohomology Kato takes the quotient of
$H^1_B(Y_1(n)(\mathbb C),E_g)$ by the images of $T(m)-a_m(g)$
for $m\ge1$. Equivalently, we impose
$T(\ell)=a_\ell(g)$ for primes $\ell$ and
$\langle d\rangle_{\rm FK}=\varepsilon_g(d)$ for $(d,n)=1$,
as the Euler factors below show.
The quotient $V_{E_g}(g)$ has dimension two over $E_g$.
The corresponding quotient $S(g)$ of weight two modular forms
has dimension one. Write $V_g$ for the $p$-adic realization over $K_f$.

Kato's $T'(\ell)$ and our $T^*(\ell)$ are both transposes of $T(\ell)$
under Poincar\'e duality \cite[Section 4.9]{Kato},
\cite[1.2.3, 1.2.5]{FK}. By \cite[Section 6.3]{Kato}, on this
quotient we have
\begin{equation}\label{k:hecke}
 T^*(\ell)=\overline{a_\ell(g)}=a_\ell(f),\qquad
 [d]=\varepsilon_g(d)^{-1}=\varepsilon_f(d).
\end{equation}
The first equality holds also for $\ell\mid n$. Thus
$\operatorname{pr}_g$ selects the point $\nu_f$.

For clarity, our prime power convention is
\[
 \sum_{j\ge0} T^*(\ell^j)y^j=
 \begin{cases}
  (1-T^*(\ell)y+\ell[\ell]y^2)^{-1},&\ell\nmid n,\\
  (1-U_\ell y)^{-1},&\ell\mid n .
 \end{cases}
\]
The analogous series for $T$ uses $T(\ell)$ and
$\langle\ell\rangle_{\rm FK}$ at good primes and $T(\ell)$
at bad primes. Both families are multiplicative at coprime
indices. In particular at a good prime the coefficient of
$y^2$ on the $g$-quotient for $T$ is
\[
             a_{\ell^2}(g)=a_\ell(g)^2-\ell\varepsilon_g(\ell).
\]
This follows directly from the $q$-expansion formula
\cite[(4.9.1)--(4.9.2)]{Kato}. Conversely, the relations at
$\ell$ and $\ell^2$ recover the diamond at $\ell$, and these
diamonds generate the diamond group. We use the minus sign
in the recursion obtained from the Euler products of
\cite[Section 6.2]{Kato} and \cite[2.4.5]{FK} throughout,
including in the prime power formulas of
\cite[Sections 2.9 and 4.9]{Kato} and \cite[1.2.4]{FK}.
In particular $T^*(m)$ acts by $a_m(f)$ and $T(m)$ by $a_m(g)$.

\smallskip
\noindent\emph{The image lattice.}
In characteristic zero, restriction from the closed curve to the
open curve followed by $\operatorname{pr}_g$ is surjective. Indeed the two cuspidal
lines of Hodge types $(1,0)$ and $(0,1)$ already occur on the
closed curve. The open boundary contributes only Eisenstein systems.
By \eqref{k:hecke} the ordinary projector acts as the identity on
the quotient. Specialization, restriction and $\operatorname{pr}_g(1)$
therefore give a surjection onto the image lattice
\begin{equation}\label{k:lattice}
       \TT^\circ\otimes_{A^\circ,\nu_f}\cO_f
           \longrightarrow T_0(1)\subset V_g(1).
\end{equation}
By definition $T_0(1)$ is the image of this composite.
After tensoring with $K_f$ the map is an isomorphism by control
and multiplicity two in cohomology. The target in \eqref{k:lattice}
is torsion free, so the kernel is exactly the $\cO_f$-torsion
of the source. In particular no identification of the integral
images of the open and closed curves is needed.

The isomorphism $S^\circ=(\TT^\circ)^+\to e_1\TT^\circ$ above descends to
\[
   (S^\circ\otimes_{A^\circ,\nu_f}\cO_f)/{\rm tors}
         \ \simeq\ T_0(1)^+\ \xrightarrow{\ \sim\ }\ e_1T_0(1).
\]
Indeed the isomorphism is projection by $e_1$ on the plus
summand. Each summand is the image of an $A^\circ$-linear idempotent,
so it commutes with base change and passage to the torsion-free
quotient. Since $e_2\TT^\circ$ is free of rank one over $A^\circ$, its
specialization maps isomorphically to $e_2T_0(1)$. The map
$\nu_f$ kills the norms, so the tensor product in \eqref{k:lattice} is canonically the tensor product
$\TT\otimes_{A,\nu_f}\cO_f$ at the original tame level.

\subsection{The algebra generated by the Galois action}

Write $\rho$ for the action on $\TT^\circ$, and put
\[
  \mathscr E_0=A^\circ[\rho(G)]\subseteq\End_{A^\circ}(\TT^\circ),
  \qquad\mathscr E=\mathscr E_0[[X]] .
\]
This definition takes the image on the lattice in question.
We need no base change assertion for endomorphism algebras.
The image is finite over $A^\circ$, hence closed. Its action
descends through \eqref{k:lattice}, since specialization torsion
is stable. We use projective right $\mathscr E$-modules for cochains
and finitely generated left $\mathscr E$-modules $N$ for coefficients.
For $N^\dagger$ the Galois action is
\[
               gn=\kappa_p(g)\sigma_{a(g)}^{-1}\rho(g)n .
\]
At $X=0$ this leaves one extra Tate twist.

Recall the projectors of Section~\ref{sec:addedgeom}.
If $\alpha_1,\alpha_2$ denote the two eigenvalues of $\rho(g_0)$
lifting $1,\delta(g_0)$, with $\delta=\bar\theta\omega$, then
\[
    e_1=(\rho(g_0)-\alpha_2)/(\alpha_1-\alpha_2),\qquad e_2=1-e_1 .
\]
Although the complement to the ordinary submodule need not be
$G_{\Qp}$-stable, projection to the ordinary quotient is
$G_{\Qp}$-equivariant. In $\mathscr E_0$ this gives
\begin{equation}\label{eq:corner}
 e_1\rho(g)=U_p^{\nu(g)}e_1\qquad(g\in G_{\Qp}),
\end{equation}
where $\nu$ is the unramified $\Zp$-valued character sending
arithmetic Frobenius to one. The power of $U_p$ is defined
by continuity since $U_p\equiv1\bmod\m^\circ$.

Both diagonal corners of $\mathscr E$ are $\mathcal B$.
For $e_1$ we use $\End_{A^\circ}(S^\circ)=A^\circ$ by biduality
over $\La^\circ$. For $e_2$ we use freeness of rank one.
Both corners contain the scalar operators. An equality across
diagonal corners below means equality of these scalars.

For $b,b'\in e_1\mathscr E e_2$ and $c,c'\in e_2\mathscr E e_1$
we have scalar identities
\begin{equation}\label{xc:pair}
       bc=cb,\qquad (bc)(b'c')=(bc')(b'c).
\end{equation}
These identities hold on the two classical lines, hence hold
coefficient by coefficient by separation. Moreover $cb$ acts
trivially on $Q^\circ$, so $bc\in I^\circ\mathcal B$.
Reduction of the first diagonal entry modulo $(I^\circ,X)$
is therefore an algebra map. On $\rho(g)$ its value is one,
by the Eisenstein trace formula at good primes, the known
second character on $Q^\circ$, and Chebotarev density.
The trace is the sum of the diagonal scalars by the same
classical test.

The Jacobson radical $\mathfrak r$ has diagonal entries in
$(\m^\circ,X)$ and arbitrary off-diagonal entries. Indeed the
square of this ideal lies in $(\m^\circ,X)\mathscr E$ and the
quotient is $k\times k$.

Completeness gives $(\m^\circ,X)\mathscr E\subseteq\rad(\mathscr E)$
by geometric series. These assertions identify the radical.
The two primitive idempotents lift to $e_1,e_2$, so the algebra
is semiperfect and the indecomposable right projectives are
$e_1\mathscr E,e_2\mathscr E$. The corresponding simple left
modules $k_1,k_2$ have characters $1,\delta$ before the twist.

\subsection{Inertia at the primes of the residual conductor}
The stalks retained in $C_{\mathrm{op}}$ must commute even with nonflat
changes of lattice. For $\ell\mid M_0$ let
$K_\ell=\ker(I_\ell\to\Zp(1))$. This group has pro-order prime
to $p$. Its image in $\mathscr E_0^\times$ is finite because the kernel
of reduction modulo the maximal ideal of $A^\circ$ is pro-$p$.
Let $e^{\rm ur}_\ell$ be the average of that finite image. It commutes
with the decomposition group, since $K_\ell$ is normal there.

\begin{lemma}\label{lem:inertia}
For every finite type left $\mathscr E$-module $N$ one has
\[
 N^{I_\ell}=e^{\rm ur}_\ell N,\qquad
 \Fr_\ell e^{\rm ur}_\ell=U_\ell e^{\rm ur}_\ell
\]
before applying $\dagger$. For $N^\dagger$ the finite field
complex on this summand has differential
$\ell U_\ell\sigma_\ell^{-1}-1$.
\end{lemma}
\begin{proof}
We use only weight two control and classical multiplicity one
from Lemma~\ref{k:density}, whose proof is independent of this
complex. Let $f$ be a high conductor point there. By the quotient
calculation \eqref{k:hecke}, the representation on the rational
fiber is Kato's $V_g(1)$ with $g=f^*$, hence $V_f^\vee$ by
\cite[(14.10.1)]{Kato}. Here the dual is linear and carries the
contragredient action. In \cite[(14.10.3)]{Kato} the polynomial
of inverse arithmetic Frobenius on $V_f^{I_\ell}$ is
$1-a_\ell(f)z$. The coefficient is nonzero since $U_\ell$
is congruent to one. Thus this space is a line.
The determinant on $K_\ell$ is nontrivial by
\cite[(14.10.2)]{Kato} and the conductor assumption at $\ell\mid M_0$.
Consequently $V_f^{K_\ell}=V_f^{I_\ell}$. Dualizing this
direct summand gives the asserted action on $e^{\rm ur}_\ell V_g(1)$.

For $\tau\in I_\ell$ the operators $(\tau-1)e^{\rm ur}_\ell$ and
$(\Fr_\ell-U_\ell)e^{\rm ur}_\ell$ therefore vanish on these fibers.
They vanish on $\TT^\circ$ itself. Indeed the weight two
specializations on $e_L$ in characteristic zero are direct sums of the
stated fibers. The entries over $\Lambda_{\rm wt}$ vanish at
infinitely many weights, so Weierstrass preparation applies.
The identities hold in $\mathscr E_0$ and hence on every $N$. Averaging
now proves the invariants assertion. The Tate twist supplies
$\ell$ and the cyclotomic action supplies $\sigma_\ell^{-1}$.
\end{proof}

\subsection{Coefficient changes}
We make the coefficient change on the complex itself, before
passing to cohomology. This lets us use the same cochain map at
all classical points.
\begin{lemma}\label{lem:base}
There is a bounded complex of finite projective right $\mathscr E$-modules
$C_{\mathscr E}$ with functorial quasi-isomorphisms
\[
                 C_{\mathscr E}\otimes_{\mathscr E} N\simeq C_{\mathrm{op}}(N^\dagger)
\]
for every finitely generated left $\mathscr E$-module $N$. It can be chosen
minimal, meaning that its differentials vanish modulo the radical.
The same assertion holds for the local cochains used below. A map
of these cochain constructions induced by restriction and
a coefficient projection may be computed on the regular module
and then tensored with $N$.
\end{lemma}
\begin{proof}
\emph{Exact functors on coefficients.}
We begin with $\mathscr E^\dagger$ for the left regular action of $\mathscr E$.
Its right $\mathscr E$-action commutes with $G$. For $G$ and each $G_{\QQ_v}$
at a finite place, we truncate the cochain complex in degree
two, retaining $Z^2$ in that degree. Cohomological dimension
ensures that this is a quasi-isomorphic subcomplex.

At the finite fields for $\ell\mid M_0$ in \eqref{eq:ur} we truncate at $Z^1$.
Inflation takes $Z^1$ into the local one-cocycles, so these
truncations respect both arrows. Lemma~\ref{lem:inertia} gives
exactness of the stalk functor, and degree two vanishes over a
finite field. This gives exactness for the truncated stalk terms.

Each term is exact as a functor of $N$. Indeed, a surjection of
finitely generated compact $\mathscr E$-modules has a continuous section
as a map of sets. To see this, fix a decreasing basis of open
submodules in the source. Their images are open by the quotient
topology. Representatives of the image cosets lift successively,
with corrections in the preceding open submodule. The limit gives
the section. Composition with it lifts continuous cochains.
For $Z^2$, the obstruction to lifting a two-cocycle lies in the
degree three cohomology of the kernel. This group vanishes by the
finite coefficient argument of Section~\ref{sec:coh}.

\smallskip
\noindent\emph{Tensor products.}
For each of these additive functors $D'$ the regular representation
gives a natural map
\[
 D'(\mathscr E)\otimes_{\mathscr E} N\longrightarrow D'(N),\qquad
 z\otimes n\longmapsto D'(e\mapsto en)(z).
\]
The right action on $D'(\mathscr E)$ is induced by right multiplication on
$\mathscr E$. The map is an isomorphism on finite free modules, hence
on all finitely generated modules by a finite presentation.
As $\mathscr E$ is left noetherian, exactness for finitely generated
modules implies by the ideal criterion that $D'(\mathscr E)$ is flat on
the right. Taking the fiber of the restriction map now gives a
bounded complex of flat right modules representing the asserted
functor. This proves the needed case of derived
coefficient change directly, cf.\ \cite[Proposition 3.1.3]{LS}.

\smallskip
\noindent\emph{Finiteness.}
We first prove finite generation over $\cO$ when the coefficient
module is finitely generated over $\cO$. The torsion
submodule has finite cohomology. For the free quotient the exact
sequence for multiplication by $p$ embeds cohomology modulo $p$
in a finite group. Cohomology is compact by its description as
an inverse limit, so compact Nakayama gives finite generation.

This argument applies to $\mathscr E_0/T\mathscr E_0$. Multiplication by $T$ is
injective on $\mathscr E_0\subset\End_{\La^\circ}(\TT^\circ)$, and multiplication by
$X$ is injective on $\mathscr E$. With the action $\dagger$ understood,
the corresponding exact sequences give injections
\[
 H_{\mathrm{op}}^i(\mathscr E_0)/T\hookrightarrow H_{\mathrm{op}}^i(\mathscr E_0/T\mathscr E_0),\qquad
 H_{\mathrm{op}}^i(\mathscr E)/X\hookrightarrow H_{\mathrm{op}}^i(\mathscr E_0).
\]
Compact Nakayama applied first to $T$ and then to $X$ proves
finite generation of $H_{\mathrm{op}}^i(\mathscr E)$ over $\cO[[T,X]]$, hence also
over $\mathscr E$. The same proof works for local cochains.

\smallskip
\noindent\emph{The projective model.}
Lemma~\ref{lem:minimal} applies over $\mathscr E$, with
the two simple modules $k_1$ and $k_2$ described above.
Indeed $\mathscr E$ is finite over the central noetherian
ring $\cO[[T,X]]$, so it is noetherian on both sides.
The comparison of maps following that lemma applies to the
restriction and projection maps on the regular module. All
these maps on the flat models commute with tensor product by
the functorial construction above.
\end{proof}

Let $j=|L|$, including $j=0$. Our minimal model is concentrated
in degrees one and two and has the form
\begin{equation}\label{xc:model}
 (e_1\mathscr E)^{1+j}\oplus(e_2\mathscr E)^d
          \longrightarrow
 (e_1\mathscr E)^j\oplus(e_2\mathscr E)^d .
\end{equation}
Indeed the first simple after twisting is $k(1)$. Kummer theory
gives the classes of $p$ and the $\ell_i$ in degree one.
The Brauer invariants at the $\ell_i$ give degree two, with
the invariant at $p$ determined by reciprocity. The second
simple after twisting has character $\bar\theta\omega^2$.
The complex of Proposition~\ref{prop:addedopen} reduced to $k$
gives equal dimensions $d$ in degrees one and two.
The model computes cochains by tensor product with left
coefficient modules, including the maps for short exact
sequences, by Lemma~\ref{lem:base}.

For clarity, the Kummer calculation uses $\ZZ[1/(pd_L)]$,
which has trivial class group. There are no global invariants of
$k(1)$ and the Brauer sequence accounts for all degree-two
classes. In higher degrees one can use the localization sequence
from $\ZZ[1/p]$. The group in degree three vanishes by
Lemma~\ref{lem:pcoh} and cohomological dimension one at the
deleted finite fields.

\subsection{Restriction to the local model}
We use the coordinate over the full coefficient ring fixed in
Lemma~\ref{lem:local}. In particular the coordinate on the
quotient by the norms is obtained by coefficient change, with
no new choice of basis.

We now compare the global and local models. At the level of
cochains we restrict at $p$ and project to $e_1$. By
\eqref{eq:corner} the resulting local cochains on the regular
module have coefficients in $e_1\mathscr E$, with $w$ acting by $u$.
This makes $e_1\mathscr E$ a $(\cC,\mathscr E)$-bimodule. We may tensor the
local model with it over $\cC$ by Lemma~\ref{lem:base}, without
any flatness hypothesis on $e_1\mathscr E$. The bimodule is finite over $\cC$, since $\mathscr E$ is finite over
$\La[[X]]$. Right multiplication by each element of $\mathscr E$ is
$\cC$-linear, so naturality gives a right $\mathscr E$-linear comparison
with local cochains. For every $N$,
the identification $e_1\mathscr E\otimes_{\mathscr E} N=e_1N$ gives the same
comparison after tensoring with $N$.

Choose a chain map from \eqref{xc:model} to the local model
representing the composite. Such a map exists by projectivity.
Its first coordinate in degree one has the form
\[
       x:(s_0,\ldots,s_j,y)\longmapsto
                  \sum_{\alpha=0}^j v_\alpha s_\alpha+b y ,
\]
with $v_\alpha\in\mathcal B$ and the entries of $b$ in
$e_1\mathscr E e_2$. On the first simple the global Kummer class
of $p$ has first coordinate one by Lemma~\ref{lem:local}.
Consequently some $v_\alpha$ is a unit. Reordering the first
$j+1$ summands, we may take $\alpha=0$. Replacing $s_0$ by
$x$ keeps the $e_2$-coordinates fixed. This replacement is made
over $\mathscr E$ before choosing $N$ and fixes the same
coordinate for all coefficient changes.

\begin{remark}
Changing the local basis while retaining the row $(-w,X)$ and
the class $\mathbf c$ changes the first coordinate on cochains
to $x'=\alpha x+\beta y$ with $\alpha(0,X)=1$, where $y$ is the
second local coordinate. For a local cocycle $Xy=ux$. In particular
the first coordinate on the Eisenstein boundary is unchanged, since
$w=0$ there and $X$ is injective on the boundary power series.
The target at the origin always uses the invariant. All classical
points below use a single fixed choice over the coefficient ring.
\end{remark}

\subsection{The determinant and its residual order}

Projection to $x$ gives a surjection of complexes onto $e_1N$
in degree one. Its kernel represents its fiber.

On $\TT^\circ[[X]]$ the differential restricted to $\ker x$
now has the form
\[
 K=\begin{pmatrix} A_1&V_1\\ W_1&D_1'\end{pmatrix}
     \quad\text{on }\mathcal S^j\oplus\mathcal B^d .
\]
All entries come from the corresponding corners of $\mathscr E$.
We define $F$ by the signed permutation formula for $K$.
In each product there are equally many entries of the two
off-diagonal types. We pair them in any order and multiply
their scalar products with the diagonal-block entries.
Equation~\eqref{xc:pair} proves independence of the pairing.
Thus $F\in\mathcal B$ even if $\mathcal S$ is not free.
This determinant is multiplicative. Indeed the identity holds
on every pair of classical lines, hence over $\mathcal B$.
It persists after scalar localization by clearing denominators.
On a classical fiber the source and target copies of each
line use the same basis. Rescaling one of the lines thus
leaves the determinant unchanged.

For $i\in L$ we put
\[
 \sigma_i=(1+X)^{\chi(\ell_i)},\qquad
 g_i=1-U_{\ell_i}\sigma_i^{-1},\qquad
 G_L=\prod_{i\in L}g_i .
\]
Since $U_{\ell_i}\equiv1\bmod\m^\circ$, the residual order
of $g_i$ in $X$ is $\nu_i$.

\begin{lemma}\label{xc:order}
The residual order of $F$ is $r_L+\sum_{i\in L}\nu_i$.
\end{lemma}
\begin{proof}
Modulo $\m^\circ$ the paired products vanish. The determinant
of $D_1'$ has order $r_L$ by Proposition~\ref{prop:addedopen}
on the second simple extended to $k[[X]]$, with $T$ renamed
$X$ in the character
$\bar\theta(a(g))\omega^2(g)\sigma_{a(g)}^{-1}$. More explicitly,
the second simple kills all $e_1$-terms, so $D_1'\bmod\m^\circ$
presents the reduction of $Z_L$ modulo $\mathfrak n_0$ with the
renamed variable. Its length is $r_L$, giving the determinant
order by elementary divisors.

On the first simple extended to $k[[X]]$, first impose the
unramified conditions also at $L$. Here inertia acts trivially at every tame prime.
The proof of Lemma~\ref{lem:base} over $k[[X]]$ applies to
this closed complex because all stalks use the full module.
Its reduction at $X=0$ has cohomology $k\kappa(p)$ in degree
one only by Lemma~\ref{lem:pcoh}. Minimality therefore gives
one free module of rank one in that degree. Its map $x$ is an isomorphism by
the normalization on $\kappa(p)$. The cone of the change to
the open complex is a sum of two-term complexes in degrees
one and two, with maps $1-\sigma_i^{-1}$. Indeed tame inertia
cohomology removes the Tate twist and leaves the inverse action
of Frobenius on the group ring.
Each map is injective with cokernel of length $\nu_i$.
Thus $x$ on open degree one remains an isomorphism.
The kernel complex for $x$ has degree two of length
$\sum_i\nu_i$, presented by the reduction of $A_1$.
This proves the formula.
\end{proof}

We use the maps $Z_{\mathscr D}$ and $Z^\sharp_{\mathscr D}$
of Proposition~\ref{prop:addedzeta} on the open complex.
Composition with the coefficient quotient kills the norms on
the sources by linearity. We retain the same symbols for the
induced maps. For $h\in D_i$ the cyclotomic projection
$\sigma_h$ is trivial. Hence $\tilde\sigma(n_i)=n_i$ for all
$i\in L$, and $\sigma$ induces a map
$\La^\circ\to D^\circ$ that we also denote by $\sigma$.
Write $q=x Z_{\mathscr D}\in\mathcal B$, using duality on
$\mathcal S$. In this notation
\begin{equation}\label{xc:q}
                 \bar q=-\overline{\mathscr D}\,\sigma(\eta^\circ).
\end{equation}
Indeed \eqref{eq:addedq} specializes by functoriality of the
same local model with $w=u$. For the choice $c=d=1+6Mp$
in \eqref{g:smooth}, $v_p(c-1)=1$ gives $\chi(c)\in\Zp^\times$.
Each factor of $\mathscr D$ thus has residual order one.
As $\sigma(T)$ reduces to $X$, the residual order of $q$ is
$2+r_L$ by Proposition~\ref{prop:addedopen}.

\section{Classical specialization and Kato's divisibility}\label{sec:K}

Fix a point $\nu_f$ as in Lemma~\ref{k:density}, with $g=f^*$.
The point fixes the weight variable $T$ and leaves $X$ free.
We write
\[
 F_f=\nu_f(F),\qquad G_{L,f}=\nu_f(G_L),\qquad
 q_f=\nu_f(q),\qquad d_f=\nu_f(\mathscr D).
\]
Kato's length inequality concerns the closed arithmetic base.
The determinant $F_f$ comes from the open complex and also
records the cokernel of the first coordinate. We shall separate
both contributions before applying that inequality. The ring
throughout the comparison is $D_f=\cO_f[[X]][1/p]$.

\subsection{The image lattice and tame inertia}

We apply the deformation of Section~\ref{sec:complex} to
$N=T_0(1)[[X]]$, using the lattice in \eqref{k:lattice}. We write
\[
 W_f=T_0(2)\otimes_{\cO_f}L_f^\iota,\qquad
 M_f=H_{\rm ur}^1(W_f),\qquad N_f=H_{\rm ur}^2(W_f).
\]
Here $W_f=N^\dagger$. On the cyclotomic factor $L_f^\iota$,
an element $\tau\in G_\QQ$ acts by
$\sigma_{a(\tau)}^{-1}=(1+X)^{-\chi(\kappa_p(\tau))}$.
The first twist in $W_f$ comes from \eqref{k:lattice} and the
second from $N\mapsto N^\dagger$.

The subscript $\ur$ imposes the condition at \emph{every} tame
prime. We form the cohomology before inverting $p$. We first
describe inertia at the additional primes, where
Lemma~\ref{lem:inertia} need not hold integrally.

Fix $i\in L$. Let $K_i^t$ be the kernel of the tame pro-$p$ quotient
$I_{\ell_i}\to\Zp(1)$. On $V_f$ its action has finite image
of order prime to $p$ by reduction on a stable lattice.
It fixes the inertia-invariant line pointwise by
\cite[(14.10.3)]{Kato} and acts trivially
on the determinant by \cite[(14.10.2)]{Kato}, since the
nebentype at $\ell_i$ has $p$-power order. It therefore acts
trivially. The full inertia group fixes exactly one line.
On the quotient it acts by the nontrivial determinant character.
A generator of the tame pro-$p$ quotient has distinct
eigenvalues, so both inertia eigenspaces are lines and the
inertia action is finite.

We use the generator $\tau_i$ with $[a(\tau_i)]=h_i$ from
Lemma~\ref{lem:addedstalk}. Its determinant on the dual
representation is the specialization of $h_i$.
Let $\Phi_i$ lift arithmetic Frobenius. The relation
$\Phi_i\tau_i\Phi_i^{-1}=\tau_i^{\ell_i}$ on the tame quotient
shows that the lines are Frobenius stable. On the invariant
line of $V_f^\vee$, $\Phi_i$ acts by $a_{\ell_i}(f)$ by
duality as in Lemma~\ref{lem:inertia}. Consequently $K_i^t$
acts trivially in $\mathscr E_0$ and, writing group elements
also for their images, we have
\begin{equation}\label{xc:tame}
 (\tau_i-1)(\tau_i-h_i)=0,\qquad
 \tau_i^{p^{a_i}}=1,\qquad
 (h_i-\tau_i)(\Phi_i-U_{\ell_i})=0 .
\end{equation}
Indeed the identities hold on all test points and the lattice
is free over $\La^\circ$. Here $h_i$ acts by the diamond,
whereas $\tau_i$ denotes the operator from the Galois action.
They need not be equal on the whole representation.

\subsection{Kato's direct image and the tame local conditions}

Kato works over the full cyclotomic tower and inverts only $p$
on the arithmetic base. We first descend to the $\Zp$-extension
and then compare the conditions at the primes dividing $M$.

For $s\ge1$ write $K_s^{\rm cyc}=\QQ(\mu_{p^s})$ and
$G_s=\Gal(K_s^{\rm cyc}/\QQ)$. Denote by $\Delta$ the
Teichm\"uller factor of $\Zp^\times$, so that
$\QQ_s=(K_s^{\rm cyc})^\Delta$. On the full cyclotomic tower set
\[
 \mathcal L_f=\cO_f[[\Zp^\times]],\qquad
 e(j)=\frac{1}{p-1}\sum_{\delta\in\Delta}\omega^{-j}(\delta)\delta .
\]
For a stable lattice $T'$ define
\[
 \mathbf H^i(T')=\varprojlim_s\varprojlim_b
    H^i_{\et}\big(\ZZ[\mu_{p^s},1/p],j_{s,*}(T'/p^bT')\big).
\]
Here $j_{s,*}$ is the ordinary direct image from the generic point.
The transition maps are reduction in $b$ and corestriction in $s$,
as in \cite[Sections 8.2 and 12.2]{Kato}. For a rational representation
we invert $p$ after taking both limits. The result is independent of
the choice of lattice.

The compatible roots of unity define a twist
$\operatorname{Tw}_a:\mathbf H^i(T')\to\mathbf H^i(T'(a))$.
At levels $s\ge b$ the map modulo $p^b$ is tensor product
with $\zeta_{p^b}^{\otimes a}$, using the dual basis when $a<0$.
Compatibility with trace follows from the projection formula. For the cyclotomic character $\kappa_p$ we have
\[
 \sigma\operatorname{Tw}_a(z)=
       \kappa_p(\sigma)^a\operatorname{Tw}_a(\sigma z).
\]
In particular $\operatorname{Tw}_a$ sends the $e(j)$-part to the
$e(j+a)$-part. It is semilinear for the automorphism
$\sigma\mapsto\kappa_p(\sigma)^{-a}\sigma$ of $\mathcal L_f$.

\begin{lemma}\label{k:strict}
For $i=1,2$ there is an isomorphism
\[
 e(-2)\mathbf H^i(T_0)
    \xrightarrow{\ \cor\circ\operatorname{Tw}_2\ } H_{\rm ur}^i(W_f)
\]
with the preceding transport of scalars. It commutes with restriction
to the open arithmetic base on which $Mp$ is inverted.
\end{lemma}

\begin{proof}
The twist takes $e(-2)$ to $e(0)$. The extension
$K_s^{\rm cyc}/\QQ_s$ is \'etale away from $p$ and has degree $p-1$.
Ordinary direct image from the generic point commutes with this
\'etale base change. Corestriction on the invariant part therefore
gives descent to $\QQ_s$, with inverse $(p-1)^{-1}\res$.

We now work over $\QQ_s$ with $W=T_0(2)/p^bT_0(2)$.
Let $U=\operatorname{Spec}\cO_{\QQ_s}[1/p]$ and let
$j:U[1/M]\to U$ be the open immersion. For $v\mid M$ write
$i_v$ for the closed immersion at $v$ and $I_v$ for inertia.
The sheaf $W$ is lisse on $U[1/M]$, so its ordinary direct image from
the generic point to $U$ is $j_*W$. The stalk description gives
\begin{equation}\label{k:stalk}
 0\longrightarrow j_!W\longrightarrow j_*W
   \longrightarrow\bigoplus_{v\mid M}i_{v,*}W^{I_v}
   \longrightarrow0.
\end{equation}

The final summands can contribute to cohomology. In fact,
by the localization argument for \eqref{eq:ur}, $R\Gamma(U,j_*W)$
is the fiber of
\[
 R\Gamma(U[1/M],W)\oplus
       \bigoplus_{v\mid M}R\Gamma(\mathbb F_v,W^{I_v})
 \xrightarrow{\ \res-\mathrm{inf}\ }
       \bigoplus_{v\mid M}R\Gamma(\QQ_{s,v},W).
\]
Here $\mathbb F_v$ denotes the residue field at $v$. The extension
$\QQ_s/\QQ$ is unramified at each $\ell\mid M$. Thus inertia
acts trivially on the permutation module in Shapiro's lemma.

Put $\Gamma_s=\Gal(\QQ_s/\QQ)$. Global and local Shapiro
identify the two arrows with those of \eqref{eq:ur} for
$W\otimes_{\cO_f}\cO_f[\Gamma_s]$. The group ring factor carries
the inverse Galois action \cite[Section~13.8]{Kato}, and
corestriction corresponds to the group ring projections.

At each $\ell\mid M_0$ the stalk is
$e^{\rm ur}_\ell W\otimes_{\cO_f}\cO_f[\Gamma_s]$ by
Lemma~\ref{lem:inertia}. At the other primes we take the actual
invariants in $(T_0(2)/p^bT_0(2))\otimes_{\cO_f}\cO_f[\Gamma_s]$
at every finite stage. They need not be the reductions of
the lattice invariants. Invariants commute with the inverse limit
as equalizers. The finite stalks satisfy the Mittag--Leffler
condition, as do their continuous cochain groups in each degree.
Indeed functions into a stable finite image lift by a set-theoretic
section. The finite-level cohomology groups are finite. Passing
to the two inverse limits therefore computes the closed complex
on $W_f$.
\end{proof}

\begin{remark}\label{rem:localcorrection}
The cone of restriction from the ordinary direct image to
the base with $Mp$ inverted is
$\bigoplus_{\ell\mid M} C(\mathbb F_\ell,H^1(I_\ell,W_f))[-1]$.
Indeed the inertia complex has only degrees zero and one, and
the stalk in \eqref{k:stalk} accounts for degree zero. For $\ell\mid M_0$, averaging
over $K_\ell$ and using $I_\ell/K_\ell\simeq\Zp(1)$ gives
\[
 H^1(I_\ell,W_f)=e^{\rm ur}_\ell W_f(-1),\qquad
 \Fr_\ell=a_\ell(f)\sigma_\ell^{-1}
                 \quad\text{on this line}.
\]
The twist $(-1)$ cancels the factor $\ell$ in the stalk
differential of Lemma~\ref{lem:inertia}. Since $\chi(\ell)\ne0$,
$1-a_\ell(f)\sigma_\ell^{-1}$ is nonzero in the domain $L_f$.

Hence the finite-field complex has trivial kernel in degree zero. The local factor is a nonunit in $L_f$ since
$a_\ell(f)\equiv1$ in $k_f$, even if the stalk differential
is a unit. In our determinant calculation we impose these
conditions at $M_0$ throughout.

At $\ell_i$ the corresponding cone uses $H^1(I_{\ell_i},W_f)=(W_f)_{\tau_i}(-1)$.
These coinvariants may have torsion. After inverting $p$
they give the invariant line with the indicated twist, on
which Frobenius acts by $a_{\ell_i}(f)\sigma_i^{-1}$.
As $g_{i,f}=\nu_f(g_i)$ is nonzero and the closed complex
has zero cohomology in degree three by \cite[(12.2.1)]{Kato},
we obtain, upon inverting precisely the primes indexed by $L$
on the base,
\begin{align}
 M_f[1/p]&\simeq H^1_{\mathrm{op}}(W_f)[1/p],\nonumber\\
 0\longrightarrow N_f[1/p]&\longrightarrow
 H^2_{\mathrm{op}}(W_f)[1/p]\longrightarrow
 \bigoplus_{i\in L} D_f/(g_{i,f})\longrightarrow0 .
 \label{xc:local}
\end{align}

The factors at $M_0$ considered above also have zero kernel
on the invariant lines over $D_f$. Thus further restriction to
the base inverting $Mp$ still gives an isomorphism in degree one
after inverting $p$. In degree two the terms in \eqref{xc:local}
come only from the added primes. For $L=\varnothing$ the maps from closed to open cohomology
in \eqref{xc:local} are identities.
\end{remark}

We specialize the map $Z_{\mathscr D}$ of
Proposition~\ref{prop:addedzeta} on the quotient by the norms.
The coefficient projection \eqref{k:lattice} and the first
isomorphism of \eqref{xc:local} give a map
\[
  (S^\circ\otimes_{A^\circ,\nu_f}\cO_f)[[X]]
       \longrightarrow M_f[1/p].
\]
It kills the specialization torsion and factors through
$(e_1T_0(1))[[X]]$. Write $Z_f$ for the image of a basis
of $e_1T_0(1)$ and use that same basis to identify the target
of $x$ with $D_f$ after inverting $p$. By Lemma~\ref{lem:base}
the cochain map defining $x$ is compatible with this coefficient
change. Hence the identity $x Z_{\mathscr D}=q\id_{\mathcal S}$
gives
\begin{equation}\label{k:qf}
                       x(Z_f)=q_f.
\end{equation}
In particular, a change of basis of the line has no effect
on the scalar in this calculation.

\subsection{Comparison of the zeta classes}

For $\gamma\in V_g$ let $z^K_\gamma=z^{(p)}_\gamma\in\mathbf H^1(V_g)$
be Kato's class. Let $\mathcal Z(g)$ be the $\mathcal L_f[1/p]$-module
generated by these classes. Define
\[
 \mathcal Z_{K,f}=\cor\operatorname{Tw}_2\big(e(-2)\mathcal Z(g)\big)
                      \subset M_f[1/p]
\]
using Lemma~\ref{k:strict}. Kato's inequality involves the quotient
by this particular submodule. Passing to the field of fractions of
$D_f$ would lose the lengths we need.

\begin{proposition}\label{k:comparison}
With $\operatorname{pr}_g$ as above, one has
\[
 D_f Z_f\ \subseteq\ d_f\,\mathcal Z_{K,f}
                 \qquad\text{in } M_f[1/p].
\]
\end{proposition}

\begin{proof}
We compare the classes on the full cyclotomic tower. After
one twist we can use the dual exponential at weight two. The
second twist gives the coefficients of the Siegel cups in
\eqref{g:Z}. We keep the denominator in the comparison until
we have an identity in a torsion-free module.

\smallskip
\noindent\emph{Clearing the denominator.}
We choose auxiliary integers $c',d'>1$ prime to $6n$ and congruent to
$1$ modulo $n$, as in \eqref{g:cross}. For
$\gamma\in H^1_B(Y_1(n)(\mathbb C),\ZZ)$ write
$z^{\rm FK}(\gamma)$ for the class of
\cite[Theorem 3.1.5]{FK} at modular level $n$ and auxiliary
cyclotomic conductor $1$. It has one Tate twist and is defined
over the total ring of fractions of the cyclotomic algebra. Put
\[
         A'=(c'-\sigma_{c'}^{\mathrm{full}})(d'-\sigma_{d'}^{\mathrm{full}})
                     \in\mathcal L_f .
\]
Both automorphisms act trivially on $\mu_p$, so $A'$ has constant term
$(c'-1)(d'-1)\ne0$ on every Teichm\"uller component.

Part (i) of the theorem gives an integral representative of
$A'z^{\rm FK}(\gamma)$ on the base with $Mp$ inverted. We use
the image lattice of the open curve under $\operatorname{pr}_g(1)$.
For each $b$ we reduce the projected class modulo $p^b$ and
restrict to the generic points. Above every fixed $K_s^{\rm cyc}$ we have a compatible
system under corestriction. By \cite[Lemma 8.5(2)]{Kato} its
value at that level extends over $\cO_{K_s^{\rm cyc}}[1/p]$
with ordinary direct image coefficients. Part~(1) of the lemma
gives uniqueness and identifies the restriction to the open base
with the original class. Thus the extensions are compatible in
both $s$ and $b$.

After taking limits and inverting $p$, we obtain a class in
$\mathbf H^1(V_g(1))$. The open and closed image lattices
are commensurable, so either gives this same rational module.
A change of integral representative contributes a class killed
by a regular cyclotomic element. Its image vanishes by
\cite[Theorem 12.4(2)]{Kato} and twisting.

\smallskip
\noindent\emph{Comparison after one twist.}
We claim that
\begin{equation}\label{k:bounded}
 \operatorname{pr}_g\big(A'z^{\rm FK}(\gamma)\big)
       =A'\operatorname{Tw}_1 z^K_{\operatorname{pr}_g\gamma}
            \quad\text{in }\mathbf H^1(V_g(1)).
\end{equation}
On the left we use the \'etale realization of the Betti projection
on the right. By functoriality of the dual exponential, the
corresponding map on differentials is the quotient to $S(g)$
\cite[Sections 9.3--9.4]{Kato}. Under the period map of
\cite[2.3.4 and 2.4.7]{FK}, a differential on $Y_1(n)$ gives
its Betti class. In weight two this induces Kato's period map
$\operatorname{per}_g$ on the quotient
\cite[(4.10.4) and Section 6.3]{Kato}.

For $s\ge1$ and a character $\alpha:G_s\to\mathbb C^\times$,
we put $\epsilon=\alpha(-1)$. The superscript $\epsilon$
denotes the corresponding Betti projection. For weight two and
critical index one, Kato's interpolation formula
\cite[Theorem 12.5(1)]{Kato} applies
\[
 x\otimes y\longmapsto
   \sum_{\sigma\in G_s}\alpha(\sigma)\sigma(y)
                         \operatorname{per}_g(x)^\epsilon
\]
to the dual exponential of
$\operatorname{Tw}_1 z^K_{\operatorname{pr}_g\gamma}$ at level $s$.
The result is
\[
              L_{\{p\}}(g^*,\alpha,1)
                           (\operatorname{pr}_g\gamma)^\epsilon .
\]
The power of $2\pi i$ is zero.

In \cite[Theorem 3.1.5(ii)]{FK} we evaluate the group ring
by $\alpha^{-1}$. The tensor product
over $\ZZ[\{\pm1\}]$ projects the Betti factor to sign $\epsilon$.
In the period sum, the substitution $\sigma\mapsto\sigma^{-1}$
gives
\[
 \sum_{\sigma\in G_s}\alpha^{-1}(\sigma)\sigma^{-1}(y)
       =\sum_{\sigma\in G_s}\alpha(\sigma)\sigma(y).
\]
For $\ell\ne p$, evaluation sends $(\sigma_\ell^{\mathrm{full}})^{-1}$ to
$\alpha(\ell)$. By \eqref{k:hecke} the local polynomials of
\cite[2.4.5]{FK} therefore become
\[
 P_{\ell,\alpha}(y)=
 \begin{cases}
  1-a_\ell(f)\alpha(\ell)y
    +\ell\varepsilon_f(\ell)\alpha(\ell)^2y^2,&\ell\nmid Mp,\\
  1-a_\ell(f)\alpha(\ell)y,&\ell\mid M,\\
  1,&\ell=p .
 \end{cases}
\]
Here $\alpha(\ell)$ denotes the value at the automorphism
$\zeta_{p^s}\mapsto\zeta_{p^s}^{\ell}$ for $\ell\ne p$.
Since $g^*=f$, this gives
\[
 \prod_\ell P_{\ell,\alpha}(\ell^{-z})^{-1}
    =\sum_{p\nmid m}\alpha(m)a_m(f)m^{-z}
    =L_{\{p\}}(g^*,\alpha,z).
\]
This equality holds first in the domain of absolute convergence
and then at $z=1$ by continuation. The factors at $\ell\mid M$
are retained on both sides. Only the factor at $p$ is omitted.

The finite image of $A'$ is a unit in the rational group
algebra, since the eigenvalues of $\sigma_{c'}^{\mathrm{full}}$ and $\sigma_{d'}^{\mathrm{full}}$
have finite order. Part~(ii) of the theorem evaluates the dual
exponential after dividing by this image. For the functional
above, acting on $y$ by $\tau\in G_s$ multiplies the value by
$\alpha^{-1}(\tau)$. Hence clearing $A'$ multiplies both
evaluations by the same factor
$(c'-\alpha^{-1}(\sigma_{c'}^{\mathrm{full}}))(d'-\alpha^{-1}(\sigma_{d'}^{\mathrm{full}}))$.
This proves equality of the period evaluations in \eqref{k:bounded}.

\smallskip
\noindent\emph{Recovering the classes from the periods.}
For either sign the map $x\mapsto\operatorname{per}_g(x)^\epsilon$
on $S(g)$ is injective after extension to $\mathbb C$.
Indeed, the Betti involution exchanges the two distinct Hodge
lines. The holomorphic line therefore projects nontrivially
to each eigenspace. For each $\alpha$ we therefore
recover the $\alpha$-weighted sum of the conjugates of the differential.
Fourier inversion on $G_s$ then recovers each conjugate separately.

For a rational Betti class both interpolation formulas give
differentials in $S(g)\otimes_{\QQ}K_s^{\rm cyc}$.
We use the complex embedding of $E_g$ defining $g$. The map
\[
 E_g\otimes_{\QQ} K_s^{\rm cyc}\longrightarrow
       \prod_{\sigma\in G_s}\mathbb C,\qquad
 a\otimes b\longmapsto (a\,\sigma(b))_\sigma
\]
is injective. Indeed it factors through the inclusion into
$\mathbb C\otimes_{\QQ}K_s^{\rm cyc}$ followed by the splitting
isomorphism for the finite separable extension $K_s^{\rm cyc}/\QQ$.
In particular, we need no linear disjointness of the two fields.
Applying this injection in an $E_g$-basis of $S(g)$ shows that
the two differentials agree before complex realization, hence also
in the $p$-adic realization. Trace gives the value at level zero.

It remains to see why the dual exponentials at all levels
determine the class in $\mathbf H^1(V_g(1))$. Suppose $h$ lies
in their common kernel. For a nonzero $K_f$-linear functional
$\ell$ on $V_g$, the map
\[
             v\longmapsto z^K_v+\ell(v)\operatorname{Tw}_{-1}h
\]
has the same interpolation property as Kato's map. Indeed,
weight two has only one critical index. Uniqueness in
\cite[Theorem 12.5(1)]{Kato} thus forces $h=0$.
This proves \eqref{k:bounded}. By linearity it now applies to
$p$-adic Betti coefficients and to the ordinary localization.

\smallskip
\noindent\emph{The second twist.}
The multiplier for the second twist is
$B'=(c'^2-\sigma_{c'}^{\mathrm{full}})(d'^2-\sigma_{d'}^{\mathrm{full}})$.
Under the second application of $\operatorname{Tw}_1$ the
scalar $A'$ goes to $(c'd')^{-1}B'$. Multiplying the twisted
identity by $c'd'$ leaves $B'$ on both sides. In particular
this procedure does not divide any Iwasawa class by $B'$.
Since $c',d'\equiv1\bmod n$, the four-term combination of
\cite[2.4.6]{FK} on a Manin symbol at level $n$ is exactly
multiplication by $B'$. By \cite[Proposition 3.1.8(i)]{FK},
its twisted zeta image is the negative of the normed Siegel
cup in the convention of that proposition. The assertion there
is in the localization at regular cyclotomic elements. Both
projected classes extend to the ordinary direct image, by
\cite[Lemma 8.5]{Kato} as above. Thus torsion freeness gives
equality already in $\mathbf H^1(V_g(2))$.

To track the component, let $\varsigma$ denote Betti complex
conjugation. By \cite[Theorem 12.5(1)]{Kato},
\[
 z^K_{\varsigma\gamma}=-\sigma_{-1}^{\mathrm{full}}z^K_\gamma .
\]
Consequently $e(-2)z^K_\gamma=e(-2)z^K_{\gamma^-}$.
The first twist carries $e(-2)$ to $e(-1)$ and the second
to $e(0)$. The minus part of the untwisted Betti source is
the plus part after its Betti twist. Equivalently, in the
balanced tensor product of \cite[Proposition 3.1.8]{FK},
$\sigma_{-1}^{\mathrm{full}}$ acts trivially on the $e(0)$-part, so projecting the
twisted symbol to its plus part has no numerical effect.

\smallskip
\noindent\emph{Returning to the fixed smoothing.}
Let $h=(a:b)$ be one of the generators of $S$ in
Lemma~\ref{lem:addedsymbol}. Since $M_0p\nmid a$, its first
index $p^{r-1}a$ is nonzero modulo $n$. Write $\gamma_h\in V_g^-$
for its image at level $n$ under \eqref{k:lattice} with the
Betti twist generator removed. In the notation of
\cite[2.4.1]{FK}, choose relatively prime lifts $u,v$ of the
two indices and integers $x,y$ with $xu-yv=1$. The matrix
with rows $(u,v),(y,x)$ corresponds in our convention to
the one with rows $(-y,-x),(u,v)$.
Indeed the paths
\[
 -\frac{v}{xn}\longrightarrow-\frac{u}{yn},
 \qquad \frac{v}{xn}\longrightarrow\frac{u}{yn}
\]
are complex conjugates and have the same plus projection.
The cup uses exactly the ordering in \cite[2.4.2]{FK}. In
the notation of Section~\ref{sec:G} the two indices come from
the rows $(i,k)$ and $(j,l)$ with $il-jk=1$. If the symbol
is written with the entries reversed, \cite[2.4.1(3)]{FK}
gives $[v:u]^+=-[u:v]^+$. Thus this change and the choices
of sign for the path or the edge map can affect the inclusion
only by an overall sign.

The trace from $Y(p^s,np^s)$ to the curve of level $n$ over
$K_s^{\rm cyc}$ is the one used to define the cups of
Section~\ref{sec:G}. Corestricting further to $\QQ_s$ gives
exactly the descent of Lemma~\ref{k:strict}, since corestriction
equals its composite with $e(0)$. The projected class from the open modular curve
agrees with the projection of its lift from the closed curve by
functoriality and \eqref{k:lattice}. The restriction to the open
arithmetic base inverting $Mp$ is injective in degree one after
inverting $p$ by Remark~\ref{rem:localcorrection}. Thus we can
compare both images in $M_f[1/p]$. Using \eqref{g:cross} and \eqref{k:hecke}
with the fixed pair $c,d$ of \eqref{g:smooth} now gives
\[
 \begin{aligned}
 B' Z_{\mathscr D}(h)_f
   &=\pm B'd_f\,\cor\operatorname{Tw}_2
                          (e(-2)z^K_{\gamma_h})\qquad\text{in }M_f[1/p],\\
 d_f&=(c^2-\sigma_c)(d^2-\sigma_d\varepsilon_f(d)^{-1}).
 \end{aligned}
\]
Here $B'$ denotes its image over $\Gamma$, with nonzero constant
term $(c'^2-1)(d'^2-1)$. It cancels by torsion freeness, leaving
$d_f$. The projections of the $h$ generate the image line
$e_1T_0(1)$, proving the inclusion. The geometric specialization
formulas of Section~\ref{sec:G} use the signs fixed there independently.
\end{proof}

\subsection{The local term and the determinant}

Kato's local correction at $p$ vanishes at the chosen points.
The contribution from the fiber of $x$ survives. The open
arithmetic base contributes precisely the additional factors
$g_{i,f}$ of \eqref{xc:local}.

\begin{proposition}\label{k:div}
At every sufficiently high conductor point of
Lemma~\ref{k:density} we have
\[
               G_{L,f}\mid F_f,\qquad
               d_f F_f\mid G_{L,f}q_f\qquad\text{in }D_f.
\]
\end{proposition}

\begin{proof}
\emph{Kato's inequality.}
By \cite[Theorem 12.4(1)--(2)]{Kato} and Lemma~\ref{k:strict},
$N_f[1/p]$ is torsion and $M'=M_f[1/p]$ is free of rank one
over $D_f$. In particular we use no residual irreducibility
assumption in applying Kato's theorem. For a nonzero prime
$\mathfrak q$ of $D_f$, let
$\ell_{\mathfrak q}$ denote length after localization.
Undoing the twist on the component in Lemma~\ref{k:strict}
identifies $(D_f)_{\mathfrak q}$
with $(\mathcal L_f)_{\mathfrak p}$ for a height one prime
$\mathfrak p$ away from $p$. Kato's Theorem~12.5(3) gives
\[
 \ell_{\mathfrak q}(N_f[1/p])
 \le \ell_{\mathfrak q}(M'/\mathcal Z_{K,f})
       +\ell_{\mathfrak p}(\mathbf H^2_{\rm loc}(V_g)).
\]
Here $\mathbf H^2_{\rm loc}$ denotes local Iwasawa cohomology at
$p$ on the full cyclotomic tower, with $p$ inverted.

The local term vanishes by \cite[(12.5.1)]{Kato} if $g$ has
potentially good reduction at $p$. We check this by an auxiliary
realization, using \cite[Remark~12.7(2)]{Kato}.
We choose a rational prime $q\nmid p\varphi(n)$ and a coefficient
place over $q$. Let $W$ be the corresponding two-dimensional
realization of $g$ and let $K'$ denote the kernel of the maximal
pro-$q$ quotient of $I_p$. By \cite[(14.10.3)]{Kato}, $W^{I_p}$
is a line. Indeed $p$ divides the conductor of the nebentype
and $a_p(g)$ is the complex conjugate of the nonzero $a_p(f)$.
By \cite[(14.10.2)]{Kato} the determinant on $I_p$ is the
restriction of $\varepsilon_g^{-1}$, since the $q$-adic
cyclotomic character is unramified at $p$. It is nontrivial
of order prime to $q$, hence remains nontrivial on $K'$.
Thus $W^{K'}=W^{I_p}$.

The group $K'$ is an extension of the prime-to-$q$ part of
tame inertia by wild inertia, a pro-$p$ group. Its image in
the automorphism group of a stable $q$-adic lattice is finite,
since the kernel of reduction is pro-$q$. The projector
averaging this image commutes with $I_p$. On its complementary
line inertia acts through the determinant. Both lines therefore
have finite inertia image, proving potential good reduction.

\smallskip
\noindent\emph{Passing to the fiber of $x$.}

Lemma~\ref{xc:order} and \eqref{xc:q} give nonzero reductions
of $F$, $q$ and $\mathscr D$. Since the test maps are local,
$F_f$, $q_f$ and $d_f$ are all nonzero. By \eqref{k:qf},
$x:M'\to D_f$ is nonzero and hence injective since $M'$ is free
of rank one. We use part~(3) of Kato's Theorem~12.5 throughout.
The image hypothesis of part~(4) is unnecessary.

Apply Lemma~\ref{lem:base} to $T_0(1)[[X]]$. The two summands
of $T_0(1)$ are now free lines over $\cO_f$. In these bases
the specialized differential in \eqref{xc:model} has the form
$(a_f,K(f))$, with $a_f$ the column for $x$. Its restriction to
$\ker x$ is square of size $j+d$ and has determinant $F_f$ by
\eqref{xc:pair}. In particular this restriction is injective.
After inverting $p$, the sequence of the fiber of $x$ gives
\begin{equation}\label{k:exact}
 0\longrightarrow D_f/xM'
   \xrightarrow{\ s\mapsto [a_f(s)]\ }\coker K(f)
   \longrightarrow H^2_{\mathrm{op}}(W_f)[1/p]\longrightarrow0 .
\end{equation}
Indeed $\coker K(f)$ maps onto the quotient by the image of
$a_f$. The class of $a_f(s)$ vanishes precisely if
$a_f(s)+K(f)y=0$ for some $y$, equivalently if $s\in xM'$ by
\eqref{xc:local}. The local equation $Xy_p=\nu_f(u)x$, with
$y_p$ the second local coordinate, shows that $xM'\subseteq XD_f$
since $\nu_f(u)\ne0$. This explains why the first term in
\eqref{k:exact} cannot be omitted.

At the chosen prime write $v$ for its valuation and $\ell$
for length. Elementary divisors, \eqref{k:exact} and
\eqref{xc:local} give
\[
 v(F_f)=\ell(D_f/xM')+\ell(N_f[1/p])+\sum_{i\in L}v(g_{i,f}).
\]
The sum equals $v(G_{L,f})$ even if the factors have common
zeros. On the other hand $\mathcal Z_{K,f}$ is a rank-one
lattice after localization by \cite[Theorem~12.5(2)]{Kato}.
Injectivity of $x$, Proposition~\ref{k:comparison}, and
the inequality for the closed group now give
\begin{align*}
 v(q_f)
   &=\ell(D_f/xM')+\ell(M'/D_f Z_f)\\
   &\ge \ell(D_f/xM')+\ell(M'/\mathcal Z_{K,f})+v(d_f)\\
   &\ge \ell(D_f/xM')+\ell(N_f[1/p])+v(d_f)\\
   &=v(F_f)-v(G_{L,f})+v(d_f).
\end{align*}
As $v(F_f)-v(G_{L,f})\ge0$ and $D_f$ is a principal ideal
domain, both asserted divisibilities follow. For $L=\varnothing$
the local sum is empty and $d_f F_f\mid q_f$.
\end{proof}

\section{Integral division and tame restriction}\label{sec:alg}

There are two distinct operations on the determinant. We first
divide out the local Euler factors over $\mathcal B$ using all
the test points simultaneously. We then separate the local
coordinates in the complex, tracking the units in the two
changes of bases. The second operation will take place in a
localization of $\mathcal B[1/p]$.

\subsection{Division over the Hecke algebra}
\label{sec:remainder}
Let $A'$ be a complete Noetherian local
ring and let $\nu_f:A'\to\cO_f$ be local homomorphisms to rings of
integers of finite extensions of $\Qp$, with $\bigcap_f\ker\nu_f=0$.
For $g,b\in A'[[X]]$ suppose the reduction of $g$ has finite
order $e$ in $X$. Then
\[
 \left(\nu_f(g)\mid\nu_f(b)\ \text{in }\cO_f[[X]][1/p]
                \text{ for every }f\right)
      \quad\Longrightarrow\quad g\mid b\ \text{in }A'[[X]] .
\]
Indeed write $b=gh+r$ with $r$ a polynomial of degree $<e$.
The Weierstrass polynomial of $g$ specializes to a distinguished
polynomial of degree $e$. Thus $\cO_f[[X]]/(\nu_f(g))$ is free
on $1,\ldots,X^{e-1}$ over $\cO_f$ and embeds in its localization
at $p$. It follows that $\nu_f(r)=0$ for each $f$, hence $r=0$.
No flatness of $\nu_f$ is required. The ring in the hypothesis
is essential. In $(\cO_f[1/p])[[X]]$ even $X-p$ is a unit.

\begin{proposition}\label{xc:div}
There are $F^\natural\in\mathcal B$ and $h_{\rm int}\in
\mathcal B^\times$ such that
\[
           F=G_L F^\natural,\qquad
           q=\mathscr D h_{\rm int} F^\natural .
\]
\end{proposition}
\begin{proof}
We apply this argument twice over $A^\circ$,
using Lemma~\ref{k:density} and Proposition~\ref{k:div}.

We first divide $F$ by the distinguished polynomial of $G_L$
over $A^\circ$. The specialized quotient by the polynomial
is $\cO_f$-free, so vanishing of the remainder after inverting
$p$ implies integral vanishing. Separation at the test points
kills each coefficient of the original remainder. Thus
$F=G_L F^\natural$, with $F^\natural$ of residual order $r_L$
by Lemma~\ref{xc:order}. We next divide $q$ by the distinguished
polynomial of $\mathscr D F^\natural$. The same argument works
by the second divisibility, cancelling $G_{L,f}$ in $D_f$.
The residual orders of $q$ and $\mathscr D F^\natural$ are both
$r_L+2$, so the quotient $h_{\rm int}$ is a unit.
\end{proof}

If $L=\varnothing$, the first division is by $G_L=1$.
In every case the divisibilities have been proved in
$A^\circ[[X]]$ before any localization of the cochain model.
They do not require normality or the Gorenstein property.

\subsection{Restriction at the added primes}
For $i\in L$ we use the tame quotient
$\Zp(1)\rtimes\widehat{\ZZ}$ generated topologically by
$\tau_i,\Phi_i$ as above. Inflation is a quasi-isomorphism
since $K_i^t$ is pro-prime-to-$p$ and acts trivially.
On the regular right module we lift restriction through
inflation up to homotopy, using projectivity and boundedness
of \eqref{xc:model}. The resulting chain map to normalized
continuous cochains can be evaluated on any coefficient module.
Indeed the homotopy through inflation tensors as well, and the
cochain comparison of Lemma~\ref{lem:base} is natural.

Left multiplication by
$b_i=e_1(h_i-\tau_i)$ maps these local coefficients into
$e_1\mathscr E$. By \eqref{xc:tame} it intertwines the twisted
action with trivial inertia and Frobenius
$\ell_iU_{\ell_i}\sigma_i^{-1}$.
For a one-cochain $c$ and a two-cochain $z$ we use the rows
\begin{align*}
 t_i^1(c)&=b_i c(\tau_i),\\
 t_i^2(z)&=-\ell_i^{-1}b_i\left(
 z(\Phi_i,\tau_i)-z(\tau_i^{\ell_i},\Phi_i)
        -\sum_{h=1}^{\ell_i-1}z(\tau_i^h,\tau_i)\right).
\end{align*}

In $t_i^2(dc)$ the two terms involving $c(\Phi_i\tau_i)$
cancel. The sum telescopes to
$b_i(\ell_i c(\tau_i)-c(\tau_i^{\ell_i}))$ before the outer
scalar and subtraction. Thus $t_i^2 d=g_i t_i^1$ and
$t_i^1$ kills coboundaries.

Here we invert $p$. The polynomial $1+Y+\cdots+Y^{p^{a_i}-1}$
vanishes at $h_i$ in $\La^\circ$ and takes the value $p^{a_i}$
at $1$. Hence $h_i-1$ is a unit in $\La^\circ[1/p]$. We put $r_i^a=t_i^a/(h_i-1)$ for $a=1,2$.
The matrices $r^1$ and $r^2$ have these rows in the same order. We localize
$\mathcal B[1/p]$ at the multiplicative set of elements whose
images in $R^\circ[1/p]$ under reduction modulo $(I^\circ,X)$
are units. Denote this set by $\mathcal U$ and its image at
$X=0$ by $\mathcal U_0$. Localization is exact. We apply it
to the projective model and its maps after their construction
on compact coefficients. For each $\mathcal B[1/p]$-module $N$ we have
\[
 (\mathcal U^{-1}N)/X(\mathcal U^{-1}N)
      \simeq\mathcal U_0^{-1}(N/XN).
\]
This is a termwise identity for complexes. Evaluation at zero
need not be flat, and we do not commute it with cohomology.

\begin{lemma}\label{xd:rows}
In the localized model we may use $(x,r^1,y)$ in degree one
and $(r^2,y')$ in degree two, where $y,y'$ are the original
$e_2$-coordinates.
\end{lemma}
\begin{proof}
On $\ker x$ write $r^1=(C_1,T_1)$, and write
$r^2=(B_1,Z_1)$. We must invert the scalar matrices $C_1,B_1$.
For this test take the first diagonal character over $R^\circ$
at $X=0$. It is an algebra map by \eqref{xc:pair}. We apply
the extra twist. This gives $R^\circ(1)$.
On this coefficient
the differential of \eqref{xc:model} is zero. Indeed the
cohomology is free of the displayed ranks by Kummer theory
and the Brauer sequence over $\ZZ[1/(p\prod_i\ell_i)]$, and
the map to the degree two cokernel is a surjection of free
modules of equal rank.

After inverting $p$, $b_i/(h_i-1)$ acts as one on this test.
On Kummer classes $r_i^1$ records the $\ell_i$-valuation
in the basis determined by $\tau_i$. Thus $(x,r^1)$ on
$p,\ell_1,\ldots,\ell_j$ is upper triangular with unit
diagonal up to the choices of tame generators. In degree two
the rows record the local invariant up to units. Indeed if
$\nu$ is unramified with $\nu(\Phi_i)=1$, the formula gives
\[
        r_i^2(\nu\cup\kappa(\ell_i))=-\kappa(\ell_i)(\tau_i).
\]
This is a generator in the same tame basis by local duality.

The Brauer sequence allows omission of the invariant at $p$.
Hence both determinants pass the test and are invertible in
the indicated localization. In the order $(x,\text{remaining }e_1,y)$ in degree one
and $(e_1,y')$ in degree two the two changes of coordinates are
\[
  \begin{pmatrix}
    1&0&0\\ *&C_1&T_1\\0&0&1
  \end{pmatrix},
  \qquad
  \begin{pmatrix}B_1&Z_1\\0&1\end{pmatrix}.
\]
Thus the change at the tame primes keeps $x$, $y$ and $y'$ fixed.
In particular the first coordinate used in the classical
comparison has not been rescaled.
\end{proof}

\subsection{The scalar after the change of coordinates}

From now on we suppress the localization on modules and
matrices. Reduction by $I^\circ$ and specialization at $X=0$
always use the images of the same denominators. In particular,
combined reduction and specialization land over $R^\circ[1/p]$.

In these coordinates the differential has the form
\[
 \begin{pmatrix}
      0 & \operatorname{diag}(g_i)&0\\
      a'& * &\MM'
 \end{pmatrix},\qquad
           \MM'=D_1'-W_1 C_1^{-1}T_1 .
\]
The first row follows from $r_i^2 d=g_i r_i^1$.
On $\ker x$ the source change has determinant $\det C_1$, and the
target change has determinant $\det B_1$. Applying the multiplicative
determinant of Section~\ref{sec:complex} gives
\[
       (\det B_1)F=G_L(\det C_1)\det\MM'.
\]
Every factor $g_i$ is regular by its residual order and
Weierstrass preparation. Cancelling $G_L$ and applying
Proposition~\ref{xc:div} gives, with
$H'=h_{\rm int}\det C_1/\det B_1$,
\begin{equation}\label{xd:scalar}
 q=\mathscr D H'\det\MM',\qquad
 \overline{H'}\det\overline{\MM'}=-f_\Delta,\qquad
 f_\Delta=\sigma(\eta^\circ).
\end{equation}
For the second equality we used \eqref{xc:q} and regularity
of $\overline{\mathscr D}$ by its residual order. This is an
equality of elements, including the units from both changes
of coordinates. We write $(Q^\circ)^\dagger$ for
$(Q^\circ[[X]])^\dagger$. On this module and its quotient by
$f_\Delta$ the whole $e_1$-part vanishes. Their differential
is precisely the image of $\MM'$ in each case.

For $L=\varnothing$ the two auxiliary matrices $C_1,B_1$ have
size zero and determinant one. Then $\MM'=D_1'$, $H'=h_{\rm int}$
and \eqref{xd:scalar} holds even before localization. In general
the ratio of the two determinants is essential for the equality
of scalars.

\subsection{The lift of a closed class}
The conditions $r^1=r^2=0$ cut out a subcomplex. Restriction to
$p$ followed by projection to the ordinary quotient gives the
chain map
\begin{equation}\label{eq:matrix}
\begin{array}{ccccc}
 \mathcal S\oplus\mathcal B^d
   &\xrightarrow{\quad(a',\MM')\quad}&\mathcal B^d\\
 \Big\downarrow\vcenter{\rlap{$\scriptstyle (s,y)\mapsto(s,b's+c'y)$}}
 &&\Big\downarrow\vcenter{\rlap{$\scriptstyle L'$}}\\
 \mathcal S\oplus\mathcal S&\xrightarrow{\quad(-u,X)\quad}&\mathcal S .
\end{array}
\end{equation}
The first coordinate is the original $x$, by Lemma~\ref{xd:rows}.
Commutativity gives $L'a'=-u\id+Xb'$ and $L'\MM'=Xc'$.
At $X=0$ write $L_*=L'_0$ and $a=a'_0$. Then
\begin{equation}\label{xd:LM}
                 L_* \MM'_0=0,\qquad L_*a=-u\id .
\end{equation}

\begin{lemma}\label{xd:lift}
The map induced by $\bar L_*$ on
$\coker\overline{\MM'_0}=H^2_{\mathrm{op}}(Q^\circ(1))[1/p]$
satisfies
\[
        \bar L_*\,\pi_*J(y)=-\Upsilon^\circ(y)
                       \qquad(y\in Y_L^\circ[1/p]).
\]
\end{lemma}
\begin{proof}
After inverting $p$ we can apply the exact projector $e_L$
to the original closed complexes. In particular the
inertia stalks commute with this direct summand. We have not
assumed they commute integrally with the quotient by norms. On $Q^\circ(1)$ local
cohomology at $\ell_i$ vanishes, because $h_i-1$ is invertible
and $\tau_i$ acts by $h_i$. At $M_0$ the residual conductor
gives the same vanishing. In particular the stalk sequence
for the Eisenstein extension is exact after projection.
By Lemma~\ref{lem:pcoh}, $P^\circ(1)$ has zero closed
cohomology in degrees two and three. It follows that
\[
 H^2_{\ur}(\overline{\TT^\circ}(1))[1/p]
       \longrightarrow H^2_{\mathrm{op}}(Q^\circ(1))[1/p]
\]
is an isomorphism.

The image of this unique lift in open degree two is
characterized by $r^2=0$. In fact the rows vanish on closed
classes since restriction at $\ell_i$ then factors through
finite-field cohomology in degree two, which is zero.
At this specialization each $g_i$ vanishes, so the rows
are defined on cohomology. On $H^2_{\mathrm{op}}(P^\circ(1))[1/p]$
they are an isomorphism by the Brauer calculation in
Lemma~\ref{xd:rows}, now with coefficients $P^\circ[1/p]$.
The kernel of projection to $Q^\circ(1)$ is the image of
this last group by exactness of the open cochain sequence.
This proves the characterization.

Thus $(0,v_0)$ in degree two, for a column $v_0$ representing
$v$ on the quotient, represents the closed lift in the open
model. At $p$ the ordinary projection reduces to $t_p$, since
its kernel is the image of the local section in \eqref{eq:eis}.
At $u=X=0$ the target of \eqref{eq:matrix} in degree two
records the invariant by Lemma~\ref{lem:local}.
The projected invariant is therefore $\bar L_* v_0$.
This is independent of the column by \eqref{xd:LM}.
The connecting construction with the pulled-back extension
of Lemma~\ref{lem:addedstalk} gives the same lift by
naturality. In the fiber convention \eqref{eq:fib} its
differential has local component the negative of this
restriction by \eqref{eq:addedlocal}.
\end{proof}

\section{The adjugate and the diagonal Bockstein}\label{sec:xd}

We keep the smoothing factor throughout. The adjugate will
produce a cocycle modulo the full element $f_\Delta$ even at
a multiple zero. Its connecting class is calculated by division
before evaluation at $X=0$.

\subsection{The smoothed adjugate}

\begin{lemma}\label{lem:adj}
Let $S'$ be faithful over a commutative ring $A'$, and let $u'$
be regular in $A'$. Suppose that $M$ is an endomorphism of
$E'=(A')^d$, $L':E'\to S'$ and $a':S'\to E'$ are linear, and
$L'M=0$, $L'a'=-u'\id_{S'}$. Then
\[
 \det M=0,\qquad \adj(M)\ker L'=0,\qquad
 \adj(M)(a'L'+u'\id_{E'})=0 .
\]
\end{lemma}
\begin{proof}
For any square matrix $C$ with $L'C=0$, multiplication by
$\adj(C)$ gives $(\det C)L'=0$. Composing with $a'$ shows
that $u'\det C$ annihilates $S'$. Faithfulness and regularity
give $\det C=0$. Apply this first to $M$, then to $M$ with
column $j$ replaced by $v\in\ker L'$. The latter determinant
is the $j$-th entry of $\adj(M)v$. Finally $a'L'+u'\id_{E'}$
takes its values in $\ker L'$.
\end{proof}

The localized model \eqref{xc:model} has no term in degree zero.
A class in degree one therefore determines a unique cocycle.
For $Z_{\mathscr D}$ its $r^1$-coordinates vanish, since
$g_i r_i^1=0$ and $g_i$ acts injectively on $\mathcal S$.
For the latter assertion one may use the
$\m^\circ$-adic filtration on coefficients, on whose graded
pieces multiplication is by a nonzero scalar series over $k$.
The norm relation \eqref{g:norm} then gives
$r^1 Z^\sharp_{\mathscr D}=0$ at zero by regularity of $u$
on $S^\circ$. Also $x Z^\sharp_{\mathscr D}=0$ by the local
cocycle equation at zero and the same regularity. Write
$z_{\mathscr D}$ and $z^\sharp_{\mathscr D}$ for the respective
$y$-coordinates. The differential gives
\[
      \MM' z_{\mathscr D}=-q a',
      \qquad z_{\mathscr D}(0)=u z^\sharp_{\mathscr D}.
\]
Before localization $q$ is regular by its finite residual order.
Localization preserves injectivity of multiplication by $q$.
Equation~\eqref{xd:scalar} therefore gives regularity of
$\det\MM'$.
Multiplying by the adjugate and cancelling gives
\begin{equation}\label{xd:adj}
     z_{\mathscr D}=-\mathscr D H'\adj(\MM')a' .
\end{equation}

Apply Lemma~\ref{lem:adj} to $\MM'_0,L_*,a$ in \eqref{xd:LM}.
The localized $S^\circ$ is faithful by localization of a finite
faithful module, and $u$ is regular in the localized algebra.
Thus $\adj(\MM'_0)(aL_*+u\id)=0$.
Evaluating \eqref{xd:adj} and composing with $L_*$ now gives
\[
 u z^\sharp_{\mathscr D}L_*
       =u\mathscr D_0 H'_0\adj(\MM'_0).
\]
We cancel $u$ on the free target before reduction by $I^\circ$.
Thus
\begin{equation}\label{xd:sharp}
       z^\sharp_{\mathscr D}L_*=\mathscr D_0 H'_0\adj(\MM'_0).
\end{equation}
This argument does not require surjectivity of the Galois map.

\subsection{The diagonal change of coefficients}
We first work before localization. By the character of
$Q^\circ$ we have
\begin{equation}\label{eq:diag}
   (Q^\circ)^\dagger
            =V^\circ\otimes_{\La^\circ,\sigma}D^\circ .
\end{equation}
Indeed the character on both sides is
$\kappa_p(g)^2\overline{[a(g)]}\sigma_{a(g)}^{-1}$. The map
$\sigma:\La^\circ\to D^\circ$ acts on $B_0^\circ$ by its
structural map to $R^\circ$.

The variable $T$ maps to $(1+\bar T)(1+X)-1$, which is a variable
over $R^\circ$ since $\bar T$ is topologically nilpotent.
Weierstrass preparation for $\eta^\circ$ makes $R^\circ$ free of
rank $r_L$ over $B_0^\circ$. More explicitly, the inverse change
of variables is $X=(1+T)/(1+\bar T)-1$. With this change,
\[
    D^\circ \simeq R^\circ[[T]]
          \simeq R^\circ\otimes_{B_0^\circ}\La^\circ
          \quad\text{as }\La^\circ\text{-algebras via }\sigma .
\]
This extension is finite free, so $f_\Delta=\sigma(\eta^\circ)$
is regular. The argument does not use flatness of
$B_0\to B_0^\circ$.

Reducing this description modulo $f_\Delta$ gives
\[
 R^\circ\otimes_{B_0^\circ}R^\circ
       \xrightarrow{\ \sim\ }D^\circ/(f_\Delta),\qquad
 a\otimes\bar b\longmapsto a\,\sigma(b)\bmod f_\Delta
       \quad (b\in\La^\circ).
\]
The first factor acts by constants. The action of the second
is induced by the map $\sigma$ of \eqref{eq:diag} only after
reduction modulo $f_\Delta$. Evaluation at $X=0$ is multiplication
$a\otimes\bar b\mapsto a\bar b$, so it intertwines both actions
with the given action on $R^\circ$.

This is the setting of Sharifi's diagonal comparison
\cite[Theorem~3.27 and Remark~3.28]{Sh21}. We use
$(Q^\circ)^\dagger$ for the full deformation. The intermediate
quotient in that comparison corresponds here to
$(Q^\circ)^\dagger/f_\Delta$. The constant term is normalized
as $\eta^\circ=(\xi^\sharp/2)^\circ$ under
\cite[pp.~6--7]{Lens}. Replacing $2\eta^\circ$ by $\eta^\circ$
leaves the quotient unchanged and multiplies the connecting
map by $2$.

There is an independent check of the determinant ideal.
A $\La^\circ$-basis of $D^\circ$ via $\sigma$ identifies
\eqref{eq:diag} with a finite direct sum of copies of $V^\circ$.
In particular
\[
 H^2_{\mathrm{op}}((Q^\circ)^\dagger)
       \simeq Z_L^\circ\otimes_{\La^\circ,\sigma}D^\circ .
\]
By Proposition~\ref{prop:addedopen} and base change for Fitting
ideals its zeroth Fitting ideal is $(f_\Delta)$. After
localization this gives the ideal generated by
$\det\overline{\MM'}$. The stronger equality of elements in
\eqref{xd:scalar} fixes the actual lift.

Write $\beta_\Delta$ for the connecting map for multiplication
by $f_\Delta$ on $(Q^\circ)^\dagger$. Since $f_\Delta(0)=0$,
both the deformation and its quotient by $f_\Delta$ admit
evaluation maps to $Q^\circ(1)$ at zero.

\begin{lemma}\label{lem:bc}
For $w\in H^1_{\mathrm{op}}((Q^\circ)^\dagger/f_\Delta)$ one has
\begin{equation}\label{xd:bc}
 \ev_0\beta_\Delta(w)=\pi_*\beta_{\eta^\circ}(\ev_0 w).
\end{equation}
The formula persists after the localization used in
Section~\ref{sec:alg}.
\end{lemma}
\begin{proof}
Consider the diagram with vertical maps $v\mapsto v\otimes1$,
\[
 \begin{array}{ccccccccc}
 0&\to& V^\circ &\xrightarrow{\ \eta^\circ\ }& V^\circ
        &\to& Q^\circ(1) &\to& 0\\
 &&\downarrow &&\downarrow &&\downarrow\\
 0&\to& (Q^\circ)^\dagger &\xrightarrow{\ f_\Delta\ }&
 (Q^\circ)^\dagger &\to& (Q^\circ)^\dagger/f_\Delta &\to&0 .
 \end{array}
\]
The bottom row is obtained by extension of scalars along
$\sigma$. At $\ell\mid M_0$ the nontrivial character on
$K_\ell$ kills the inertia invariants and the local cohomology
of every term in both rows, as in Section~\ref{sec:coh}.
The open complex imposes no condition at the added primes
or at $p$. A basis of $D^\circ$ over $\La^\circ$ via $\sigma$
therefore identifies the bottom cochain sequence with a finite
direct sum of copies of the top one. Thus $w=\sum_i w_i\otimes d_i$ with
$w_i\in H^1_{\mathrm{op}}(Q^\circ(1))$ and $d_i\in D^\circ$.
Naturality gives
$\beta_\Delta(w)=\sum_i\beta_{\eta^\circ}(w_i)\otimes d_i$.

The composite $\ev_0\sigma$ is reduction $\La^\circ\to R^\circ$.
At the right of the diagram evaluation sends $v\otimes d$ to
$d(0)v$. At the left it sends $v\otimes d$ to $d(0)\pi(v)$.
Since $\eta^\circ Z_L^\circ=0$, the map $\beta_{\eta^\circ}$
is $R^\circ$-linear. We obtain
\[
 \pi_*\beta_{\eta^\circ}(\ev_0w)
   =\sum_i d_i(0)\,\pi_*\beta_{\eta^\circ}(w_i)
   =\ev_0\beta_\Delta(w).
\]
Specializing the bottom row first would replace its first
injection by the zero map.

Only the bottom row is needed in the projective model.
Before the twist it is a short exact sequence of
$\mathscr E$-modules via the action on $Q^\circ[[X]]$.
By Lemma~\ref{lem:base}, tensoring \eqref{xc:model} with this
sequence computes the same connecting map and evaluation.
Localization is exact. For $s\in\mathcal U$, replacing $w$ by
$w/s$ divides both sides of \eqref{xd:bc} by
$\bar s(0)\in R^\circ[1/p]^\times$.
\end{proof}

\subsection{The inverse on the quotient by the norms}

We use the localization of Section~\ref{sec:alg} and assume
$r_L>0$ in the following lemma.

\begin{lemma}\label{lem:adj-bockstein}
Write $\mathcal N=\overline{\MM'}$, $h=\overline{H'}$ and
$\mathcal N_0=\mathcal N(0)$. The adjugate induces an
$R^\circ[1/p]$-linear map
\[
 C:\coker\mathcal N_0\longrightarrow\ker\mathcal N_0,\qquad
 [v_0]\longmapsto h(0)\adj(\mathcal N_0)v_0 .
\]
The source and target are $H^2_{\mathrm{op}}(Q^\circ(1))[1/p]$
and $H^1_{\mathrm{op}}(Q^\circ(1))[1/p]$, respectively.
Under these identifications,
\begin{equation}\label{xd:adj-bockstein}
             (\pi_*\beta_{\eta^\circ})\circ C=-\id .
\end{equation}
\end{lemma}
\begin{proof}
On $(Q^\circ)^\dagger$ the $e_1$-summands of \eqref{xc:model}
vanish. The changes of coordinates in Lemma~\ref{xd:rows}
fix the $e_2$-coordinates. Thus the differential is $\mathcal N$
and its specialization on $Q^\circ(1)$ is $\mathcal N_0$.
By \eqref{xd:scalar}, $h\det\mathcal N=-f_\Delta$.
Since $f_\Delta(0)=0$, multiplication by $\mathcal N_0$ on
either side of $h(0)\adj(\mathcal N_0)$ gives zero. Thus $C$
is well defined.

For $v=[v_0]$, let $\widetilde v$ be any lift of $v_0$ to a column
over the localized $D^\circ[1/p]$. Then
\[
 \widetilde w=h\adj(\mathcal N)\widetilde v,\qquad
 \mathcal N\widetilde w=-f_\Delta\widetilde v .
\]
Modulo $f_\Delta$ this gives a cocycle $w$ with $\ev_0w=C(v)$.
The differential of $\widetilde w$ divided by $f_\Delta$
represents $\beta_\Delta(w)$. Hence \eqref{xd:bc} gives
\[
   \pi_*\beta_{\eta^\circ}(C(v))=\ev_0\beta_\Delta(w)=-v .
\]
\end{proof}

\begin{proposition}\label{prop:addedinverse}
For $L=L_p$, including $L=\varnothing$, one has
$\varpi_L^\circ\Upsilon_L^\circ=\id$ on $Y_L^\circ$.
\end{proposition}
\begin{proof}
If $r_L=0$, Proposition~\ref{prop:addedopen} gives $Y_L=0$.
Suppose $r_L>0$.

Put $A_{\rm loc}=\mathcal U_0^{-1}A^\circ[1/p]$ and
$S_{\rm loc}=\mathcal U_0^{-1}S^\circ[1/p]$. Their reductions
modulo $I^\circ$ are $R^\circ[1/p]$ and $P^\circ[1/p]$.
For $v=[v_0]\in\coker\mathcal N_0$, choose a lift
$\widehat v\in A_{\rm loc}^d$ of the column $v_0$ and put
$s=L_*\widehat v\in S_{\rm loc}$. Changing the lift changes $s$
by an element of $I^\circ S_{\rm loc}$. By \eqref{xd:LM},
$\bar L_*\mathcal N_0=0$, so $\bar s=\bar L_*v$ is also
independent of the representative $v_0$.

The cocycle for $Z^\sharp_{\mathscr D}(s)$ has coordinates
$(0,0,z^\sharp_{\mathscr D}(s))$ in the order $(x,r^1,y)$.
The period map $\phi$ kills $e_1$ and takes the chosen
$e_2$-basis vector to $1\in Q^\circ$. Functoriality of
\eqref{xc:model} gives the first equality below in
$\ker\mathcal N_0$. The second follows from \eqref{xd:sharp}
applied to $\widehat v$.
\[
 \bar Z_{\mathscr D}^{\sharp,\circ}(\bar L_*v)
   =\overline{z^\sharp_{\mathscr D}(s)}
   =\mathscr D_0 h(0)\adj(\mathcal N_0)v_0
   =\mathscr D_0 C(v).
\]
This calculation reduces a cocycle and does not require $H^1$
to commute with reduction modulo $I^\circ$.

Now take $v=\pi_*J(y)$ for $y\in Y_L^\circ[1/p]$, using
\eqref{xa:norm} to view $J(y)$ in the open group.
We apply $\pi_*\beta_{\eta^\circ}$ to the identity above.
Lemma~\ref{lem:adj-bockstein} and the cup calculation
\eqref{eq:addedbeta} give
\[
  -\mathscr D_0v
    =\mathscr D_0\pi_*J\varpi^\circ\bar L_* v
    =-\mathscr D_0\pi_*J\varpi^\circ\Upsilon^\circ(y),
\]
where the last sign is from Lemma~\ref{xd:lift}.
The composite $\mathscr D_0\pi_*J$ is injective on $Y_L^\circ$
by \eqref{xa:norm}, \eqref{xa:beta} and Lemma~\ref{xa:smooth}.
It remains injective after inverting $p$, so
$\varpi^\circ\Upsilon^\circ(y)=y$. Both maps are defined
integrally, and $Y_L^\circ$ embeds in the $\cO$-free module
$Z_L^\circ$ by Lemma~\ref{lem:addednorm}. The identity therefore
holds on $Y_L^\circ$.
\end{proof}

The two minus signs in this calculation come from the zero
cusp and the mapping fiber at $p$, respectively. The factor $2$
from the period at infinity agrees with the use of corestriction
in $J$, as proved in Proposition~\ref{g:infinity}. No step cancels a derivative of the constant term.

\section{The inverse formula over the full group ring}\label{sec:detect}

We return to an arbitrary set $L$ of added primes. We have proved
the first inverse identity on the quotient by the norms at every
level indexed by $U\subseteq L_p$. We now combine those identities
on the original module. All groups in this section are closed
arithmetic groups unless otherwise indicated.

\subsection{Joint injectivity of the corestriction maps}
Let $\cor_{L/U}:Y_L\to Y_U$ denote corestriction and let
$\res_{L/U}:Y_U\to Y_L$ be restriction. We use the projections
of Section~\ref{sec:setup} at both levels. For $U\subseteq L_p$
write $\rho_U:Y_U\to Y_U^\circ$ for the quotient and put
\[
 b_U=\prod_{i\in U}(p^{a_i}-n_i).
\]
The symbol $b_U$ will also denote the same product in $\La_L$,
using the factors indexed by $U$. Empty products are $1$.
In particular $\rho_\varnothing$ is the identity.

\begin{lemma}\label{lem:joint}
The map
\[
  \Psi_L:Y_L\longrightarrow\prod_{U\subseteq L_p}Y_U^\circ,
  \qquad y\longmapsto(\rho_U\cor_{L/U}y)_{U\subseteq L_p}
\]
is injective.
\end{lemma}
\begin{proof}
The norm relation $n_i^2=p^{a_i}n_i$ implies $b_Un_i=0$
for each $i\in U$. Thus multiplication by $b_U$ on $Y_U$
factors through $\rho_U$. Write $s_U:Y_U^\circ\to Y_U$
for the map so obtained, with $s_U\rho_U=b_U$.

For $S=L-U$, restriction and corestriction commute with
the action of the remaining factors $D_i$, $i\in U$. This
follows from the Chinese remainder decomposition of the Galois
group, taking lifts trivial at the deleted factors. Iterating
\eqref{eq:addedtrace} gives
$\res_{L/U}\cor_{L/U}=m_Sn_S$.
Indeed, in passing from one deletion to the next the norm
at every remaining prime commutes with the preceding restriction.
Equivalently, after inverting the removed primes the trace is
the sum over the product of their local groups. The injection
of closed cohomology into that localization gives the same
formula on $Y_L$, as in Lemma~\ref{lem:addedtrace}.

Since $m_S\in\Zp^\times$, we obtain an integral identity of
endomorphisms of $Y_L$,
\begin{align}
 \sum_{U\subseteq L_p}
   m_{L-U}^{-1}\res_{L/U}s_U\rho_U\cor_{L/U}
 &=\sum_{U\subseteq L_p} n_{L-U} b_U \nonumber\\
 &=\prod_{i\in L}\bigl(n_i+(p^{a_i}-n_i)\bigr)
   =p^{\sum_{i\in L}a_i}\id_{Y_L}.
 \label{eq:joint}
\end{align}
For the second equality, each missing term of the expansion
has an index $i\notin L_p$ with $p^{a_i}-n_i=1-1=0$.
Identity \eqref{eq:joint} implies that $\ker\Psi_L$ is
killed by this power of $p$. Proposition~\ref{prop:addedfit}
gives $\cO$-torsion-freeness of the source, so the kernel is zero.
\end{proof}

\subsection{Identification of the inverse}
\begin{proposition}\label{prop:addedtower}
At each level $M_L$ the maps $\Upsilon_L$ and $\varpi_L$ are
mutually inverse over $\La_L$ in the cyclotomic tower.
\end{proposition}
\begin{proof}
Write $\delta_L=\varpi_L\Upsilon_L-\id_{Y_L}$.
The two compatibilities in \eqref{eq:addedtrace} give
\[
 \cor_i\varpi_L\Upsilon_L
    =\varpi_{-i}d_i^+\Upsilon_L
    =\varpi_{-i}\Upsilon_{-i}\cor_i .
\]
Thus $\cor_{L/U}\delta_L=\delta_U\cor_{L/U}$ by
successive deletion. This only uses the one-prime formulas.
For every $U\subseteq L_p$, Proposition~\ref{prop:addedinverse}
at level $M_U$ gives
\[
 \rho_U \delta_U
    =(\varpi_U^\circ\Upsilon_U^\circ-\id_{Y_U^\circ})\rho_U=0 .
\]
This includes $U=\varnothing$. We conclude that
$\Psi_L \delta_L=0$, so $\delta_L=0$ by
Lemma~\ref{lem:joint}. Since $\Upsilon_L$ is an isomorphism
by Proposition~\ref{prop:iso}, its inverse is $\varpi_L$.
\end{proof}

Neither the lemma nor its application identifies the closed
group at a lower level with coinvariants at the upper level.
The possible kernel in \eqref{xa:aug} is therefore harmless.

\section{Finite levels and higher tame exponents}\label{sec:addedlevels}
\subsection{Finite levels in the cyclotomic tower}

For $r\ge1$, Proposition~\ref{prop:addedfinite} identifies
$Y_L/\omega_rY_L$ with the closed group at level $M_Lp^r$.
On the modular side the specialization in
Proposition~\ref{prop:addedgeom} gives the finite ordinary
quotient $P_L/\omega_rP_L$. The relation $U_p=1$ kills the
nonordinary summand. The cup product specializes by
\cite[Theorem~5.3.5(2)]{FK}.

For the other map there is a morphism from \eqref{eq:addedfib}
to its finite level analogue. Indeed the extension remains exact
after reduction by $\omega_r$, since its untwisted quotient $Q$
is free over $R$. Its period quotient is the one at level $r$,
and the sections at $p$ agree by uniqueness. Pulling back by
the specialized projection to $Q_r(1)$ gives the extension at
that level. The maps of coefficients induce maps on the stalks.
Exactness of the target stalk sequence follows directly from
Lemma~\ref{lem:addedstalk}. We do not need a general assertion
that invariants commute with quotient. Thus the diagram of
connecting maps commutes, with the arithmetic map given by
\eqref{xa:finite}. The two finite maps are inverse by
Proposition~\ref{prop:addedtower}.

\subsection{Passage from \texorpdfstring{$Mp$ to $M$}{Mp to M}}

Suppose $\theta_p=1$. We first descend from $M_Lp$ to $M_L$.
Here $M_0\ge5$ by evenness and nontriviality. Put $M=M_L$.
At each $M_U$ define
\[
 \eta_{U,0}=-\frac{M_U}{4}
      \sum_{b\in(\ZZ/M_U\ZZ)^\times}B_2(b/M_U)[b],\qquad
 \mathfrak J_{L,0}=(n_S\eta_{L-S,0}:S\subseteq E)\subseteq B_0 .
\]
The projection $\operatorname{aug}_p$ that forgets the
$(\ZZ/p\ZZ)^\times$ factor identifies $\La_{L,1}$ with $B_0$.
For the generator indexed by $S$ the Bernoulli distribution
gives
\[
 \operatorname{aug}_p(n_S\eta_{L-S,1})
       =(1-p[p])n_S\eta_{L-S,0}.
\]
One can take the same diamond at level $M$ for every $S$,
since $n_S$ removes the ambiguity of the lift.
The common factor is a unit. Hence the upper quotient identifies
with $R_{L,0}=B_0/\mathfrak J_{L,0}$.

On both curves we retain the fixed prime-to-$p$ tame character
and all of $H$. At the upper level we take the trivial
$\Delta_p$-component. Write $Y_{Mp}$ and $Y_M$ for the projected
arithmetic groups with only $p$ inverted, and use subscripts
$Mp$ and $M$ for the corresponding modular objects. On the two
modular curves let
\[
 \pi_1(z)=z,\qquad \pi_2(z)=pz,\qquad
 d_*=\pi_{1*}-[p]\pi_{2*}.
\]
We write $\Phi^{(N)}$ for the period \eqref{eq:period} with $n=N$.
The symbol $[p]$ here is the diamond at level $M$. Both maps
are defined over $\QQ$ on the chosen models. On a marking by a
point of order $Mp$, the first takes the $p$-multiple and the
second takes the quotient by its order-$p$ subgroup with the
induced point.

\begin{lemma}\label{lem:deg}
The map $d_*$ is surjective on homology with $\Zp$-coefficients
for both open and closed curves. It maps the submodule of cusp loops onto the
submodule of cusp loops. On open homology
\[
              \Phi^{(M)}d_*=\operatorname{aug}_p\Phi^{(Mp)}.
\]
\end{lemma}
\begin{proof}
The injection of Edixhoven and Khare \cite[Lemma~1]{EK} gives
injectivity modulo $p$ of the pair of pullbacks on $H^1$ of the
open curves, first to $\Gamma_1(M)\cap\Gamma_0(p)$. Restriction
to $\Gamma_1(Mp)$ is still injective by transfer since the
index is $p-1$. Duality over the residue field and Nakayama's
lemma give surjectivity of the pair of pushforwards, hence of
$d_*$. Passing to compact curves gives the other surjection,
as in \cite[Section~5]{LW}. All assertions persist under the
specified projections, since the maps factor through the trivial
$\Delta_p$-quotient.

For a cusp $s$ of level $M$ choose a representative $a/c$ with
$p\mid c$. This is possible since $\Gamma_1(M)$ maps onto
$\mathrm{SL}_2(\mathbb F_p)$. Its lift to level $Mp$ has the
same width $M/(M,c)$ as $s$ and as the second image
$s'=a/(c/p)$. For the second map, multiplying a cusp matrix
on the left by $\operatorname{diag}(p,1)$ gives first column
$(pa,c)^t$ of content $p$. After a change of target cusp
matrix the resulting upper triangular matrix has diagonal
$(p,1)$. Thus the ramification indices are $1$ and $p$.
The positive loop at the lift maps to $b_s-p[p]b_{s'}$, where
$b_s$ denotes a positive loop at $s$. These elements generate
the loop submodule modulo $p$, hence integrally.

Finally the Fourier expansion and Bernoulli distribution give
\[
 \operatorname{aug}_p E_{Mp}(z)=E_M(z)-p[p]E_M(pz),\qquad
 \operatorname{aug}_p\eta_1=(1-p[p])\eta_{L,0} .
\]
The factor $p$ is already present in $\pi_2^*(E_M(z)\,dz)$.
Integration gives the formula, and surjectivity on the open
curve gives integrality at the lower level.
\end{proof}

\begin{proposition}\label{prop:bottom}
The two inverse identities descend to level $M$.
\end{proposition}
\begin{proof}
Let $A_M,I_M$ denote the cuspidal algebra and Eisenstein ideal at
level $M$ on this block. On closed homology the oldform relations
are
\[
 \pi_{1*}U_p=T_p\pi_{1*}-[p]\pi_{2*},\qquad
 \pi_{2*}U_p=p\pi_{1*}.
\]
Indeed, for $\alpha=f(z)\,dz$ at level $M$ the two pullbacks
are $f(z)\,dz$ and $p f(pz)\,dz$. On these differentials the
Fourier expansion gives
\[
 U_p\pi_1^*\alpha=\pi_1^*T_p\alpha-\pi_2^*\langle p\rangle\alpha,
 \qquad U_p\pi_2^*\alpha=p\pi_1^*\alpha .
\]
The conjugate Hodge summand gives
the same homology identities, which descend by torsion freeness.
It follows that
\[
 d_*(U_p-1)=(T_p-1-p[p])\pi_{1*}.
\]
The other Hecke relations commute with both maps. Thus $d_*$
induces a surjection after Eisenstein reduction.

By Lemma~\ref{lem:deg} the lower ideal of loop periods is
$\mathfrak J_{L,0}$, since the upper one projects to
$(1-p[p])\mathfrak J_{L,0}$. The composite on minus parts
\[
    (\overline{\TT}_{Mp})^-\xrightarrow{d_*^-}
    (\overline{\TT}_M)^-\xrightarrow{\ \phi_M\ } R_{L,0}^\iota(1)
\]
is an isomorphism by the upper period comparison. Here the
bar denotes the corresponding finite Eisenstein quotient.
Since $d_*^-$ is surjective, both arrows are isomorphisms.

We record explicitly how the ring is recovered from this
calculation. Let $C_M=A_M/I_M$, which is a quotient of $B_0$
by the Hecke relations, and put $J=\ker(B_0\to C_M)$.
The minus homology before reduction is faithful over $A_M$
by the Hodge decomposition and torsion freeness
\cite[p.~3]{Lens}. Its zeroth Fitting ideal over
$A_M$ is contained in its annihilator and hence zero.
After reduction the same ideal over $C_M$ is zero by base
change. The reduced module over $B_0$ is cyclic with ideal
$\mathfrak J_{L,0}$. Thus $\mathfrak J_{L,0}C_M=0$.
Conversely $J$ kills that cyclic module. We conclude that
$J=\mathfrak J_{L,0}$, with no principality hypothesis.

The period quotient gives the lower extension by transport
along $d_*$. Indeed its kernel is the plus part and its Galois
equivariance follows from the upper comparison and surjectivity.
The image of the upper local section is a section at $p$, unique
by distinctness. Exactness on the required stalks follows by
mapping the upper invariant lifts to the lower extension. The
coefficient projection on the right is an isomorphism of
inertia modules at each tame prime. Corestriction from the upper
$\Delta_p$-invariants is an isomorphism of closed groups with
inverse $(p-1)^{-1}\res$, since $p$ is inverted. The level
formula of \cite[Theorem~1.4(ii)]{LW} and the naturality argument
of Lemma~\ref{lem:addedtrace} now give
\[
 \varpi_M d_*^+=\cor\,\varpi_{Mp},\qquad
 d_*^+\Upsilon_{Mp}=\Upsilon_M\cor .
\]
For the first equality the lower value is determined by its
restriction to the open base, since the closed group injects
there. The right side of that equality is an isomorphism.
Surjectivity of $d_*^+$ implies that both factors on the left
are isomorphisms. The second equality identifies the inverse.
\end{proof}

\subsection{Increasing exponents}

It remains to pass from $N$ to $N\ell$ when $\ell\mid N$ and
$\ell\ne p$. Here $N$ can include a power of $p$, or it can
be prime to $p$ when $\theta_p=1$. We work on the projected
finite homology at these two levels and use the map
$\pi_1(z)=z$. The diamond kernel $J_\ell$ has order $\ell$,
and the prime-to-$p$ character is inflated from below. Thus
the upper block is contained in the $J_\ell$-invariants and
the two projected group rings are identified. Write $\La'$
for the common ring.

\begin{lemma}\label{lem:addedpowers}
The map $\pi_{1*}$ induces an isomorphism on closed homology
modulo the Eisenstein relations, respecting the Galois action,
diamonds and both signs.
\end{lemma}
\begin{proof}
The degree of $\pi_1$ is $\ell^2$, so its
pushforward is split surjective by transfer. Projection to the
specified block preserves this assertion. We have
$\pi_{1*}U_\ell=U_\ell\pi_{1*}$, and $U_\ell$ kills the kernel of
$\pi_{1*}$. To see the latter assertion, on the dual space we claim
that $U_\ell$ takes the $J_\ell$-invariants into the image of
$\pi_1^*$. In characteristic zero the holomorphic differentials
on this part are given by cusp forms for
$\Gamma_1(N)\cap\Gamma_0(N\ell)$. In weight two the operator is the
sum of the slash actions of
$g_i=\left(\begin{smallmatrix}1&i\\0&\ell\end{smallmatrix}\right)$,
$0\le i<\ell$. For
$\gamma=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)
\in\Gamma_1(N)$ one has
\[
 g_i\gamma g_j^{-1}=
 \begin{pmatrix}
 a+ic&(b+id-j(a+ic))/\ell\\
 \ell c&d-cj
 \end{pmatrix}
 \in\Gamma_1(N)\cap\Gamma_0(N\ell)
 \qquad(j\equiv b+i\bmod\ell).
\]
Summing over $i$ gives invariance under $\Gamma_1(N)$.
On pullbacks the same sum is the lower $U_\ell$. The conjugate
differentials give the other Hodge summand. Duality and torsion
freeness now give both identities on integral homology. Since
$U_\ell-1$ acts by $-1$ on the kernel, every element of the kernel
belongs to $(U_\ell-1)$ times the upper homology. The image of the submodule generated by all the
upper relations is exactly the corresponding lower submodule,
since the other prime operators commute with $\pi_{1*}$.
This proves injectivity as well as surjectivity on the quotients.
\end{proof}

The Fourier and Bernoulli distributions now give
$\operatorname{pr}E_{N\ell}=E_N$. Every lift of a unit is
a unit, so there is no extra Euler factor. Consequently
\[
             \operatorname{pr}\Phi^{(N\ell)}
                 =\Phi^{(N)}\pi_{1*}.
\]
This proves integrality of the upper period and shows that
it takes loops into the lower ideal. Its reduction is the
prescribed quotient by Lemma~\ref{lem:addedpowers}. The reduced
minus module is the same cyclic $\La'$-module at both levels.
The Fitting argument just given at level $M$ identifies the
upper Eisenstein ring with the lower one. In particular the
upper period quotient yields the transported extension with
the same local section and the same generator. The stalks
agree since the extensions and their coefficient modules are
isomorphic.

Corestriction is an isomorphism on the closed groups, with
inverse $\ell^{-1}\res$ on the projected block. Indeed one
can check both compositions after inverting $\ell$ as in
Lemma~\ref{lem:addedtrace}. The two identities of that lemma
hold with $d_i$ replaced by $\pi_{1*}$, this time using
\cite[Theorem~1.4(i)]{LW}. They transport both inverse formulas.

\begin{proof}[Conclusion of Theorem~\ref{thm:main}]
For the given $M$ let $L$ index the primes dividing $M$ and
not dividing $M_0$. Proposition~\ref{prop:addedtower} and the
two finite level comparisons prove the identities at $M_Lp^r$
and, when $\theta_p=1$, at $M_L$. Repeated application of
Lemma~\ref{lem:addedpowers} and the period and trace comparisons
give them at the required finite levels. The forgetful maps for
these increases commute with the $p$-tower maps, as do the field
traces. Taking inverse limits proves the statement for the tower.
\end{proof}

\subsection{The integral group ring over \texorpdfstring{$\Zp$}{Zp}}
Let $\mathcal A$ be the set of all characters of $\Delta'$ satisfying
\eqref{eq:generalhyp} for the fixed $p$ and $M$. Put
\[
 e_{\mathcal A}=\sum_{\theta\in\mathcal A}e_\theta,\qquad
 \Lambda_{\mathcal A}=e_{\mathcal A}
       \Zp[[\Delta'\times H\times\Gamma]] .
\]
The hypotheses are invariant under the action of $G_{\Qp}$ on
character values. Hence $e_{\mathcal A}$ belongs to $\Zp[\Delta']$.
Let $P_{\mathcal A}$ and $Y_{\mathcal A}$ denote the projections
of the ordinary plus homology modulo the Eisenstein ideal and
of the arithmetic inverse limit, respectively, by this idempotent.

\begin{corollary}\label{cor:descent}
The two maps on $P_{\mathcal A}$ and $Y_{\mathcal A}$ are mutual
inverses over $\Lambda_{\mathcal A}$. The analogous assertion holds
over the projected finite group rings at $Mp^r$ for $r\ge1$.
At level $M$ one retains only the characters with $\theta_p=1$.
\end{corollary}
\begin{proof}
The finite \'etale algebra $\Zp[\Delta']$ is a product of rings
of integers in unramified extensions. Evaluation at one character
in each orbit therefore gives
\[
 \Lambda_{\mathcal A}\simeq
 \prod_{\theta\in\mathcal A/G_{\Qp}}\Zp[\theta][H][[T]].
\]
On each factor, scalar projection commutes with cup products,
the period quotient and the connecting map. In particular the
section at $p$ is respected by uniqueness. These are precisely
the two maps of Theorem~\ref{thm:main}. The same decomposition
applies at the stated finite levels. Only $|\Delta'|$ occurs in
the denominators of the projectors.
\end{proof}

\appendix
\bookmarksetup{startatroot}
\section{Comparison with Sharifi's original formulation}\label{app:original}

We deduce \cite[Conjecture~4.12]{Sh11} from Theorem~\ref{thm:main}.
Throughout this appendix $N=M$ and $p\nmid\varphi(N)$, so $H=1$.
We write $K=F_\infty$, $G_K=\Gal(\overline{\QQ}/K)$ and $X_K$ for
the Galois group of the maximal unramified abelian pro-$p$ extension
of $K$.

\subsection{The primitive summand}\label{app:primitive}
As in \cite[Section~4.1]{Sh11}, the superscript $\circ$ on $X_K$
selects the odd primitive characters $\psi$ of conductor $Np$.
In $X_K^\circ(1)$ the projection precedes the twist. The Galois
character becomes $\psi\omega$. Since $[b]$ acts by
$(\sigma_b^{\mathrm{full}})^{-1}$, the diamond character is
\begin{equation}\label{eq:dict}
             \theta=(\psi\omega)^{-1},\qquad
             \theta\omega=\psi^{-1}.
\end{equation}
The odd parameter for the adjoint diamond operators in
\cite[Section~4.2]{Sh11} is therefore $\psi^{-1}$.
The extra diamond relations in the Eisenstein ideal there select
precisely the sum of these character components. The Bernoulli
condition in \cite[Proposition~4.10]{Sh11} becomes $p\nmid B_{1,\psi}$.
The character $\theta$ is even and has tame conductor $N$.
Although $\theta$ may be unramified at $p$, $\theta\omega$ is
nontrivial on inertia there. Hence \eqref{eq:hyp} holds except
possibly for $\theta=1,\omega^{-2}$.

For $\theta\notin\{1,\omega^{-2}\}$ the integral comparison of
\cite[Lemma~4.11]{Sh11}, after twisting, gives
\[
                         X_K(1)_\theta \xrightarrow{\ \sim\ } Y .
\]
Indeed, passing to $\Sigma$-integers quotients the class group by
the classes of the primes above $Np$. Both these classes and the
local terms in the Brauer sequence are controlled by permutation
modules on those primes. Before the twist their $\psi$-parts vanish,
since $\psi$ is nontrivial on inertia at each prime dividing $Np$.
The projector is integral because $p\nmid\varphi(N)$. The Kummer
sequences now give the comparison on passage to norm limits
\cite[Remarks~3.2--3.3 and Lemma~3.4]{Sh21}, \cite[9.1.4]{FK}.

\smallskip
\noindent\emph{The two exceptional summands.}
The characters $1,\omega^{-2}$ occur only for $N=1$ and correspond to
$\psi=\omega^{-1},\omega$, respectively. Both Hecke summands vanish
by \cite[6.1.5]{FK}, with the character inverted. At the base
$F_1=\QQ(\mu_p)$, Herbrand's theorem kills the $\omega^{-1}$-part
of the $p$-class group since $p\nmid B_2$. An unramified quotient
of order $p$ with character $\omega$ would have a Kummer line on
which Galois acts trivially, since the pairing takes values in
$\mu_p$. This line descends to
$\QQ^\times/\QQ^{\times p}$ since $p\nmid[F_1:\QQ]$.
Unramifiedness away from $p$ forces it to be generated by $p$.
This contradicts unramifiedness at $p$, since the valuation of
$p^{1/p}$ extending the normalized valuation of $\QQ_p(\mu_p)$ is
$(p-1)/p$.

To pass up the tower, let $L/K$ be the extension defining $X_K$.
In the exact sequence
\[
 1\longrightarrow (X_K)_\Gamma
   \longrightarrow \Gal(L/F_1)/[\Gamma,X_K]
   \longrightarrow \Gamma \longrightarrow 1
\]
the kernel is central and $\Gamma$ is procyclic. Hence the middle
group is abelian. Inertia at the unique prime above $p$ maps
isomorphically onto $\Gamma$, since $L/K$ is unramified and $K/F_1$
is totally ramified there. Factoring out inertia leaves an unramified
quotient isomorphic to $(X_K)_\Gamma$. Conversely, the Hilbert
$p$-class field of $F_1$ is disjoint from $K$ and its compositum
with $K$ lies in $L$. This identifies $(X_K)_\Gamma$ with the
$p$-class group of $F_1$. Nakayama's lemma gives the vanishing
of both components of $X_K$.

\subsection{The Galois map and the choice of generator}\label{app:generator}
Let $\mathcal Y_N^-$ be the minus part of the untwisted ordinary cohomology
of the closed curves in \cite{Sh11}. In the proof of
\cite[Lemma~5.1]{Sh11}, $\sigma_j^{\mathrm{full}}$ acts on
$(\mathcal Y_N^-/\mathcal I\mathcal Y_N^-)(1)$
by $(\langle j\rangle^*)^{-1}$, whereas the action on $P$ is trivial.
We compare the two models over $K$. For $n=Np^r$ the isomorphism
\[
 X_1^\mu(n)_{F_r}\longrightarrow X_1(n)_{F_r},\qquad
 (E,\alpha)\longmapsto(E,\alpha(\zeta_n))
\]
respects the Betti descriptions, Hecke operators and diamonds
\cite[1.4.2--1.4.5]{FK}. Pullback commutes with trace since
$\zeta_{pn}^p=\zeta_n$. The group $G_K$ fixes $\zeta_n$, and
complex conjugation contributes the trivial diamond $\langle-1\rangle$.
The Tate twist interchanges the signs and is trivial on $G_K$.
Thus $P$ corresponds to $(\mathcal Y_N^-/\mathcal I\mathcal Y_N^-)(1)$ over $K$
\cite[Proposition~6.3.2 and Remark~6.3.3(1)]{FK}.

For an $R$-linear section $s$ of \eqref{eq:eis}, put
$b_s(g)=gsg^{-1}-s$. Both $P$ and $Q$ are trivial on $G_K$.
Thus $b_s|_{G_K}$ is a homomorphism independent of $s$. It factors
through $X_K$ by the splitting at $p$ and the vanishing of
$H^1(\QQ_\ell,\Hom_R(Q,P))$ for $\ell\mid N$.
Indeed, at such a prime the kernel of the tame pro-$p$
quotient of inertia acts on $\Hom_R(Q,P)$ through a
nontrivial prime-to-$p$ character. The order of this image
is invertible and the kernel of the tame pro-$p$ quotient
has pro-order prime to $p$. Hence all its cohomology with
these coefficients vanishes, including the invariants.
Hochschild--Serre proves the assertion.
For the basis $e$ of $Q$ fixed by \eqref{eq:period},
\[
                 b_s(g)(e)=g(s(e))-s(e)\qquad(g\in G_K).
\]
This is the entry from plus to minus in untwisted cohomology
\cite[7.1.14(2)]{FK}.

Let $s_v$ denote the local splittings. A strict two-cocycle
$((x_\ell)_{\ell\mid N},z)$ lifts to the fiber in \eqref{eq:U}
with components $s_\ell x_\ell$ at $\ell\mid N$, zero at $p$, and
$sz$ globally. Since $dx_\ell=-\res_\ell z$, the differential
in \eqref{eq:fib} gives
\[
       (s_v-s)\res_v z\quad\text{at each finite }v\in\Sigma,
       \qquad b_s\cup z\quad\text{globally}.
\]
Thus the extension class occurs on the left. Under class field
duality, pairing with an ideal class evaluates $b_s|_{G_K}$ at
the corresponding Artin symbol \cite[Lemma~3.11]{Sh21}, \cite[Steps~2--3 and
Remark~9]{Lens}.

\smallskip
\noindent\emph{One unit for the tower.}
On each nonzero block let $\Pi_{\rm per}$ be the basis dual to $e$.
The generator $\Pi$ of \cite[Corollary~4.9]{Sh11} spans the same
free line, so $\Pi=r_\theta\Pi_{\rm per}$ with $r_\theta\in R^\times$.
Writing the off-diagonal entry in both bases gives
\[
 \Pi\otimes z=\Pi_{\rm per}\otimes z_{\rm per},
             \qquad z_{\rm per}=r_\theta z.
\]
Passage to the real field contributes a unit since $\res\cor=2$
on the plus part. Reversing the Artin convention changes the sign.
The resulting unit lifts to
$\La^\times$ by the local surjection $\La\to R$.
Since $p\nmid\varphi(N)$, the primitive ring is a product over
Galois orbits of characters. Choosing one lift per orbit and $1$
on zero blocks gives a single unit $c_N$, as allowed after
\cite[Proposition~4.10]{Sh11}. It works for every symbol and layer.
Changing the Betti embedding transports the generators and symbols
together \cite[Proposition~4.13]{Sh11}. The normalization in
\eqref{eq:period}, \eqref{xa:sh} and \eqref{eq:U} remains fixed.

\subsection{The symbol identity}\label{app:symbols}
Let $s,u,v$ be integers satisfying
\[
 s\ge0,\qquad p\nmid uv,\qquad (u,v,N)=1,\qquad Np^s\nmid u.
\]
By Section~\ref{sec:paths} and \cite[Proposition~5.3]{Sh11},
the component of $\bar\xi(p^{-s}u:v)$
at $r\ge\max(1,s)$ is the ordinary plus projection of
$[p^{r-s}u:v]_r$ modulo the Eisenstein ideal. The zero cusp
description puts these symbols in the closed summand, where the
Drinfeld--Manin projection is the identity
\cite[Lemmas~4.6 and~5.5]{Sh11}. Since
\[
 1-\zeta_{Np^r}^{p^{r-s}u}=1-\zeta_{Np^s}^u,\qquad
 N_{F_{r+1}/F_r}(1-\zeta_{Np^{r+1}}^v)=1-\zeta_{Np^r}^v,
\]
the projection formula identifies the limit of the ordered cups
with Sharifi's pairing against $1-\zeta^v=(1-\zeta_{Np^r}^v)_r$.
Let $\Upsilon_K$ be the Tate twist of $\phi_1=c_N\phi'_1$ in the notation
of \cite[Proposition~4.10]{Sh11}. With $c_N$ as in
Appendix~\ref{app:generator}, the identity $\Upsilon\varpi=\id_P$
now gives the formula of \cite[Conjecture~4.12]{Sh11}
\[
 \Upsilon_K\big((1-\zeta_{Np^s}^u,1-\zeta^v)_{K,\Sigma}^\circ\big)
                   =\bar\xi(p^{-s}u:v).
\]

This also covers every primitive row with nonzero entries at
level $r$. By antisymmetry of the symbol and the cup product we may
assume $p\nmid v$. If $j=\ord_p(u)<r$, take $s=r-j$ and replace
$u$ by $u/p^j$. If $p^r\mid u$, take $s=0$ and lift the nonzero
class of $u/p^r$ modulo $N$ to an integer prime to $p$.
The symbols generate by \cite[Lemma~5.5]{Sh11}. Their cups
therefore span the primitive arithmetic group, as asserted in
\cite[Conjecture~5.4]{Sh11}.

\end{document}